\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,geometry,microtype,enumitem,array,longtable,xcolor,fancyhdr}
\definecolor{ink}{HTML}{183D51}
\definecolor{sea}{HTML}{006558}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A prime of multiplicity one in every product of three or more consecutive positive integers},pdfauthor={Xiru An},pdfsubject={A mathematical companion to the Lean proof of Erdos problem 137}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\pin}{440bfff66c97b0fa8dfd8b6299a359ba4e201a54}
\newcommand{\repo}{https://github.com/dawncx0825/jsp-000141-erdos-137}
\newcommand{\leanlink}[2]{\href{\repo/blob/\pin/Lean/src/#1.lean\#L#2}}
\newcommand{\lsrc}[3]{\leanlink{#1}{#2}{\textsf{\footnotesize [L#3]}}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{sea} NUMBER THEORY\quad / \quad ERD\H{O}S PROBLEM 137}\par
\vspace{9pt}
{\raggedright\LARGE\bfseries\color{ink}A prime of multiplicity one in every product of three or more consecutive positive integers\par}
\vspace{6pt}
\noindent{\large A mathematical companion to the Lean proof\par}
\vspace{12pt}
\noindent Xiru An\hfill 17 December 2026\par
\vspace{4pt}\hrule

\begin{abstract}
We give a proof of the negative answer to the existence question in
Erd\H{o}s problem 137, following the formalization at
\href{\repo/commit/\pin}{\texttt{440bfff66c97}}. For blocks of at most twelve
terms a local covering argument reduces the problem to a classification of
three consecutive terms. We prove the required height estimate and describe
the finite certificates that complete the classification. From length
thirteen onward the argument uses whole-block comparisons. At length
thirteen the intermediate range is certified on a grid of square and
cube parameters. We give the mathematical reductions and link their
proofs to the Lean declarations used in the calculation.
\end{abstract}
\section{The question and the proof}
For positive integers $a,k$ write $B(a,k)=\prod_{i=0}^{k-1}(a+i)$.
Call a positive integer powerful if the square of each of its prime
divisors divides it. A prime $p$ is simple in $m$ if $p\mid m$ and
$p^2\nmid m$. The multiplicity in the entire product matters.
For instance, $48\cdot49\cdot50$ contains two even factors,
but its only simple prime is $3$.
\begin{theorem}\label{main}
For every $a\ge 1$ and every $k\ge 3$ there is a prime $p$ simple in $B(a,k)$.
\end{theorem}
The length restriction is sharp since $8\cdot9=2^3 3^2$ is powerful.
The theorem answers the first question of \cite{EP}. For earlier work
on sufficiently long blocks see \cite{K}. The previous manuscript
\cite{earlier} treats the same theorem using ideas from \cite{S,W}.
The present proof replaces its common search at lengths $13$ through $17$.
Neither the numerical output of that search nor an assumption that it
was exhaustive is used here.

\paragraph{How to read the proof.}
Green references beginning with L link to the pinned Lean source. Appendix~\ref{app:index}
identifies the declarations. Sections~\ref{sec:short} and~\ref{sec:long}
give the two arithmetic arguments. The former needs a height estimate.
Section~\ref{sec:height} derives it from a statement about simultaneous
tests on matrix rows. Section~\ref{sec:trial} proves that
statement, keeping track of which parameters must be fixed before
the tests are chosen. Section~\ref{sec:end} closes the proof and checks
the formulation of the question.

\section{The short intervals and the restricted triple}\label{sec:short}

For a positive integer $m$ define the predicate
\[
   W(m)\quad\Longleftrightarrow\quad
   \forall p\text{ prime},\quad p\ge5,\ p\mid m\ \Longrightarrow\ p^2\mid m .
\]
We call $m$ \emph{weak} if $W(m)$ holds.  A triple starting at $b\ge1$ is \emph{restricted} if $W(b)$, $W(b+1)$
and $W(b+2)$ all hold.  The restriction is precisely that the product of
the triple have no simple prime greater than three, since a prime at
least five can divide at most one of its terms.
See \lsrc{Erdos137/Weak}{6}{1} and \lsrc{Erdos137/Short}{8}{2}.

\subsection{The input at a centre}

Write $N=b+1$ and put $i=\min(2,v_2(N))$, $j=\min(2,v_3(N))$.
For this section define the integer $B_{ij}$ by
\begin{equation}\label{sh:cap}
\begin{array}{c|rrr}
  i\backslash j &0&1&2\\ \hline
 0&671&585&421\\
 1&617&530&367\\
 2&513&427&264
\end{array}
\end{equation}
The analytic assertion used here is the following bound at every
restricted triple with $N\ge2^{44}$,
\begin{equation}\label{sh:height}
 10\log N+5\!\!\sum_{\substack{p\mid N,\ p\ge5\\v_p(N)\ge3}}
 v_p(N)\log p \ \le\ B_{ij}\log 2.
\end{equation}
The sum is over primes.  In the formal statement the indices of
the table can be arbitrary natural numbers because its values are
constant past the last row and column.  The factor 10 in the first
term allows the entire table to use integer entries.
See \lsrc{Erdos137/HeightTable}{19}{3},
\lsrc{Erdos137/HeightTable}{9}{4} and \lsrc{Erdos137/ClassCore}{61}{5}.
We keep \eqref{sh:height} explicit in the following reduction to
separate its analytic proof from the finite verification.

\begin{proposition}\label{sh:classification}
Assume \eqref{sh:height} in the range just stated.  If the triple starting
at $b$ is restricted, then $b\in\{1,2,48\}$.  Consequently, for
$3\le k\le12$ and $a\ge1$, the product of the $k$ consecutive integers
starting at $a$ has a simple prime.
\end{proposition}

\subsection{From intervals to triples}

First we derive the consequence from the classification.  Number the
positions from $0$ to $k-1$.  Two distinct positions divisible in
their entries by a common prime $p$ differ by at least $p$.
We seek a triple in which each prime $p\ge5$ dividing any entry
divides no other entry of the whole interval.
For $k\le5$ the first three positions suffice.

For $6\le k\le12$ choose six consecutive positions as follows.  If
$7\mid a+u$ with $0\le u$ and $u+7<k$, take $u+1,\ldots,u+6$.
Otherwise there is at most one multiple of seven in the interval.
Use the six positions beginning at 1 for $k\ge8$, and at 0 for
$k=6,7$.  Thus any multiple of seven among the six is unique in
the whole block.  Moreover the six avoid both endpoints when $k\ge8$,
so a prime at least 11 dividing an entry among the six cannot recur
anywhere in the interval.  For $k<8$ this last assertion holds by
length alone.  If there is a multiple of five among the first three
of the six, start a triple immediately after it.  Otherwise use those
first three.  The chosen triple avoids five and has the required
property.  This proves \lsrc{Erdos137/Cover}{54}{6}.

Suppose the product is powerful.  A prime $p\ge5$ occurring to the first
power in any of the three entries would occur to the first power in
the product.  Thus the triple is restricted
(\lsrc{Erdos137/Short}{14}{7}).  If its start is 1 or 2,
then $X=a+k-1\le 2k$.  For $m=\lfloor X/2\rfloor\ge1$ choose
$m<p\le 2m$ prime by Bertrand's postulate, taking $p=2$ when $m=1$.
Thus $X/2<p\le X$.  It belongs to the block since
$a=X-k+1\le\lfloor X/2\rfloor+1$, and is its only multiple there
(\lsrc{Erdos137/Near}{12}{8}).
If the triple starts at 48 and has a predecessor in the block,
that predecessor is 47.  If it has no predecessor but has a successor,
the successor is $51=3\cdot17$.  In either case the indicated prime
47 or 17 exceeds the length and is simple.  The triple $(48,49,50)$
alone has the simple prime 3.
This gives the contradiction in
\lsrc{Erdos137/Short}{28}{9} and
\lsrc{Erdos137/Short}{42}{10}.

\subsection{The shape and size of a possible centre}

For a weak $N$ let $D$ be the product of the primes of exponent one.
Then
\[
 D=2^{[i=1]}3^{[j=1]},\qquad
 N=D(et)^3x^2,\qquad e\mid6,\quad (t,6)=1,\quad t,x\ge1 ,
\]
where brackets denote indicators.  Indeed after taking out $D$, put
each prime of odd exponent at least three once into the base of the
cube.  All residual exponents are even.  The resulting cube base is
squarefree, so taking $e$ to be its gcd with 6 leaves $t$ coprime
to 6.  No coprimality of $t$ with $x$ is needed.
This is the construction in \lsrc{Erdos137/WeakCore}{9}{11}
and \lsrc{Erdos137/WeakCore}{73}{12}.
The saturated valuations impose
\begin{equation}\label{sh:mask}
 i=2\ \Longleftrightarrow\ 2\mid ex,\qquad
 j=2\ \Longleftrightarrow\ 3\mid ex .
\end{equation}
For either prime, divisibility of $ex$ puts at least a square in
$N$.  Conversely, in its absence only $D$ can supply the prime, at
most once (\lsrc{Erdos137/ClassCore}{50}{13}).

Now let $N$ again be the centre of a restricted triple. Whenever $t^3\mid N$ and $(t,6)=1$, every prime of $t$ contributes
at least its full weight in $\log(t^3)$ to the sum in
\eqref{sh:height}.  Exponentiating gives
\[
  N\ge 2^{44}\quad\Longrightarrow\quad
  (N^2t^3)^5\le 2^{B_{ij}} .
\]
With $t=1$ this implies $N\le2^{68}$, a bound also valid for smaller
centres.  If $t\ge2^{15}$ then $N\ge t^3\ge2^{45}$ and
$(N^2t^3)^5\ge t^{45}\ge2^{675}$, contradicting $B_{ij}\le671$.
Hence for the finite computation it is safe to use
\begin{equation}\label{sh:budget}
  1\le t<32768,\qquad
  N\le2^{44}\quad\text{or}\quad (N^2t^3)^5\le 2^{B_{ij}}.
\end{equation}
Keeping the first alternative avoids applying the height inequality
below its threshold.  See \lsrc{Erdos137/HeightTable}{62}{14},
\lsrc{Erdos137/HeightTable}{79}{15} and
\lsrc{Erdos137/HeightCore}{7}{16}.

Write $A=D(et)^3$.  The two tasks left by
\lsrc{Erdos137/ClassCore}{66}{17} are to treat $A=1$ by a
certificate for square centres and, for $A\ne1$, to establish
\begin{equation}\label{sh:row}
 N=Ax^2\ge2,\quad W(N-1),\quad W(N+1)
 \quad\Longrightarrow\quad N\in\{2,3\}
\end{equation}
under the parameter restrictions above.  The second computation
allows extra representations, including $t$ with a square divisor.

\subsection{Elementary rejection certificates}

Two short checks suffice to refute $W(m)$ for the entries selected
below.  The first supplies a prime $p\ge5$ and checks
$m\bmod p=0$ and $m\bmod p^2\ne0$.  The primality test admits
explicitly checked small constants and two tests using factorials.
A number $2\le p\le2000$ coprime to $44!$ is prime, as is a number
$2\le p<513^2$ coprime to $512!$.  A composite would have a
factor between 2 and its square root.  See
\lsrc{Erdos137/WindowCheck}{9}{18},
\lsrc{Erdos137/PrimeCover}{9}{19} and
\lsrc{Erdos137/SquareGrid}{9}{20}.

The second check supplies integers $u,B,r,s$ satisfying
\begin{align*}
 &B\ge4,\qquad u\mid m,\qquad (u,m/u)=(u,B!)=1,\qquad u<B^5,\\
 &r^2<u<(r+1)^2,\qquad s^3<u<(s+1)^3.
\end{align*}
If $W(m)$ holds, every prime of $u$ exceeds $B$ and occurs with
exponent at least two in $u$, by coprimality with $m/u$.  Write
$u=f^2g^3$ by the even and odd exponent rule.  If both bases exceed
one they are nontrivial divisors of $u$, hence both exceed $B$.
This contradicts $u<B^5$.  Either remaining possibility makes $u$
a square or cube, contrary to the strict inequalities.
See \lsrc{Erdos137/Rough}{8}{21} and
\lsrc{Erdos137/SquareGrid}{21}{22}.

The verifier packs successive witnesses into a natural number $z$.
It reads fields from the low end and shifts past the consumed bits.
An unsuccessful check returns zero.  Each step preserves zero,
including any step that skips an index.  Thus a nonzero final value
proves that every required check succeeded.  More precisely, for
the iteration $z_{i+1}=f(i,z_i)$ with $f(i,0)=0$, induction on the
number of steps gives $z_i\ne0$ for every intermediate state if
the last state is nonzero.  This also applies when a step is an entire
inner loop.  See \lsrc{Erdos137/AnchorGrid}{19}{23}.
The integer encoding can be chosen by any search procedure, since
only the checked implications about its decoded fields are used.

\subsection{A certificate for square centres}

Suppose $N=x^2$, so $1<x\le2^{34}$.  Since
$W((x-1)(x+1))$ holds and the factors have gcd dividing two, each
of $x-1,x+1$ is weak.  Also $W(x^2+1)$ holds by the triple condition.
This is \lsrc{Erdos137/Weak}{55}{24}.
Parametrize the first of the three weak numbers using
\lsrc{Erdos137/Weak}{10}{25} to obtain
\begin{equation}\label{sh:squares}
  x=1+d f^2g^3,\qquad d\in\{1,2,3,6\},\quad
  1\le f<131073,\quad 1\le g<2581.
\end{equation}
The bounds follow from $f^2,g^3\le x-1<2^{34}$.
For each $d$ the computation verifies the implication
\[
  x\le 2^{34},\quad W(x+1),\quad W(x^2+1)\quad\Longrightarrow\quad x=7
\]
over the full rectangle in \eqref{sh:squares}.  This step is useful
because the rectangle can be pruned by a bound on $x$ before any
primality test.

Specifically, for $[l,h)\times[s,t)$ one discards the entire
rectangle if $d l^2s^3\ge2^{34}$.  For the remaining rectangles,
iterate over $g$ and then $f$ in increasing order.  Skip $x>2^{34}$
and $x=7$.  For every other point read a two-bit selector with the
meanings listed below in order from 0 to 3.
\begin{center}
\begin{tabular}{lll}
\toprule
Target & Test & Bit widths after the selector\\
\midrule
$x+1$ & Simple prime & 9\\
$x^2+1$ & Simple prime & 18\\
$x+1$ & Rough divisor, $B=112$ & $34,17,12$\\
$x^2+1$ & Rough divisor, $B=16384$ & $69,35,24$\\
\bottomrule
\end{tabular}
\end{center}
The three widths in a divisor test are for $u,r,s$ in that order,
where the last parameter here is the cube-root witness.  Every
successful check rules out simultaneous weakness of the two targets.
Splitting at an integer boundary in either coordinate gives two
half-open rectangles whose conclusions imply the conclusion on their
union.  This explains the induction in
\lsrc{Erdos137/SquareGrid}{74}{26},
\lsrc{Erdos137/SquareGrid}{84}{27},
\lsrc{Erdos137/SquareGrid}{91}{28} and
\lsrc{Erdos137/SquareGrid}{98}{29}.

The four rectangles consist of 2,112 checked and 596 discarded
subrectangles in total.  As a count of the points within the size
bound, the respective sums
\[
 \sum_{g=1}^{2580}
 \left\lfloor\sqrt{\frac{2^{34}-1}{dg^3}}\right\rfloor
 \quad(d=1,2,3,6)
\]
are $336098$, $237114$, $193314$ and $136314$.  Of these points,
exactly one gives $x=7$, namely $(d,f,g)=(6,1,1)$.  Thus 902,839
witnesses are read.  The full rectangles give $x=7$, hence $N=49$
and $b=48$ by
\lsrc{Erdos137/SquareGrid}{105}{30} and
\lsrc{Erdos137/SquareTable}{8128}{31}.

\subsection{Covering all other coefficients}

For $A\ne1$ it is convenient to separate the factor coprime to 6 by
putting
\[
  U(u)=3u+\begin{cases}1&u\text{ even},\\2&u\text{ odd},\end{cases}
  \qquad c=D e^3,\qquad A=cU(u)^3 .
\]
The function $U$ is increasing and for every $t$ as in
\eqref{sh:budget} with $(t,6)=1$ one has $U(\lfloor t/3\rfloor)=t$
and $\lfloor t/3\rfloor<10923$.  The two possible residues of $t$
modulo six prove the identity
(\lsrc{Erdos137/ClassPlan}{12}{32}).

For each $(i,j,e)$ use an integer $M$ whose bit of index $r$, counting
from zero, permits $x\equiv r\bmod 6$ if that bit is set.  The rows
in Table~\ref{sh:plans} cover every combination allowed by
\eqref{sh:mask}.  For example $i=j=0$ forces $e=1$ and $x$ coprime
to six, giving $M=2^1+2^5=34$.  In general testing the two equivalences
for each divisor of 6 and each residue gives the table, as checked
in \lsrc{Erdos137/ClassPlans}{6127}{33}.

\begin{table}[htbp]
\centering
\caption{The sixteen lists of ranges for $A\ne1$. The last column counts
the ranges using the split on the upper neighbour.}
\label{sh:plans}
\begin{tabular}{rrrrrr}
\toprule
$i$&$j$&$e$&$M$&Ranges&Split\\
\midrule
0&0&1&34&1099&32\\
0&1&1&34&372&13\\
0&2&1&8&448&5\\
0&2&3&42&231&5\\
1&0&1&34&557&18\\
1&1&1&34&314&7\\
1&2&1&8&384&5\\
1&2&3&42&200&3\\
2&0&1&20&448&9\\
2&0&2&54&294&8\\
2&1&1&20&361&7\\
2&1&2&54&233&5\\
2&2&1&1&448&5\\
2&2&3&21&231&5\\
2&2&2&9&294&5\\
2&2&6&63&152&3\\
\midrule
\multicolumn{4}{r}{Total}&6066&135\\
\bottomrule
\end{tabular}
\end{table}

Each list consists of records $(l,h,R,P)$, representing
$l\le u<h$ and $1\le x\le R$.  The first left endpoint is 0,
each new left endpoint is the previous right endpoint and the last
right endpoint reaches at least 10923.  To check the inclusive upper
bound on $x$, put $t_0=U(l)$ and $N_0=c t_0^3(R+1)^2$ and check
\[
  N_0>2^{44},\qquad (N_0^2t_0^3)^5>2^{B_{ij}}.
\]
Then $x>R$ is impossible by monotonicity and \eqref{sh:budget}.
There is one permitted exception to this range test, namely
$(l,h,c)=(0,1,1)$, where $A=1$ throughout and the separate square
argument applies.  These checks establish that no admissible parameter
is lost.  See \lsrc{Erdos137/ClassPlan}{57}{34},
\lsrc{Erdos137/ClassPlan}{88}{35} and
\lsrc{Erdos137/ClassPlans}{6123}{36}.

\paragraph{Direct rows.}
For a record with $P=0$, enumerate its rectangle with $u$ outermost
and $x$ innermost.  Skip residues excluded by $M$.  At each remaining
point apply the following test for \eqref{sh:row}.  If $N\le3$, no
witness is needed.  Otherwise the low bit selects $m=N-1$ for zero or
$m=N+1$ for one.  Read the next two bits as an integer $q$.
For $q=0,1$ a prime witness uses 6 or 14 bits respectively.  For
$q=2$ a divisor witness uses $B=256$ and widths $(40,20,14)$.
For $q=3$ the next bit selects either $B=1024$ and $(50,25,17)$ or
$B=16384$ and $(70,35,24)$, in that order.  A successful test with
$N>3$ contradicts $W(m)$, proving \eqref{sh:row}.
This direct iteration checks 5,981,552 permitted positions across
19,759 rectangular pieces.  In particular the count of positions is
recovered by summing
\[
 (h-l)\sum_{\substack{0\le r<6\\\text{bit }r\text{ of }M\text{ set}}}
 \left\lfloor\frac{R+((-r)\bmod 6)}6\right\rfloor
\]
over these records.  The checker and the proof by consecutive
rectangular unions are given in
\lsrc{Erdos137/ClassWitness}{53}{37} and
\lsrc{Erdos137/ClassDirect}{16}{38}.

\paragraph{Split rows.}
For the 135 records with $P>0$ one checks
\[
  h=l+1,\qquad A R^2+1<(P+1)^3,\qquad A=c U(l)^3 .
\]
Here one can use $W(N+1)$ to avoid a long direct run.  Either
\begin{equation}\label{sh:split}
 d y^2=Ax^2+1\quad (d\mid6,\ y\ge1),
 \qquad\text{or}\qquad
 p^3\mid Ax^2+1\quad (5\le p\le P,\ p\text{ prime}).
\end{equation}
Indeed, if no prime at least five divides $N+1$ to exponent at least
three, then weakness forces every such prime that occurs to have
exponent two.  Extracting the primes of odd exponent therefore gives
a divisor $d$ of 6.  In the alternative case the upper bound on $p$
follows from the strict cube bound above.  This proves the split in
\lsrc{Erdos137/ClassSplit}{7}{39} and
\lsrc{Erdos137/ClassSplitTile}{25}{40}.

\subsection{The four Pell equations in each split row}

Fix $A,R,M$ and a divisor $d$ of 6.  A finite list of candidates for
$x$ is to contain the first coordinate of every solution of
\[
 F(x,y)=dy^2-Ax^2=1,\qquad 1\le x\le R,\quad y\ge1 .
\]
This assertion is checked before imposing the residue condition on
$x$.  If $Ad=h_0^2$, a solution would give
\[
 (dy-h_0x)(dy+h_0x)=d.
\]
The first factor would be a positive integer and the second strictly
greater than $d$, which is impossible
(\lsrc{Erdos137/ClassPell}{134}{41}).

For the other certificates, start with $u=(1,0)$ and $v=(0,1)$.
The assertion at a pair of rays concerns all positive integer
combinations $\alpha u+\beta v$ of first coordinate at most $R$.
A step may exchange the roles of the rays.  With the ray to be
changed denoted by $u$, the step specifies an integer $s>0$ and
$w=u+sv$.  It checks that $w_1\le R$, that $F(u)$ and $F(w)$ have
the same strict sign, and that $F(v)$ has the opposite strict sign.
If $F(w)=1$ it checks membership of $w_1$ in the candidate list.
The next pair is $w,v$ with the positions restored if necessary.
The last pair must satisfy $u_1+v_1>R$.

\begin{lemma}
A list passing these checks contains the first coordinate of every
solution in the prescribed range.
\end{lemma}
\begin{proof}
The assertion at the last pair is vacuous.  For a preceding step,
write $z=\alpha u+\beta v$ with $\alpha,\beta\ge1$.
If $\beta>s\alpha$ then $z=\alpha w+(\beta-s\alpha)v$ belongs to
the next pair.  If $\beta=s\alpha$ then $F(z)=\alpha^2 F(w)$, so
$F(z)=1$ forces $\alpha=1$ and the explicit membership test covers
the point.  If $\beta<s\alpha$, expand the quadratic form to obtain
\begin{align*}
 sF(z)={}&\alpha(s\alpha-\beta)F(u)+\alpha\beta F(w)\\
         &{}-s\beta(s\alpha-\beta)F(v).
\end{align*}
When $F(u)<0$ the right side is negative.  When $F(u)>0$ its first
two terms together are at least $s\alpha^2$ by integrality, and
the last term is strictly positive.  Thus $F(z)=1$ is impossible
in either case.  Backward induction proves the assertion at the
initial pair, which covers every positive $(x,y)$.
\end{proof}
The identity and the coverage proof are
\lsrc{Erdos137/ClassPell}{44}{42} and
\lsrc{Erdos137/ClassPell}{121}{43}.

The 540 equation records include 18 square-product exclusions.
The remaining records use 6,743 ray steps in total.  The candidate
lists contain 134 entries counted with multiplicity.  Keeping the
residues permitted by $M$ leaves 46 entries.  Two give $N=2$ or $3$.
For the others, 34 pass the prime rejection on $N-1$ and ten further
entries pass the divisor rejection on $N-1$ with $B=2048$.
Thus the lower neighbour alone suffices at this point.
The check for the presence of all four records matches $A,d,R,M$
for each equation.  This prevents using an equation checked over too
short an interval or with a different residue mask.  See
\lsrc{Erdos137/ClassPellRows}{668}{44},
\lsrc{Erdos137/ClassPellRows}{698}{45},
\lsrc{Erdos137/ClassPellEnd}{35}{46} and
\lsrc{Erdos137/ClassSplitPlans}{18}{47}.

\subsection{Covering the prime cubes}

For the second alternative of \eqref{sh:split}, consider a prime
$p\ge5$.  A root of $Ax^2+1\equiv0\pmod{p^3}$ forces $p\nmid Ax$.
Since $(-A)x^2\equiv1\pmod p$, Fermat's theorem gives
\begin{equation}\label{sh:euler}
 (-A)^{(p-1)/2}\equiv1\pmod p.
\end{equation}
One may therefore certify exclusion by $p\mid A$ or by failure of
\eqref{sh:euler}.  The modular power uses repeated squaring with
one recursion step per exponent bit
(\lsrc{Erdos137/ClassRange}{85}{48},
\lsrc{Erdos137/ClassSplit}{93}{49}).
Otherwise a positive root $r<p^3$ is checked directly.  For any
other root $x$ we have
\[
 p^3\mid A(x-r)(x+r).
\]
The prime $p$ cannot divide both $x-r$ and $x+r$ since it does
not divide $2x$.  As $p\nmid A$, a single factor must contain the
entire cube.  Consequently $x\bmod p^3$ is either $r$ or $p^3-r$
(\lsrc{Erdos137/ClassSplit}{118}{50}).

For each of these two residues $r'$ iterate over
\[
 x=r'+p^3j,\qquad 0\le j<\lfloor R/p^3\rfloor+1 .
\]
One may skip a progression if $r'>R$.  Within a progression skip
$x>R$ and residues forbidden by $M$.  Every remaining term is tested
by the same two-neighbour procedure as in a direct row.  Indeed,
$j=\lfloor x/p^3\rfloor$ for any required $x$, so the common upper
endpoint for the two progressions suffices.  The formal verification
allows each progression to be partitioned into adjacent pieces
(\lsrc{Erdos137/ClassCube}{38}{51} and
\lsrc{Erdos137/ClassCube}{75}{52}).

To include all necessary primes, check every $p=U(u)$ for
$1\le u<\lfloor P/3\rfloor+1$.  This may include an extra integer
greater than $P$.  At an index one can supply a proper factor of
$p$, checked by division, since the conclusion at that index is
conditional on primality.  Otherwise supply either the exclusion
above or a checked root with its two progressions.  In a packed batch,
an initial zero bit requests an 11-bit factor, and an initial one
bit is followed by a bit selecting exclusion or a 64-bit root.
For a supplied positive root, read the progression for $r$ first and
then that for $p^3-r$.  In long progressions the same proof can be
given at a single index using separate pieces.  See
\lsrc{Erdos137/ClassCubeBatch}{25}{53},
\lsrc{Erdos137/ClassCubeBatch}{47}{54} and
\lsrc{Erdos137/ClassCubeBatch}{54}{55}.

For example, in the first split record of row $(0,0,1)$,
$t=5$, $A=125$, $R=336413832$, $M=34$ and $P=2418536$.
The prime 5 divides $A$.  For 7 the certificate uses
$125\cdot15^2+1=82\cdot343$.  Thus the two residues are 15 and
328 modulo 343, each with indices in $[0,980799)$.
This instance appears in \lsrc{Erdos137/Cube001Row001}{92}{56}.

The index count over the split records is
$\sum\lfloor P/3\rfloor=14{,}131{,}828$.  The packed batches
account for $10{,}670{,}586$ factor checks, $1{,}733{,}937$
exclusions and $1{,}727{,}117$ positive root records.
The remaining 188 indices use separately supplied roots.
Across both formats the number of permitted progression positions
tested is $4{,}250{,}875$, counting each visit.  These totals describe
the size of the computations.  The proof of exhaustiveness uses
the checked endpoints of each piece and the implication at each
index.

\subsection{Assembly of the classification}

The Pell and prime-cube checks together prove \eqref{sh:row} on
every split record.  The direct checks supply the same conclusion
on all records with $P=0$.  For each list in Table~\ref{sh:plans}
the two proofs combine by \lsrc{Erdos137/PlanJoin}{8}{57}.
Then \lsrc{Erdos137/FiniteDone}{9}{58} and
\lsrc{Erdos137/ClassPlans}{6133}{59} yield \eqref{sh:row}
for every admissible $A\ne1$.  In this case a restricted triple
therefore has $N=2$ or $N=3$.  For $A=1$ the square certificate
gave $N=49$.  Subtracting one gives the three stated starts,
completing Proposition~\ref{sh:classification} by
\lsrc{Erdos137/FiniteDone}{37}{60}.

This is the direction of classification used in the proof.
For the final deduction, a hypothetical powerful block of
length at least three first has length at most twelve by the result
for $k\ge13$.  The short-interval argument then contradicts its
existence.  In \lsrc{Application}{533}{61} the only
remaining premise is the triple classification, and
\lsrc{Application}{602}{62} supplies it from \eqref{sh:height}.

\section{Blocks of length at least thirteen}\label{sec:long}

Write $m=k-1$, $X=a+m$, $H=\log X$, and $B=\prod_{i=0}^m(a+i)$.
All logarithms in this section are natural and all terminating decimals denote rationals.
Call $p$ a witness if $p$ is prime and $p\mid B$ but $p^2\nmid B$.
In particular, a prime $p\ge k$ dividing just one term to exponent one
is a witness, since the difference of two positions is at most $m$.
See \lsrc{Erdos137/Near}{7}{63}.

\begin{proposition}\label{lg:target}
Every block with $a\ge1$ and $k\ge13$ has a witness.
\end{proposition}

The proof uses two complementary bounds. At large $a$, a spectral inequality
limits the contribution of the largest prime powers in the block. A lower
bound from the factorial forces a contradiction. At small $a$, finite
certificates locate a witness. The following table lists the ranges in
the order in which \lsrc{Application}{513}{64} reduces to previously proved
cases. The middle column gives the last start needed in the finite part.
The square range $X\le k^2$ has a separate elementary argument.
\[
\begin{array}{rcc}
\toprule
 k & \text{start cutoff} & \text{comparison above the cutoff and }X>k^2\\
\midrule
13 & 2^{47} & \text{radius }5/2\\
14 & 2^{35} & \text{variable weights}\\
15,16 & 2^{26} & \text{variable weights}\\
17\text{--}34 & 2^{18} & \text{variable weights}\\
35\text{--}127 & 2^{18} & \text{uniform weights, finite table}\\
128\text{ and above} & 2^{18} & \text{uniform weights, analytic bound}\\
\bottomrule
\end{array}
\]

\subsection{The initial range and the square range}

When $X\le 2k$, Bertrand's postulate with $\lfloor X/2\rfloor$ supplies
a prime in $(X/2,X]$. It lies in our block and has no second multiple
there. This is \lsrc{Erdos137/Near}{12}{8}.

Here is the finite argument for $a\le2^{18}$.
For starts in $[c,b]$ and lengths in $[u,v]$, a record $(w,p)$ with
\[
 c\le w<c+u,\qquad p\ge v,\qquad p\parallel w
\]
certifies all starts from $c$ through $\min(w,b)$, provided $p$ is prime.
Repeat with $c=w+1$ until $c>b$. The checker reads $p$ in the low
11 bits and $w$ in the next 19 bits, checks the conditions and passes
the remaining bits to the next step. Induction on the record count
proves coverage. A variant uses 19 bits for each field and asserts the existence of
such a term within the first $u$ positions. See \lsrc{Erdos137/Certificate}{44}{65}
and \lsrc{Erdos137/WindowCheck}{31}{66}.
The following inclusive ranges suffice after the Bertrand case.
\[
\begin{array}{cl}
\toprule
 {[u,v]}&\text{starts}\\
\midrule
{[13,17]}&[5,262144]\\
{[17,34]}&[21,262144]\\
{[17,19]}&[19,20]\\
{[35,127]}&[93,262144]\\
{[35,67]}&[37,92]\\
{[68,127]}&[70,92]\\
\bottomrule
\end{array}
\]
The first row is the window certificate in \lsrc{Erdos137/SmallBox}{7688}{67}.
For the remaining rows see \lsrc{Erdos137/Lower}{774}{68} and
\lsrc{Erdos137/Middle}{774}{69}. Indeed $X>2k$ implies $a\ge k+2$,
so no gap is left at the small endpoints. For $k\ge128$ in this
case, $a\ge130$ and $a>k$. A list of primes covers
$130\le a\le262144$ by $a\le p<a+128$, advancing to the start $p+1$
after each prime. The checker can certify primality of an integer
$2\le p<513^2$ from $\gcd(p,512!)=1$. Thus $p$ is itself a term and a
witness. See \lsrc{Erdos137/PrimeCover}{35}{70} and
\lsrc{Erdos137/AllLengths}{200}{71}.

Suppose next that $a>2^{18}$ and $2k<X\le k^2$. We include the
restricted binomial argument since the formal proof establishes the
large-prime step itself. If all prime factors of $\binom Xk$ are at
most $k$, they are at most $M=\min(k,\lfloor X/3\rfloor)$.
Indeed, for $X/3<p\le k$ the first factorial quotient has valuation
$2-1-1=0$ and $p^2>X$. More generally,
$p^{v_p(\binom Xk)}\le X$ by counting carries. Choose integers $t,d$
so that $p>t$ implies $p^{d+1}>X$. Using $\prod_{p\le M}p\le4^M$,
\[
 (X/(2k))^k\binom{2k}k\le\binom Xk\le X^t4^{Md}.
\]
The left inequality follows by comparing the $k$ factors $X-i$ with
$2k-i$. Since $4^k<k\binom{2k}k$ for $k\ge4$, this gives
\begin{equation}\label{lg:bin}
 k\log(X/(2k))+2k\log2 < (t+1)\log X+2Md\log2.
\end{equation}
See \lsrc{Erdos137/Binomial}{9}{72} and \lsrc{Erdos137/Ratio}{7}{73}.

If $X\le128k$, take $(t,d)=(\lfloor\sqrt X\rfloor,1)$.
For $X\ge 2^{18}$,
$(\sqrt X+1)\log X\le X\log2/27$, by setting
$y=\sqrt X\ge512$. Use $\log y\le9\log2+y/512-1$,
so $\log X\le13y/512$ and $y+1\le513y/512$. On $2\le x=X/k\le128$ one has
\[
 x/27+2\min(1,x/3)\le \log_2(x/2)+2.
\]
To see this, split at $5/2,4,16,64$ and use the respective lower
bounds $0,1/4,1,3,5$ on $\log_2(x/2)$ in the five intervals.
In the first use $\min(1,x/3)\le x/3$ and in the others use $1$. These are the bounds of
\lsrc{Erdos137/LogBounds}{13}{74} and \lsrc{Erdos137/Ratio}{42}{75}.
If $X>128k$, take $(t,d)=(\lfloor\sqrt k\rfloor,3)$.
Then $k\ge512$ and $(\sqrt{k}+1)\log X\le 2(\sqrt{k}+1)\log k\le k\log2$
by putting $y=\sqrt k\ge22$, using $\log y\le4\log2+y/16-1$
and hence $4\log y\le3y/5$ and $y+1\le23y/22$. The two sides of \eqref{lg:bin}
are respectively at least $8k\log2$ and at most $7k\log2$.
Both cases contradict \eqref{lg:bin}. A prime $p>k$ dividing
$\binom Xk$ divides $B$, and $p^2>X$ makes it a witness.
See \lsrc{Erdos137/Square}{10}{76} and \lsrc{Erdos137/Square}{45}{77}.

\subsection{Weights at positions of maximal valuation}

Assume henceforth for the analytic argument that $B$ is powerful,
$a>2^{18}$ and $X>k^2$. For each prime $p$, choose $j(p)\in[0,m]$
maximizing $v_p(a+i)$. Write $e_p=v_p(a+j(p))$, and put
\[
 c_p=\begin{cases}e_p\log p&e_p\ge2,\\0&e_p<2,\end{cases}
 \qquad A_i=\sum_{j(p)=i}c_p,\qquad
 A=\log B-\log(m!)-\log\prod_{p\le m}p .
\]
All sums over $p$ below may be restricted to prime divisors of $B$
unless a different range is specified. We claim
\begin{equation}\label{lg:peak}
 0\le A_i\le H,\qquad \sum_i A_i\ge A,\qquad
 \log B\ge kH-1 .
\end{equation}
Indeed the selected powers at $i$ have product dividing $a+i$.
For $i\ne J=j(p)$, the prime power $p^{v_p(a+i)}$ divides $|i-J|$,
so the omitted powers at $p$ divide $J!(m-J)!$, a divisor of $m!$.
If $e_p=1$, powerfulness forces a second multiple and hence $p\le m$.
The primorial accounts for this extra omitted factor. Finally
$\log(X/(a+i))\le m/a$ and $km\le a$.
See \lsrc{Erdos137/Active}{10}{78}, \lsrc{Erdos137/Active}{27}{79},
\lsrc{Erdos137/LogMass}{25}{80}, \lsrc{Erdos137/LogMass}{44}{81}
and \lsrc{Erdos137/LogBlock}{8}{82}.

\subsection{The spectral comparison used for a block}

We state the specialization of the OpenAI Beal spectral inequality
needed here, retaining the metric and local hypotheses in the derivation.
Let $0<q<1$ and let $0\le l\le u_i\le r$ for $0\le i\le m$. Put
\[
 R_b(t)=b+(t-m/2)^2/b,\qquad
 G_q(x)=x\log q+\sum_{\alpha\in\{1/2,3/2\}}
 \int_0^{-\log q}\min(x,\alpha e^{-t})\,dt,
\]
\[
 F_i=G_q(u_i)-\tfrac12u_i\log R_b(m-i),\qquad
 E_q=2\big[-(1-q)(\gamma+\log(2\pi))-q\log q-(1-q)\log(1-q)\big],
\]
where $\gamma$ denotes Euler's constant.

\begin{lemma}\label{lg:comp}
Take $b=m/4$, or take $b=5/2$ when $m=12$. If
\begin{equation}\label{lg:stable}
 2(1-q)<lA-2rH ,
\end{equation}
then
\begin{equation}\label{lg:spectral}
 \sum_i A_iF_i\ \le\ C_b(H,q):=(1-q)(2H-\log b-2\log q)+E_q.
\end{equation}
\end{lemma}
\begin{proof}
Use the spectral theorem \lsrc{OAI/NumberTheory/Beal/SpectralBound/Inequality}{21}{83}
over the totally complex Galois field $K=\mathbb Q(\zeta_4)$.
The band runs from $1$ to $1/q$, with width $W=1-q$ and logarithmic
length $-\log q$. Use a nonzero integral row $z=n(X,1)$ with $n>0$
integral. An integral matrix $T$ with two columns contains every
Galois conjugate of $z$ as a row and has two designated zero rows.
Here all rows are rational, so the conjugates share a slot. Put
$\Xi=I+T^*T$ and $J=\tfrac12\log\det\Xi$. At a finite place $v$
above $p$ take $h=m-j(p)$ and choose the flag
\[
 \begin{pmatrix}h&1\\-1&0\end{pmatrix},
 \qquad (w,c,d)=(u_{j(p)}c_p,c_p,c_p/2).
\]
This matrix has determinant one, $w,c\ge0$ and $d\le c$.
Only finitely many flags have nonzero parameters.
The pivot is $n$ and the slope is $h-X=-(a+j(p))$.
The local conditions bound the ordinary valuation and the valuation
of every first jet of the slope below by $c/\log p$ and $d/\log p$.
In the notation of \lsrc{OAI/NumberTheory/Beal/Jets}{29}{84}, a jet
is a map from the $p$-adic algebraic closure to its completion whose
additive and Leibniz errors have norms bounded by
$\max(|x|_p,|y|_p)$ and $|x|_p|y|_p$, respectively.
For an integer of valuation $e\ge2$ the jet valuation is at least
$e-1\ge e/2$. For $e<2$ we use integrality of both quantities.
See \lsrc{Erdos137/Local}{16}{85} and \lsrc{Erdos137/Flags}{30}{86}.

For every nonzero row $(s,t)$ over $K$, stability asks that the
weighted sum of $w/2$, with sign reversed where $ht-s=0$, have a
uniform lower bound strictly above $W$. Place weights $\lambda_v$
above each $p$ add to one. At most one value of $h$ can reverse the
sign. Its total weight in $w$ is at most $rH$, while the total before
signs is at least $lA$ by \eqref{lg:peak}. Thus \eqref{lg:stable}
suffices. See \lsrc{Erdos137/PrimeLift}{21}{87},
\lsrc{Erdos137/BlockStable}{20}{88} and \lsrc{Erdos137/Input}{52}{89}.

For this input, with $\alpha_h=(h,1)$, the metric penalty and local
integral are
\[
 S_h=\tfrac14\log\det\Xi+\tfrac12\log(\alpha_h\Xi^{-1}\alpha_h^t),
 \qquad
 \psi_v=\int_1^{1/q}\min(w,2c/y-w,d/y)\,\frac{dy}{y}.
\]
The conclusion of the cited theorem is
\[
 \sum_v\lambda_v\big(\psi_v+2W\delta_v-wS_h\big)
 \le W(J-2\log q)+E_q ,
 \qquad \delta_v=-\log\max(|nX|_v,|n|_v).
\]
Here $E_q$ is the band term after simplification
(\lsrc{Erdos137/Fee}{19}{90}). The product formula gives
$\sum_v\lambda_v\delta_v=\log n$ over the finite places. Substituting $y=e^t$ and using
\[
 \min(x,2/y-x,1/(2y))=\min(x,1/(2y))+\min(x,3/(2y))-x
\]
gives $\psi_v=c_pG_q(u_{j(p)})$, also when $c_p=0$.
This is the reduction of \lsrc{Erdos137/Reduction}{21}{91}.

It remains to choose the integral rows. The desired matrix has the form
\[
 \Xi=s\begin{pmatrix} b+(m/2)^2/b&m/(2b)\\m/(2b)&1/b\end{pmatrix}.
\]
Then $\det\Xi=s^2$ and $\alpha_h\Xi^{-1}\alpha_h^t=R_b(h)/s$,
so $S_h=\tfrac12\log R_b(h)$. For $b=m/4$ take $n=4m$ and append
to $z$ the rows
\[
 (8mX-5m^2,16X-8m),\quad 7\times(m,2),\quad
 2\times(m,1),\quad(0,1),\quad(m^2-1)\times(1,0).
\]
Here multiplicities denote repeated rows. Direct multiplication
gives $s=n^2R_b(X)+8m$. For $m=12$, $b=5/2$, take $n=10$ and use
\[
 (24X-169,4X-24),\quad 6\times(7,1),\quad(6,1),\quad7\times(1,0).
\]
This gives $s=n^2R_b(X)+20$. Include the two zero rows in either
construction. In both cases $s/n^2\le X^2/b$ by $X\ge m+1$.
Consequently $J-2\log n\le2H-\log b$, proving \eqref{lg:spectral}.
See \lsrc{Erdos137/Gram}{61}{92}, \lsrc{Erdos137/Geometry}{83}{93},
\lsrc{Erdos137/Radius}{96}{94}, \lsrc{Application}{55}{95}
and \lsrc{Application}{448}{96}.
\end{proof}
\subsection{Uniform weights and the infinite tail}

Set $b=m/4$ and $l=r=u_i=2q$. Integrating up to the two break points
in $G_q$ gives, for $q\le1/24$,
\begin{equation}\label{lg:uniform}
 F_i=q\left(2+\log\frac{9}{256q^2 R_b(m-i)}\right).
\end{equation}
Indeed, for $\alpha q\le x\le\alpha$, the clipped integral with
parameter $\alpha$ is $x\log(\alpha/x)+x-\alpha q$.
For later use, if $x\le\alpha q$ it is $-x\log q$.
See \lsrc{Erdos137/Gain}{12}{97} and \lsrc{Erdos137/MidGain}{13}{98}.
Also, for $x>0$,
\[
 -x\log x\le x(n\log 2-1)+2^{-n}
\]
by applying $\log y\ge1-1/y$ to $y=2^nx$. Apply this with $n=5$
for $q\le1/40$ and $n=4$ for $q\le1/24$, and with $n=0$ for
$1-q$. Using $\gamma+\log(2\pi)\ge2.2$ gives
$E_q\le-4$ and $E_q\le-3.8$, respectively.

\paragraph{Lengths $k\ge128$.}
Take $q=1/(6\sqrt m)\le1/40$.
By $R_b(m-i)\le 5m/4\le(3/(16q))^2$, \eqref{lg:uniform} gives
$F_i\ge2q$. Since $bq^2=1/144$ and $\log144<5$,
$C_b(H,q)\le2H+1$. These are
\lsrc{Erdos137/BetterGain}{18}{99} and \lsrc{Erdos137/BetterCost}{58}{100}.
Pair the factors $i$ and $m+1-i$ in two copies of $m!$.
This gives $(m!)^2 4^m\le k^{2m}$. Combining with
$\prod_{p\le m}p\le4^m$ and \eqref{lg:peak} yields
\[
 A\ge kH-1-k(\log k+0.694).
\]
Put $U=kq$ and $L=\log k$. As $k\le36U^2$, one has $U\ge1.88$,
$k\le128(U/1.88)^2$ and hence
$L\le4.86+1.1(U-1.88)$. We have $H\ge12.47$ and $2L\le H$.
It follows that
\[
 U(H-L-0.694)>H+0.525.
\]
For $U\ge2.4$ use $2.4(H/2-0.694)>H+0.525$.
For $1.88\le U<2.4$, expand around $1.88$, using
$H-L-0.694\ge1.88\cdot1.1$ in the term multiplied by $U-1.88$.
The resulting lower bound is $1.88(H-4.86-0.694)>H+0.525$.
Thus $2qA>2H+1$ and $2q(A-2H)>2(1-q)$.
The latter verifies \eqref{lg:stable}. The former implies
$\sum A_i F_i\ge2qA>C_b(H,q)$, contradicting \eqref{lg:spectral}.
See \lsrc{Erdos137/BetterMass}{31}{101},
\lsrc{Erdos137/BetterReal}{29}{102} and \lsrc{Application}{75}{103}.

\paragraph{Lengths $35\le k\le127$.}
Here a lower bound on the sum of the $F_i$ is more useful than
their minimum. The following recipe reconstructs the 93 triples
$(d,e,w)$ in \lsrc{Erdos137/MidTable}{927}{104} by integer arithmetic.
Use $d=\lceil\sqrt m\rceil$, and define
\[
 P_i=4\big[m^2+4(m-2i)^2\big],\qquad
 Q_m=\prod_{\substack{2\le i\le m\\
 i\in\{2,3,5,7,11\}\ \mathrm{or}\ \gcd(i,11!)=1}} i .
\]
Take the largest $e\ge0$ and the smallest $w\ge0$ satisfying
\[
 2^e\prod_{i=0}^m P_i\le (9md^2)^k,\qquad m!\,Q_m\le2^w.
\]
For example $m=34$ gives $(6,6,166)$. Each prime up to $m$ occurs
in $Q_m$. Set $q=1/(4d)$, $T=d^2/m$, $D=1+0.694w$.
Then $q\le1/24$ and $A\ge kH-D$. Since the logarithm in
\eqref{lg:uniform} has argument $9md^2/P_i$,
\[
 \sum_i F_i\ge q(2k+0.693e)=:L_0,\qquad
 F_i\le q(2.82+T-1)=:M_0 .
\]
For the upper bound use $R_b\ge m/4$, $\log(9/4)\le0.82$ and
$\log T\le T-1$. The deficit calculation
\[
 \sum_i A_iF_i=H\sum_iF_i-\sum_i(H-A_i)F_i\ge HL_0-M_0D
\]
uses only $H-A_i\ge0$, $M_0\ge0$ and $\sum_i(H-A_i)\le D$.
See \lsrc{Erdos137/FiberSum}{9}{105},
\lsrc{Erdos137/MidGain}{35}{106} and \lsrc{Erdos137/MidReal}{8}{107}.
On the other hand $\log(1/(bq^2))=\log(64T)\le4.16+T-1$, whence
\[
 C_b(H,q)\le C^*(H):=(1-q)(2H+4.16+T-1)-3.8 .
\]

For clarity, the remaining 93 checks are the following exact tests,
with $H_0=12.47$. For each integer $m=34,\ldots,126$ use the above
recipe and check
\begin{align*}
 2(1-q)&<L_0,\\
 2(1-q)&<2q\big((k-2)H_0-D\big),\\
 C^*(H_0)&<H_0 L_0-M_0D .
\end{align*}
These are the last three integer comparisons in
\lsrc{Erdos137/MidNat}{44}{108} after clearing denominators.
For example the first is $8000d<2000k+693e+2000$.
The second inequality persists for $H\ge H_0$ because $k>2$,
and the third persists by the first. We have both stability and a
strict contradiction to \eqref{lg:spectral}.
See \lsrc{Erdos137/MidCost}{39}{109},
\lsrc{Erdos137/MidReal}{24}{110} and \lsrc{Application}{153}{111}.

\subsection{Position-dependent weights for lengths thirteen through thirty-four}

The next estimates hold above the respective start cutoffs of the first
table. The following four rows give all parameters, writing $h=\log a$
and $h_0$ for its certified lower bound.
\[
\begin{array}{rccccc}
\toprule
 k& b&q&l&r& h_0\\
\midrule
17\text{--}34&m/4&2/25&0.07&0.18&12.47\\
15,16&m/4&2/25&0.07&0.18&18\\
14&m/4&2/25&0.10&0.19&24.26\\
13&5/2&3/32&0.12&0.22&32.57\\
\bottomrule
\end{array}
\]
For the first three rows we have $m!\le 2^{6m}$ and
$\prod_{p\le m}p\le4^m$, so $A\ge kH-1-5.6m$. Substitution at the
least $m$ in each row and $H\ge h_0$ verifies \eqref{lg:stable}.
For $k=13$ use $12!\le2^{29}$, giving
$A\ge13H-1-53\log2$. See \lsrc{Erdos137/SmallMargin}{8}{112},
\lsrc{Erdos137/Teen}{74}{113}, \lsrc{Erdos137/LastTwo}{88}{114}
and \lsrc{Erdos137/RadiusData}{20}{115}.

\paragraph{Local weights.}
We give a compact way to regenerate the integer data checked in Lean.
Put $M=10^6$, $R=R_b(m-i)$ and for each $0\le i\le m$ take
\[
 s_i=\frac1{2\sqrt R},\qquad
 U_i=\left\lfloor M\min\left(s_i,\sqrt{\tfrac{3q}{2}s_i}\right)\right\rfloor,
 \qquad u_i=U_i/M .
\]
Equivalently take the largest integer $U_i\ge0$ with
$4RU_i^2\le M^2$ and $16RU_i^4\le9q^2M^4$.
The formalization stores explicit integers in base $10^8$,
the least significant digit first. Its proof only needs the following
inequalities, so optimality of a weight plays no role. In all rows
$l\le u_i\le r$ and $q/2\le u_i\le1/2$. Put $x=u_i$ and define
$g_i=V_i/M$ by the first column of the following identities:
\[
\begin{array}{ccl}
\toprule
 g_i &\text{condition}& F_i-g_i\\
\midrule
 x-q/2 & x\le3q/2 & x\log\big(1/(2x\sqrt R)\big)\\
 2x-2q & x\ge3q/2 & x\log\big(3q/(4x^2\sqrt R)\big)\\
\bottomrule
\end{array}
\]
The identities follow by the two clipped integrals used for
\eqref{lg:uniform}. Each difference is nonnegative by the corresponding
squared or fourth-power test. See \lsrc{Erdos137/SmallNat}{6}{116},
\lsrc{Erdos137/SmallPoint}{16}{117}, \lsrc{Erdos137/RadiusPoint}{32}{118}
and \lsrc{Erdos137/RadiusPoint}{48}{119}.

\paragraph{Accounting for omitted prime powers.}
For each prime $p\le m$, let $D_p$ be the maximum over $0\le J\le m$
of the following integer quantities, including the second quantity
only when $k<p^2$:
\[
 \sum_{i\ne J}V_i v_p(|i-J|),\qquad
 \sum_{i\equiv J\pmod p} V_i .
\]
Both sums are over positions $0,\ldots,m$. As $m\le33$, five tests for
divisibility by $p$ suffice at each nonzero distance. For $e_p\ge2$
the first sum with $J=j(p)$ bounds all the omitted exponents weighted by
$V_i$. For $e_p=1$ the second sum includes the peak as well. In that
case $p\le m$ by powerfulness and $k<p^2$ because a full period would
contain a multiple of $p^2$. This proves
\begin{equation}\label{lg:weight}
 \sum_i A_iF_i\ge \sum_i A_ig_i\ge
 h\sum_i g_i-\sum_{p\le m}\frac{D_p}{M}\log p
\end{equation}
by expanding $\sum_i g_i\log(a+i)$. The prime sums here and below run
only over primes. See \lsrc{Erdos137/PeakLoss}{10}{120},
\lsrc{Erdos137/SmallVal}{12}{121} and \lsrc{Erdos137/GlobalLoss}{15}{122}.

\paragraph{Rational bounds for the comparisons.}
For the successive primes $2,\ldots,31$ the following integers $P_p$
are upper bounds for $1000\log p$:
\[
 694,\ 1099,\ 1610,\ 1946,\ 2398,\ 2565,\ 2834,\ 2945,\
 3136,\ 3368,\ 3434 .
\]
For verification reduce by powers of two to $1\le y\le2$,
put $z=(y-1)/(y+1)$ and use
\[
 S=2\sum_{j=0}^6\frac{z^{2j+1}}{2j+1},\qquad
 S\le\log y\le S+\frac{2z^{15}}{15(1-z^2)}.
\]
Integration of $2/(1-z^2)$ gives the stated remainder.
For the dyadic part use $0.693147180<\log2<0.693147181$.
These bounds also follow by continuing the same series through degree
$19$ at $z=1/3$.
This verifies \lsrc{Erdos137/SmallLogs}{48}{123} with the
bounds of \lsrc{Erdos137/LogCert}{67}{124}.
We also use $\gamma+\log(2\pi)\ge2.415$. Indeed
$\sum_{i=1}^{32}1/i-\log32-1/64\ge0.57713$ is a lower bound for
$\gamma$ by the trapezoidal estimate on each subsequent unit interval.
Also $2\pi>4\cdot1.570796$ gives $\log(2\pi)\ge1.83787$
by the same series. These bounds give \lsrc{Erdos137/SmallCost}{72}{125}.

In the first three rows of the parameter table one gets
\[
 C_{m/4}(H,2/25)\le1.84H-0.92\log(m/4)+0.762.
\]
In the last row $C_{5/2}(H,3/32)\le1.8125H-0.293$.
For the first inequality reduce the logarithms of $q$ and $1-q$
to $32/25$ and $46/25$. For the second use $3/2$, $29/16$ and $5/4$
for $q$, $1-q$ and $b$, respectively.
See \lsrc{Erdos137/SmallRHS}{8}{126} and \lsrc{Erdos137/RadiusRHS}{7}{127}.

\paragraph{Final table tests.}
Let $V=\sum_i V_i$ and $D=\sum_{p\le m}D_pP_p$. We have
$H\le h+0.0002$ from $m\le33$ and $a>2^{18}$.
For $k=17,\ldots,34$, $k=15,16$, and $k=14$, respectively, put
$\eta=0.512,0.387,0.321$. In the same order
$\log(m/4)$ is at least $1.386$, $1.25$ and $\log(13/4)$, giving
$C_{m/4}(H,2/25)\le1.84h-\eta$. For every row of these three groups
the exact tests are
\begin{equation}\label{lg:table}
 V\ge1840000,\qquad
 D<(V-1840000)(1000h_0)+10^9\eta .
\end{equation}
Thus \eqref{lg:weight} is strictly greater than the cost at $h_0$
and the inequality persists for $h\ge h_0$. In detail, the
linear lower bound $hV/M-D/10^9$ exceeds $1.84h-\eta$.
The tables and their transfers to the real inequality are in
\lsrc{Erdos137/SmallTable}{177}{128}, \lsrc{Erdos137/SmallReal}{36}{129},
\lsrc{Erdos137/Teen}{36}{130} and \lsrc{Erdos137/LastTwo}{54}{131}.

For $k=13$ the first seven $U_i$ are
\[
 121626,\ 141022,\ 153521,\ 168726,\ 186346,\ 203196,\ 210877 ,
\]
with $U_{12-i}=U_i$. The check gives $V=1920000$ and $D=3723606429$.
Since $h\ge32.57$,
\[
 1.92h-3.723606429>1.8125(h+0.0002)-0.293.
\]
See \lsrc{Erdos137/RadiusData}{54}{132}. This contradicts
\eqref{lg:spectral} in the last row as well. The applications are
\lsrc{Application}{231}{133}, \lsrc{Application}{295}{134},
\lsrc{Application}{396}{135} and \lsrc{Application}{461}{136}.
The auxiliary estimate \lsrc{Application}{392}{137} at $2^{55}$
does not enter this last deduction.
\subsection{Completing the finite ranges}

In the next two arguments write $n=a-1$. A bit vector represents a set of
indices, with bit $i$ equal to one precisely for membership. A periodic
pattern of length $P$ can be repeated $2^d$ times by $d$ doublings,
each appending a copy shifted by the current length. Induction gives
the bit at $i$ from the original bit at $i\bmod P$ within this span.
The checkers verify span bounds before using a pattern. A failed
precondition keeps all candidates. See \lsrc{Erdos137/BitTile}{22}{138}.

\paragraph{Lengths 15 and 16.}
For $2^{18}<a\le 2^{26}$ use 64 consecutive segments of $2^{20}$
starts beginning at $262145$. The checked range extends through
$67371008$. For every prime $17\le p\le157$, keep a start only if
\[
 n\bmod p < p-15\qquad\text{or}\qquad n\bmod p^2\ge p^2-16 .
\]
The first alternative says the first fifteen terms miss $p$.
The second allows a multiple of $p^2$ in the first sixteen.
Without either alternative, $p$ is a witness for both lengths.
The patterns have periods $p$ and $p^2$ with the initial shift
determined by the first $n$ in the segment.
The intersection of these sets is checked for equality to the set
given by explicit triples $(i,t,p)$ for each segment. A triple
contributes bit $i$ only if $t<15$, $p$ is prime, $p\ge17$ and
$p\parallel a+t$ at that start. There are 1,055 triples altogether.
Equality removes every remaining possibility. See
\lsrc{Erdos137/BitMask}{22}{139}, \lsrc{Erdos137/BitProof}{34}{140}
and \lsrc{Erdos137/BitTable}{388}{141}.

\paragraph{Length 14.}
It suffices to handle $0\le n<2^{35}$. In a powerful block, a prime
with just one multiple among $n+1,\ldots,n+14$ must have its square
dividing that multiple. For $p=13$ there are two multiples only if
$n\bmod13=12$. For $p=11$ there are two only if $n\bmod11\ge8$.
Thus a necessary condition is
\[
 \begin{aligned}
 &n\bmod13=12 &&\text{or}&& n\bmod169\ge155,\\
 &n\bmod11\ge8 &&\text{or}&& n\bmod121\ge107.
 \end{aligned}
\]
The simultaneous test retains 1,025 residues $r$ modulo
$S=13^2\cdot11^2=20449$. Write $n=r+Si$. Each row checks
$0\le i<1680265=\lceil 2^{35}/S\rceil$, which suffices even for $r=0$.
See \lsrc{Erdos137/Pair14}{62}{142} and \lsrc{Erdos137/StrideProof}{35}{143}.

For every prime $17\le p\le179$ mark the indices
\[
 i\equiv-(r+1+t)S^{-1}\pmod P,\qquad 0\le t<14,\quad P=p,p^2,
\]
checking each supplied modular inverse by multiplication. Keep an
index if it is unmarked for $p$ or marked for $p^2$. Every other
index has a witness. Intersect these sets and compare with the
explicit witnesses as above, now with $t<14$.
The 1,025 lists contain 58,159 triples in total. The extra prime
$1009433$ is certified by a gcd with $1004!$, since its integer
square root is $1004$. The range proof checks the gaps between
successive included residues against the necessary condition.
See \lsrc{Erdos137/Stride}{64}{144}, \lsrc{Erdos137/StrideExtra}{7}{145},
\lsrc{Erdos137/StrideProof}{56}{146}, \lsrc{Erdos137/StrideTable}{6154}{147}
and \lsrc{Erdos137/StrideProof}{76}{148}.

\paragraph{Length 13.}
Take $2^{18}<a\le 2^{47}$. There is an index $1\le i\le11$ such
that, with $y=a+i$,
\[
 \gcd(y,30)=1,\qquad
 (7\nmid y\ \text{or}\ i=6),\qquad
 (11\nmid y\ \text{or}\ 2\le i\le10).
\]
Test these eleven indices for $a=0,\ldots,2309$ and use periodicity
modulo $2310$. At these positions every prime divisor of $y$ occurs in
only one term of the block. Indeed this is immediate for primes at
least $13$, and the specified index restrictions ensure it for $7$
and $11$. If $B$ were powerful then $y$ would itself be powerful.
Also the unique multiple of $13$ in the block would be divisible
by $169$. Since $y$ is interior, its distance from this multiple is
at most 11. We have obtained
\begin{equation}\label{lg:anchor}
 2^{18}<y\le2^{47}+12,\qquad
 y\bmod169\in[0,11]\cup[158,168].
\end{equation}
See \lsrc{Erdos137/Clean13}{51}{149} and \lsrc{Erdos137/Anchor}{38}{150}.

Write $y=B_1^2 B_2^3$ with $B_1,B_2$ positive, removing an exponent
three at each prime of odd valuation. Both factors are coprime to $30$.
Enumerate integers coprime to $30$ in increasing order by
\[
 f(8j+t)=30j+r_t,\qquad (r_0,\ldots,r_7)=(1,7,11,13,17,19,23,29).
\]
It suffices to check $y=f(u)^2 f(v)^3$ for
$0\le u<2^{22}$, $0\le v<2^{14}$, since $f(2^{22})^2$ and
$f(2^{14})^3$ both exceed $2^{47}+12$.
See \lsrc{Erdos137/PowerParam}{39}{151} and \lsrc{Erdos137/Unit30}{7}{152}.

For each such pair satisfying \eqref{lg:anchor}, the certificate
supplies two primes $L,R\ge13$. Put $d=y\bmod L$, $e=R-(y\bmod R)$.
The precise tests are
\[
 d,e>0,\qquad L^2\nmid y-d,\qquad R^2\nmid y+e,\qquad
 d\le1\ \text{or}\ e\le1\ \text{or}\ d+e\le13 .
\]
If $d\le i$, the left term $y-d$ gives a witness. Otherwise $d\ge i+1$
and the last test forces $e\le12-i$, so $y+e$ does. In either case
we contradict powerfulness. This is \lsrc{Erdos137/Anchor}{16}{153}.

For completeness, the finite enumeration has a convenient check of
coverage. The root rectangle is partitioned by cuts along either
axis. A rectangle is discarded if its lower left value exceeds the
upper bound in \eqref{lg:anchor}. In every other leaf traverse in
increasing $v$ and then increasing $u$ within each row. The state is
a natural number, read from the least significant end. A point outside
\eqref{lg:anchor} leaves the state unchanged. At a qualifying point,
read $L$ and $R$ in the next two 16-bit fields, check the above tests
including primality, and remove both fields on success. Failure sets
the state to zero. Since zero is absorbing, a nonzero final state proves
that each required pair was checked. Joining adjacent boxes proves the
assertion for their union. The supplied partition has 250 discarded
leaves and 1,951 enumerated leaves covering 3,995,648 visited points,
of which 843,604 consume a prime pair. These counts concern index pairs,
allowing repeated values of $y$. The logical checks are
\lsrc{Erdos137/AnchorGrid}{47}{154}, \lsrc{Erdos137/AnchorGrid}{76}{155},
\lsrc{Erdos137/AnchorTable}{6245}{156} and \lsrc{Erdos137/AnchorGrid}{82}{157}.

\begin{proof}[Proof of Proposition~\ref{lg:target}]
Starting with \lsrc{Application}{121}{158}, the initial and
square ranges and the infinite estimate settle $k\ge128$.
The successive extensions \lsrc{Application}{197}{159},
\lsrc{Application}{261}{160}, \lsrc{Application}{325}{161} and
\lsrc{Application}{408}{162} apply the corresponding rows of the first
table and the finite checks above. At $k=13$, combine the initial
range, the rectangle proof and the radius estimate by
\lsrc{Application}{493}{163}. Substitution of the certified grid
gives \lsrc{Application}{513}{64}, as claimed.
\end{proof}

\section{The height bound for a restricted triple}\label{sec:height}

Let $N=a+1\ge 2^{44}$, where $a\ge1$, and assume that for every
$p\ge5$ prime, every member of $N-1,N,N+1$ divisible by $p$ is
divisible by $p^2$. This restriction matters even in the analytic
argument, through a local derivative estimate at the two neighbours.
We prove the following implication, isolating the precise family of
tests used in the proof. The construction of the tests can therefore
be read independently of the numerical bounds in this section.

\begin{proposition}\label{ht:prop}
Assume the assertion \texttt{TrialRoute} of
\lsrc{UpRoute}{16}{164}, specified below at the level of the local
integrals. Write $m_p=v_p(N)$ and
$J_N=\sum_{p\ge5,\ m_p\ge3}m_p\log p$. Then
\begin{equation}\label{ht:budget}
 10\log N+5J_N\le B_{\min(2,m_2),\min(2,m_3)}\log 2,\qquad
 B=\begin{pmatrix}671&585&421\\617&530&367\\513&427&264\end{pmatrix}.
\end{equation}
Indices begin at zero. This is the implication
\lsrc{UpRoute}{65}{165} with conclusion
\lsrc{Erdos137/HeightTable}{19}{3}.
\end{proposition}

\subsection{Two orders at one of the two real places}
Put $\alpha=3/25$, $\beta=3/10$ and
\[
 A(t)={\bf1}_{(\alpha,1]}(t)+{\bf1}_{(\beta,1]}(t),\quad
 R_0=\int A=79/50,\qquad Q_0=\int A^2=(\beta-\alpha)+4(1-\beta).
\]
Use the support $\mathcal S=\{2,3\}\cup\{p:p\mid N(N^2-1)\}$.
At $p\in\mathcal S$ the data $(c_p,d_p,x_p)$ are in units of $\log p$.
For $m=m_p$ the first two entries are
\[
\begin{array}{c|ccc}
 & m=0&m=1&m\ge2\\ \hline
 2&(0,-1)&(0,-1/2)&(m-1,m-1)\\
 3&(0,-1)&(0,-1/2)&(m-1,m-3/2)\\
 p\ge5&(0,0)&\text{excluded}&(m,m-1)
\end{array}
\qquad
 x_p=\begin{cases}c_p/4&p\ge5,\ m\ge3,\\
 (11/50)c_p&\text{otherwise}.\end{cases}
\]
In the auxiliary argument of the jet estimate we substitute $1$ at
$3$ and $0$ elsewhere. At $3$ this argument matters only when
$3\nmid N$, in which case $3\mid N^2-1$. At $p\ge5$ the restriction
on the two neighbours excludes an adjacent valuation of one. The proof never requires a search for the exact
valuation of $N^2-1$ in this table
(\lsrc{Erdos137/MixedRestricted}{10}{166},
\lsrc{Erdos137/MixedLocal}{8}{167},
\lsrc{Erdos137/MixedLocal}{17}{168}).
Write
\begin{align*}
 P(c,d,x)&=\int_\alpha^\beta \min\{x/(2t),c-x/(2t)\}\,dt\\
 &\quad+\int_\beta^1\min\{x/t,d,2c-x/t\}\,dt,\\
 V&=\sum_{p\in\mathcal S}P(c_p,d_p,x_p)\log p,\qquad
 S=\tfrac12\log 2\sum_{p\in\mathcal S}x_p\log p,\\
 C&=\tfrac{7}{10}\log2+\tfrac{37}{150}\log3 .
\end{align*}
Thus $V-2S$ is exactly the sum of the weak pivots. Equivalently
we may insert a sum over places $v\mid p$, multiplying each term
by $\mu_v=[K_v:\mathbb Q_p]/[K:\mathbb Q]$ for the field $K$ used
below. The weights sum to one over $p$. This explains both the
homogeneity factor $\log p$ and invariance on enlarging $K$
(\lsrc{GeomFrame}{35}{169}, \lsrc{LocalVolume}{34}{170},
\lsrc{LocalVolume}{59}{171}).

Define $h=\log(N+\sqrt{N^2-1})/12$ and
$H=h+\tfrac12\log(1+e^{-4h})$. The comparison to be proved is
\begin{equation}\label{ht:master}
 V-2S\le R_0 H+\tfrac12\mathcal A+\tfrac12 C+
   \tfrac18(\log12) Q_0 .
\end{equation}
Here $\mathcal A$ is the archimedean integral evaluated below.
The factor two multiplying $S$ comes from the degree of the base
field. Only one embedding of this field carries the two positive
orders. Both embeddings carry the common trace.

\subsection{The point field and its heights}
Take a totally complex Galois number field containing
\[
 r^2=3,\quad \xi^2-r\xi+1=0,\quad I=2\xi-r,\quad I^2=-1,\quad
 z^{12}-1=2INz^6 .
\]
One may take a normal closure after adjoining the displayed roots.
The primitive twelfth root $\xi$ and the point
\[
 q=\frac{\xi z+r-\xi}{z+1},\qquad F=\mathbb Q(r),\qquad K=F(q)
\]
are those of \lsrc{JSP300/CoverFieldComplex}{18}{172} and
\lsrc{JSP300/Orbit}{10}{173}. Indeed $\xi^3=I$ and $\xi^6=-1$,
while $\xi^4\ne1$. Neither $z=0$ nor $z^{12}=1$ is possible.
The absolute values of $z^6$ at infinity are
$N\pm\sqrt{N^2-1}$, since $z^6=I(N\pm\sqrt{N^2-1})$.
In particular a real image of $q$ is impossible. It would make
$q-r+\xi$ and $q-\xi$ conjugates, whereas the former equals
$-z$ times the latter. Thus $K$ is totally complex and $[K:F]\ge2$.
To bound the degree above, set $u=q-r+\xi$, $v=q-\xi$.
Then $u-v=I$, $uv=q^2-rq+1$, and
\[
 \frac{u^{12}-v^{12}}{u-v}=2N(uv)^6 .
\]
The left side is a symmetric polynomial in $u,v$ of degree eleven,
hence a polynomial over $F$ in $q$ of degree at most eleven.
The right side has degree twelve. This gives $[K:F]\le12$
(\lsrc{JSP300/CoverFieldPoint}{55}{174},
\lsrc{JSP300/CoverFieldPointLower}{29}{175},
\lsrc{JSP300/CoverFieldPointDegree}{45}{176}).

To see normality, the roots with fixed $I$ have sixth powers
$z^6$ and $-z^{-6}$. They are of the forms $\xi^{2j}z$ and
$\xi^{2j+1}/z$. Their displayed coordinates belong to $F(q)$.
For example the substitution $z\mapsto \xi^2z$ acts by a fractional
linear transformation over $F$, as does $z\mapsto\xi/z$.
This follows by conjugating each substitution by the coordinate map
and replacing $\xi$ by $\xi^{-1}$, which interchanges the two
coordinates of the ratio $-u/v$. Changing the sign of $I$ can be
absorbed by inversion of $z$ and interchanging $\xi$ and $r-\xi$.
Changing $r$ to $-r$ with $I$ fixed translates $q$ by $-r$.
Thus every conjugate belongs to $K$ (\lsrc{JSP300/Conjugates}{40}{177},
\lsrc{JSP300/CoverFieldPointGalois}{10}{178}).

At an archimedean embedding use the split norm whose square on
$(x,y)$ is $|y-\xi x|^2+|y-(r-\xi)x|^2$. Its determinant in
absolute value at the level of the linear change of coordinates is
one. For $x\ne0$ the log norm of $(x,xq)$ is
\[
 \log |x|+\tfrac12\log |q^2-rq+1|+H .
\]
Indeed the two magnitudes apart from $|x|$ are $1/|1+z|$ and
$|z|/|1+z|$, and $|\log |z||=2h$.
The form $q^2-rq+1=z/(z+1)^2$ has integral inverse since
$z$ is an algebraic unit. At a finite place the form therefore
has absolute value $\max(1,|q|_v)^2$, by considering $|q|_v>1$
and $|q|_v\le1$ separately. Applying the product formula gives
height $H$ for the marked line for any nonzero scalar $x$. More precisely,
with absolute values at finite places extending $|p|_p=p^{-1}$,
put
\[
 U=-\sum_{v\ \mathrm{finite}}\mu_v\log\max(1,|q|_v).
\]
The archimedean mean for $x=1$ is $H+U$. This agrees with the Lean
sum of $\mathrm{delta}/[K:\mathbb Q]$, where the local degree is
included in the finite absolute value
(\lsrc{JSP300/PointRows}{18}{179},
\lsrc{JSP300/PointHeight}{25}{180},
\lsrc{GeomPoint}{49}{181},
\lsrc{UpMarkMean}{30}{182}).

\subsection{Choice of flags and stability}
The twelve ordered bases have first basis matrix
$\left(\begin{smallmatrix}2&r\\ r&2\end{smallmatrix}\right)$.
To pass to the next matrix apply
$(x,y)\mapsto (x+y,(r+1)y-x)$ to both rows, multiplying the
new second row by $2-r$. The determinant stays one.
Write $(x_j,y_j)$ for the first row at step $j$, $0\le j<12$.
Then
\[
 x_j^2-rx_jy_j+y_j^2=(2+r)^j,\qquad
 (1+\xi^j)y_j-(\xi^{j+1}+r-\xi)x_j=0 .
\]
These follow by induction, with the wedge multiplied by $1+\xi$
on each turn. The row is primitive and $2+r$ is a unit.
Its height is $\tfrac12\log 2$ by the product formula
(\lsrc{JSP300/Directions}{24}{183}, \lsrc{JSP300/Directions}{42}{184},
\lsrc{JSP300/FlagLength}{9}{185}, \lsrc{JSP300/FlagLength}{49}{186}).

At each finite place above $p$, $|z|_v=1$. Choose the closest
twelfth root $t$ to $z$. For each other root $t'$ one has
$|z-t'|_v\ge |t-t'|_v$. Multiplying and using the derivative
of $X^{12}-1$ at $t$ gives
\[
 |z-t|_v|12|_v\le |z^{12}-1|_v=|2N|_v .
\]
The corresponding condition on the label $j$, $t=\xi^j$, is
\[
 |6(y_j-qx_j)|_v\le |N|_v\max(1,|q|_v).
\]
Indeed $|(1+z)y_j-(\xi z+r-\xi)x_j|_v=|z-\xi^j|_v$ since
$y_j-\xi x_j$ is a unit, and the two coordinates of the point
before division by $1+z$ have maximum norm one. This last inequality
on $j$ is defined over $K$. Choose any such $i(v)$ downstairs,
using one extension to give existence. The same label works in
\emph{every} extension, even in the case of a tie
(\lsrc{JSP300/Proximity}{17}{187}, \lsrc{JSP300/CoverFieldDescent}{63}{188}).

At an active place ($p^2\mid N$) the local distance of the two
lines, measured by the normalized determinant, is at most
$p^{-c_p}$. For any fixed $j$, the product formula applied to
$y_j-qx_j\ne0$ bounds the sum of negative finite log distances
by $H+\tfrac12\log2$. In fact the normalized determinant at
infinity is at most one in the split metric. Hence
\[
 \sum_{v:\,i(v)=j}\mu_v c_{p(v)}\log p(v)\le H+\tfrac12\log2 .
\]
Here and below place sums involving $c_p,d_p,x_p$ may be restricted
to $\mathcal S$. Since $x_p\le c_p/4$ and the centre has no
simple prime $\ge5$,
\[
 \sum_p x_p\log p\ge(11/50)(\log N-\log2-\log3).
\]
Also $2H\le(\log N+\log2)/6+0.00009$, by
$e^{-4h}\le N^{-1/3}\le 0.00009$. Substitution at $\log N\ge44\log2$
gives
\[
 (H+\tfrac12\log2)/4<(11/100)(\log N-\log2-\log3).
\]
Thus each label takes strictly less than half the total weight.
The marked conjugates over $F$ are distinct because $q$ generates
$K/F$ and there are at least two of them. These are the concentration
and marked-line conditions in \lsrc{UpTower}{20}{189}
(\lsrc{GeomFrame}{77}{190}, \lsrc{Erdos137/MixedHeight}{41}{191},
\lsrc{GeomFrame}{72}{192}).

\subsection{Jet bounds for the same choice of labels}
Here we explain the local hypothesis called \texttt{Fits}. We use the
non-archimedean jets of \lsrc{JSP300/Jet}{14}{193}. A jet has an isometric
field map $f$ and a function $D$ satisfying
\begin{align*}
 |D(x+y)-Dx-Dy|&\le\max(|x|,|y|),\\
 |D(xy)-f(x)Dy-f(y)Dx|&\le |x|\,|y|.
\end{align*}
Call $x$ good if $|x|,|Dx|\le1$. Good elements form a ring, closed
under inversion of good elements of norm one. For a polynomial with good coefficients,
applying the two inequalities to a root of norm at most one gives
$|f(P'(x))Dx|\le1$. In particular a root with unit derivative is
good. The statement is uniform over jets for which $r$ is good.
Then $\xi$ is good by its quadratic equation with derivative $I$,
a unit. This also gives goodness of every target $\xi^j$.
See \lsrc{JSP300/JetActive}{26}{194}.

The local matrix for $p^2\mid N$ is the ordered basis with label
$i(v)$. In its row coordinates write
$(1+z,\xi z+r-\xi)=a' (x_j,y_j)+b'(u_j,v_j)$.
Here $|a'|=1$ and $|b'/a'|\le |N/6|$ by unimodularity and the
projected bound. Multiplying the point by a nonzero scalar does
not change this ratio. For $p^2\nmid N$ the local matrix is the
identity if $|q|\le1$ and
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
otherwise. Thus the ratio $\lambda$ of the second to the first
coefficient satisfies $|\lambda|\le p^{-c_p}$ in all cases.
The additional assertion is $|D\lambda|\le p^{-d_p}$.
The local flags have finite support
(\lsrc{LocalFlag}{65}{195}, \lsrc{LocalGlobal}{32}{196}).

\paragraph{Active places.}
For $t=\xi^{i(v)}$ put $h'=N/36$ and $s=(z-t)/(6h')$.
At an active place $h'$ is good, by cancelling the factors of
$36$ dividing the numerator locally and inverting only units.
The chosen label gives $|s|\le1$. In
\[
  (t+6h'X)^6=t^6+36h'Q(X)
\]
the binomial coefficients give $Q$ good coefficients. The equation
for $s$ is
\[
  t^6 Q(s)+18h' Q(s)^2-I(t+6h's)^6=0.
\]
Its derivative is $z^5(z^6-IN)$, a unit. Thus $s$ and $z$ are good.
Since $b'$ is linear in $z$ and vanishes at $t$, the ratio
$\lambda/(N/6)$ is good. To multiply back, write the jet
inequality for $(N/6)\cdot(\lambda/(N/6))$. For $\theta=N/6$ the scalar estimate is
\[
 |D\theta|\begin{cases}1&p=2,\\ |r|&p=3,\\ |p|&p\ge5\end{cases}
 \ \le\ |\theta|.
\]
For $p\ge5$ factor the integer into powers of $p$ and a unit,
using $|Dp|\le1$. At $3$ use $r^2=3$ to control $D3$.
At $2$ note that $2=(r-1)^2(2+r)$, with $2+r$ a good unit.
Expanding the square by the jet inequality first gives
$|D((r-1)^2)|\le |2|$, since $|r-1|^2=|2|$.
Iteration gives the asserted estimates
(\lsrc{JSP300/JetScalar}{125}{197},
\lsrc{JSP300/ActiveEstimate}{14}{198}). This gives exactly
the three active values of $d_p$.
See \lsrc{JSP300/Rescale}{50}{199},
\lsrc{LocalActive}{46}{200}, \lsrc{LocalActive}{86}{201}
and \lsrc{LocalPadic}{44}{202}.

\paragraph{Inactive places.}
Put $u^2=(N-1)(N+1)$ with sign chosen so that $z^6=I(N-u)$.
At odd $p\ge5$, the hypothesis on the neighbours ensures that $u$
is a unit or $|u|\le |p|$. Squaring gives
$|2u|\,|Du|\le\max(|D(u^2)|,|u|^2)$.
In the second case the scalar inequality
$|D(u^2)|\,|p|\le |u^2|$ follows by factoring the integer $u^2$
into powers of $p$ and a unit. Thus $u$ is good in both cases.
The sixth power has unit derivative at $z$, so $z$ is good too
(\lsrc{LocalOdd}{30}{203}, \lsrc{LocalOdd}{54}{204}).

At $3$ one has $|Da|\,|r|\le |a|$ for rational integers $a$.
If $3\nmid N$, then $|u|\le |r|$ and the preceding square estimate
still gives goodness of $u$. Taking the sixth root costs at most
$|3|^{-1}$. If $3\mid N$, $u$ is a unit. Use $z^{24}-1=4Nu(z^6)^2$, whose right side has norm at most
$|3|$ and derivative of norm at most $|r|$. With $w=z^8-1$ one has
$|w|^3\le|3|$ by expanding $(1+w)^3-1$. Applying the jet inequalities
to $w^3+3w^2+3w$ with the separate errors bounded by
$|3|$ and $|D3|\le |r|$ gives $|3(1+w)^2|\,|Dw|\le |r|$.
The eighth power is tame, so $|Dz|\,|r|\le1$
(\lsrc{JSP300/JetWild}{112}{205}, \lsrc{LocalOdd}{79}{206}).

At $2$ the estimate $|D2|\le |2|$ gives $|Da|\le|a|$
for rational integers. For odd $N$, $4\mid u^2$ gives
$|u|\le|2|$ and the square estimate gives $|Du|\le1$.
The sixth root then costs at most $|2|^{-1}$.
For even $N$ write $c=IN/2$ and $y=(z^6-1)/2$. The equation
$(z^6-1)(z^6+1)=4cz^6$ gives $|y|\le1$ and
$y^2+y-c(2y+1)=0$, with unit derivative. Thus $y$ is good.
For $w=z^3-1$ we have $w^2+2w=2y$, so $|w|^2\le|2|$.
The two jet errors for $w^2$ and $2w$ and the error on adding
them are bounded by $|2|$. Hence $|2z^3|\,|Dw|\le|2|$,
and extracting the cube root is tame. This even case suffices
with room to spare (\lsrc{LocalTwo}{77}{207},
\lsrc{LocalTwo}{110}{208}, \lsrc{LocalTwo}{145}{209}).
In the inactive chart the displayed coordinate ratio is expressed
using $1+z$ and $\xi z+r-\xi$ with a unit denominator.
The same bounds therefore hold for that ratio. This proves the
local assertion for every scalar multiple of the row
(\lsrc{LocalInactive}{22}{210}, \lsrc{LocalFits}{119}{211},
\lsrc{LocalGlobal}{39}{212}).

\subsection{The common trace and its cutoff}
For $X\ge9$ integral, write $T_X=(A_X,B_X,R_X,Q_X,C_X)$ for
the trace profile. Set $f(u)=\lfloor u\rfloor-9\lfloor u/9\rfloor$
on $u>0$ and $f_X=f{\bf1}_{(0,X]}$. Then
\begin{align*}
 B_X&=\int_1^X f(u)\frac{du}{u},&
 R_X&=\int_1^X f(u)\frac{du}{u^2},&
 Q_X&=\int_1^X f(u)^2\frac{du}{u^2},\\
 C_X&=\int_1^X f(u)\sum_{j=1}^X\Lambda(j)f(u/j)\frac{du}{u^2}.
\end{align*}
Here $\Lambda$ is the von Mangoldt function. To describe $A_X$,
let $\mathcal M g(s)=\int_0^\infty g(u)u^{-s-1}\,du$,
$s=\tfrac12-2\pi it$ and
$\kappa(s)=(\psi(s/2)-\log\pi)/2$, with $\psi$ the digamma
function. Then
\[
 A_X=\Re\int_{\mathbb R}\frac{\kappa(s)+\kappa(1-s)}2
                        |\mathcal M f_X(s)|^2\,dt .
\]
We need for each $\epsilon>0$ a cutoff satisfying
\begin{equation}\label{ht:trace}
 A_X+B_XR_X-C_X\le\epsilon .
\end{equation}

\begin{proof}[Proof of \eqref{ht:trace}]
Put
$g(u)=\log(\lfloor u\rfloor!)-9\log(\lfloor u/9\rfloor!)-u\log9$.
The divisor sum for $\Lambda$ gives
$C_X=B_X\log9+\int_1^X f(u)g(u)\,du/u^2$.
Since $R_X\le\log9$ and $B_X\ge0$, the desired left side is bounded
above by $A_X-\int_1^X f g\,du/u^2$.
For example, to bound $R_X$, subtract the two floor integrals
after dilating the second by $9$ and bound $\lfloor u\rfloor$
by $u$ on $(X/9,X]$
(\lsrc{TraceArithmetic}{52}{213}, \lsrc{TraceRank}{59}{214},
\lsrc{TraceCut}{39}{215}).

For $0<\Re s<1$ put $L(s)=(1-9^{1-s})/s$. The two Mellin
transforms are $L(s)\zeta(s)$ and $-L(s)\zeta'(s)$, respectively.
Indeed for $\Re s>1$ summing the jumps of the step functions gives
these expressions before subtraction of the linear term from the
second function. Subtracting $u\log9$ on $u>1$ subtracts
$\log9/(s-1)$ from the transform. The resulting integral continues
to $\Re s>0$ by the bound $|g(u)|\le10(1+\log u)$ for $u\ge9$.
On the strip the subtraction on $0<u\le1$ cancels that correction.
See \lsrc{TraceBounds}{48}{216}, \lsrc{TraceStrip}{53}{217}.
Differentiate the functional equation for the completed zeta function
and cross-multiply the two values at $s,1-s$. On the critical line
the result is
\[
 \Re\bigl(\mathcal M g(s)\overline{\mathcal M f(s)}\bigr)=
 \tfrac12(\kappa(s)+\kappa(1-s))|\mathcal M f(s)|^2 .
\]
This identity also holds at zeros, since the bilinear manipulation
uses no division by $\zeta$ (\lsrc{TraceCritical}{66}{218},
\lsrc{TraceStrip}{65}{219}). Under $u=e^{-x}$ the two transforms
are Fourier transforms of $e^{x/2}f(e^{-x})$ and
$e^{x/2}g(e^{-x})$, each in $L^1\cap L^2$. Plancherel identifies the
full spectral integral with $\int_1^\infty fg\,du/u^2$
(\lsrc{TraceFourier}{31}{220}, \lsrc{TraceIdentity}{50}{221}).

There is a cutoff issue because the multiplier is unbounded.
The approximation in \lsrc{TraceApprox}{68}{222} takes
$X=j^8$ and bounds the difference between the full integral with
$f_X$ and the integral for $f$ on $|t|\le j^{12}$ by $451584/j$.
It separates the transform of the omitted tail on this band from
the high frequency estimate for the step function
(\lsrc{TraceLow}{52}{223}, \lsrc{TraceHigh}{46}{224}).
As $j\to\infty$ the full integrand is integrable by the bilinear
identity and Cauchy--Schwarz. Consequently the upper bound for the
energy tends to zero. This proves the one-sided assertion
(\lsrc{TraceLimit}{38}{225}, \lsrc{TraceProfile}{20}{226}).
\end{proof}

\subsection{Finite profiles over the cyclotomic extension}

We give the finite comparison in the normalization of
\lsrc{GeomPacket}{19}{227}. Fix $X$ as in \eqref{ht:trace} and use
a tolerance $\eta=\epsilon/3$. Choose a positive integer $\rho$,
then an odd prime $M$ unramified in $K$, with $M-1>2X$. Take
$E=K(\zeta_M)$, $d=[E:F]$, $e=[E:\mathbb Q]=2d$,
$D=\log|\operatorname{disc} E|/e$, $D_0=(\log12)/2$. We shall
use even symmetric degrees $m=2\rho b$. Write
\[
 I_m=m(m+1)(m+2)/6,\quad
 G_m=-\tfrac12\sum_{i=0}^m\log\binom mi,\quad
 \delta=(D-D_0)Q_0/2 .
\]
The volume target in \lsrc{UpFrameData}{9}{228} is
\begin{equation}\label{ht:target}
 V_* =dI_m(V+\delta-(C+\delta)/2+R_0 U)
       +e(m+1)m^2(C_X+ DQ_X/2).
\end{equation}
The notation here distinguishes the symmetric degree from the
integer $N$.

For clarity we record the finite estimates governing the choice
of auxiliary rows. A profile $P=(A_P,B_P,R_P,Q_P,C_P)$ of a
packet of order functions on the Galois labels records respectively
the mean archimedean quadratic form divided by two, logarithmic
moment, rank, square mass and directed contact plus the
same-frequency inertia term (\lsrc{PricePacket}{29}{229}).
The functions are taken on $[1,T]$ for an auxiliary $T>X$.
Their rank and square mass are sums of the integrals of the
order and its square against $du/u^2$.
The combination needed for the argument is
\[
 {\cal E}(P)= A_P+ DQ_P/2+B_PR_P/e-C_P.
\]
For entry profiles $P_i$, exit profiles $F_j$ and entry allowances
$\lambda_i$ define
\[
 R_*=\sum_i R_{P_i},\qquad
 {\cal N}=\sum_i(\lambda_i-{\cal E}(P_i))+\sum_j{\cal E}(F_j).
\]
The indices here range over the finite rows of
\lsrc{UpSheet}{43}{230}, allowing zero rows.

\begin{lemma}\label{ht:choose}
For a suitable choice of $\rho,M$, there is a positive integer $k$
(an auxiliary parameter unrelated to the length of the block)
such that for all sufficiently large $b$ one can choose the
displays of \lsrc{UpSelect}{23}{231} and arbitrarily large
$T>X$ with
\begin{align}
 R_*-\sum_j R_{F_j}&=e(m+1)m R_X, \label{ht:rank}\\
 \sum_i Q_{P_i}-\sum_j Q_{F_j}
   &=e(m+1)m^2 Q_X+d I_m Q_0/2,\label{ht:squares}\\
 {\cal N}+\sum_i A_{P_i}-\sum_j A_{F_j}+(\log L)R_*
   &\le e(m+1)m^2 A_X+\tfrac12 I_m d\mathcal A+
           \epsilon e I_m. \label{ht:errors}
\end{align}
Here $L$ is the frame norm bound of \lsrc{UpOrdered}{31}{232}.
\end{lemma}

\begin{proof}
The multiset of orders gives both equalities exactly. Take the cells
$(1/(j+1),1/j]$, $1\le j<X$, splitting at $\beta$ when $j=3$
and at $\alpha$ when $j=8$. The cell carries the trace value
$\tau=j\bmod 9$. For each $g\in\operatorname{Gal}(E/F)$ there
are two copies, with order $a'=A(t)$ on the selected copy
and $a'=0$ on the other. On each cell the entries consist of
the exits together with the symmetric orders
\[
 m\tau+a'(i-m/2),\qquad 0\le i\le m.
\]
They are nonnegative integers since $m$ is even and $a'\le2\tau$.
The sum of the centred indices is zero and the sum of their
squares is $I_m/2$. Multiplying by the cell widths and summing
gives \eqref{ht:rank} and \eqref{ht:squares}
(\lsrc{GeomBands}{17}{233}, \lsrc{GeomMoments}{54}{234},
\lsrc{UpMoments}{50}{235}).

Here are the estimates used in applying the finite construction
lemmas in the source. They explain the order of choices and the
size of the error in \eqref{ht:errors}. At each infinite place,
conjugation pairs the $d$ embeddings over one base embedding
without fixed points. The total of the $d$ single terms and
$d/2$ pair terms is $d\mathcal A$. It has this value also on
averaging over the places
(\lsrc{GeomPairs}{80}{236}, \lsrc{GeomAverage}{38}{237}).
Choose $\rho$ so that the pair charge divided by $16\rho^2$
is at most $\eta$. With $\rho$ fixed impose on $M$ also
\[
 (1+4\rho[K:\mathbb Q])\,
 \frac{120\cdot32^2\,|\{0,1\}\times\mathrm{Cell}(X)|\log X}
      {M-1}\le\eta/3 .
\]
Zero-width half cells are included in $\mathrm{Cell}(X)$.
The existence follows from decay in $\rho$ and then in $M$,
as only finitely many primes ramify
(\lsrc{ScalarCoreBudget}{33}{238}, \lsrc{ScalarScale}{10}{239},
\lsrc{UpChoose}{21}{240}).

Use the finite cluster estimate \lsrc{ShiftClusters}{24}{241}
with scale bound $32$. In the notation of that estimate, for some
$k>0$ and each $m\ge k$, $Z\le32m$, it supplies a $w>0$ with
$2Z\le kw$, valid for every admissible board and every finite
leaf count. For arbitrarily large $T$ it bounds the sum of
$e$ times the line contribution and the edge contribution by
$\eta e I_m$. For the split of this bound into thirds, let $c$ denote
the fixed sum of the line bounds with multiplicities
(\lsrc{ShiftTotal}{12}{242}). The core part of the line contribution
is at most
\[
  (m+1)c(2Z+6kw^2),\qquad 2Z/k\le w\le 2Z/k+1 .
\]
After division by $I_m$, this is bounded by a constant times
$c/k$ for $m\ge k$ since $Z\le32m$. Choose $k$ so that the
quotient is at most $\eta/3$ (\lsrc{ShiftTotal}{19}{243},
\lsrc{ShiftBudget}{7}{244}). For the difference between the
line contribution and its core, use the signed sum in
\lsrc{ShiftSchedule}{44}{245}. It is balanced in the sense of
\lsrc{ShiftBalanced}{8}{246}, so \lsrc{ShiftBalanced}{47}{247}
gives arbitrarily large $T$ on which this difference is at most
$\eta I_m/3$. This step is applied to the whole sum to obtain
a common $T$. The edge contribution is bounded by
$e\eta I_m/3$ using the preceding tail bound and the facts that
the fibre cardinalities sum to $e$ and are individually at most
$2[K:\mathbb Q]$. These three estimates give
\lsrc{ShiftBudget}{27}{248}.
Take $b\ge k$ and $Z+1$ the least power of two greater than
$16m$, so $16m\le Z\le32m$.
Apply the board construction \lsrc{ScalarBuiltBoard}{158}{249}
at this $Z$. Its mean core contribution is at most
\[
 e(m+1)m^2 A_X+I_m d\mathcal A/2+\eta e I_m .
\]
Together these are precisely the first two errors of
\lsrc{UpSchedule}{22}{250}. In particular the board does
not depend on finding a favourable value of $T$ first.

The core and edge terms add up to the archimedean difference
$\sum_i A_{P_i}-\sum_j A_{F_j}$, by evaluation on the actual
complex embeddings. The line term times $e$ equals $\mathcal N$,
since the sum over the different equals $D$
(\lsrc{UpSheetArch}{24}{251}, \lsrc{UpSheet}{54}{252},
\lsrc{PriceDifferent}{94}{253}). Finally $L\ge1$ eventually
and $(\log L)/m\to0$ with the parameters before $b$ fixed.
The rank estimate of \lsrc{UpGrowing}{29}{254} bounds
$(\log L)R_*$ by the third $\eta e I_m$ for sufficiently large
$b$. Its uniformity in the board and in $T$ is needed here.
The three bounds combine as in \lsrc{UpPhysical}{21}{255},
\lsrc{UpSheetBudget}{19}{256}, \lsrc{UpSheetArch}{42}{257}.
\end{proof}

\subsection{From the local integrals to the graph tests}\label{ht:requests}

We now invoke the trial assertion proved in Section~\ref{sec:trial}.
The following spells out the quantifiers at the point where it
is used. Given the stable base data above, a finite set containing
the denominator places of $q$, and any admissible choice of the
extension, display and layout, fix the local data as follows.
Use admissible leaf data for every entry, an integral row
$(z_0,z_1)$ over $E$ with $z_0\ne0$ and $z_1=z_0q$, a compatible
pair of local structures at each prime and a selection for each
place as in \lsrc{ContactLocal}{30}{258}. The selections use the
extended flags of the chosen labels. Fix any finite set $B$ of
places containing the lifted denominator set, base support and
both contact supports at cutoffs $X,T$. Then for every sufficiently
large row index $\ell$ there exists a finite set $\mathcal V\supseteq B$
on which the experiment of \lsrc{UpSeries}{20}{259} holds with
rate \lsrc{UpLocalTests}{26}{260}. In particular the order of the
quantifiers permits $\mathcal V$ to depend on $\ell$.
This is the part of \lsrc{UpRequests}{23}{261} needed here.
The experiment supplies a graph metric satisfying the specified flag
bound. For every admissible integral graph presentation, every common
test datum, every compatible arrangement of the leaf data and every
positive tolerance, a trial exists.

We give the passage to the target volume, so the normalization of
the local rates can be checked separately. At $v\mid p$ the rate
is integrated on $[1/p,1]$ and multiplied by $\mu_v$ for $E$.
There are four contributions.
\begin{enumerate}[leftmargin=*]
\item The selected pivot rate takes the flag weight
$x_p\log p/t$ at the variable $t$. Contributions with arguments
$t/p^j$ are counted with Jacobian $p^{-j}$ for $0\le j\le3$.
Further intervals do not meet $(\alpha,1]$, since $2^{-4}<\alpha$.
Write
\[
 \Delta_p=\tfrac14\bigl(d\log|12|_p-
                       \log|\operatorname{disc} E|_p\bigr).
\]
For the local family of \lsrc{ContactLocal}{63}{262} the
integrated rate is $I_m(\mathrm{pivot}-\mathrm{cut}/2)$
(\lsrc{ContactReal}{14}{263},
\lsrc{ContactPacket}{27}{264}).
The pivot is at least
$dP(c_p,d_p,x_p)\log p+\Delta_p Q_0$.
To see the two minima directly, use
\lsrc{ContactMixed}{68}{265}. Write $c'=c_p\log p$,
$d'=d_p\log p$. On one strip the two nonnegative size parameters
$u',b'$ for a selected shifted jet satisfy
$u'\le\exp(-c')$, $b'\le\exp(-d')$. At the rescaled frequency $t'$ put $x=x_p\log p/t'$ and
$W'=\max(\exp(-x/2),u'\exp(x/2))$. The normalized values are
\begin{align*}
 -\log W'&\ge\min(x/2,c'-x/2),\\
 -\log\max((W')^2,b')&\ge\min(x,d',2c'-x).
\end{align*}
This is where the derivative bound enters the second pivot.
Integrate on each strip with its Jacobian and sum
(\lsrc{ContactContinuous}{12}{266},
\lsrc{ContactMixed}{31}{267}).
The additional different term comes from the prices of the
preceding lifts, ordered within a fibre
(\lsrc{ContactGain}{39}{268}, \lsrc{ContactGain}{64}{269},
\lsrc{ContactDisc}{20}{270}, \lsrc{ContactPacket}{33}{271}).

The cut is at most $d C_p+\Delta_p Q_0$, where
$C_2=(7/10)\log 2$, $C_3=(37/150)\log3$, and $C_p=0$ otherwise.
Indeed the remaining cross integral is bounded by the contacts
over the quadratic base, summed over its $d$ lifts
(\lsrc{ContactCross}{51}{272}, \lsrc{ContactCombined}{66}{273}).
With $O(h)=\int A(t)A(ht)\,dt$, the relevant bounds are
$\tfrac12\log 2\,[O(2)+O(4)+O(8)]$ and $\tfrac12\log3\,O(3)$.
For each pair of thresholds $a',b'\in\{\alpha,\beta\}$ the
contribution is $\max(0,\min(1,1/h)-\max(a',b'/h))$.
For $h=2,3,4,8$ the overlaps are respectively
$113/100,37/75,13/50,1/100$. This gives exactly $C_2,C_3$
(\lsrc{ContactFinite}{69}{274}, \lsrc{ContactFinite}{75}{275}).
Summing $\Delta_p Q_0$ over primes gives $d\delta$.
Thus this first contribution is bounded below by
$d I_m(V+\delta-(C+\delta)/2)$
(\lsrc{ContactReady}{16}{276}, \lsrc{UpFinite}{22}{277}).
\item The common trace contact contributes
$e(m+1)m^2(C_X+DQ_X/2)$. Here the scalar trace row has order
$m f(u)$, hence its directed and inertia terms scale quadratically.
The term is repeated $m+1$ times (\lsrc{PriceMean}{61}{278}).
\item The excess contact integrates to
$\sum_j C_{F_j}-\sum_i C_{P_i}$. The preceding two terms are
joined to the first by \lsrc{PriceRate}{35}{279}
and summed in \lsrc{PriceIntegral}{33}{280}. The required
finite lists of levels and the existence of the leaf data follow
from \lsrc{UpReady}{24}{281}.
\item The contribution of the marked row is
$d I_m R_0 U$. In fact, with $u_v=-\log\max(1,|q|_v)$ the
integral of the folded function
$\sum_{j=0}^3 p^{-j}A(t/p^j)u_v$ is $R_0u_v$.
Summing commutes with extension of the field
(\lsrc{PriceDelta}{26}{282}, \lsrc{PriceDelta}{60}{283}).
\end{enumerate}
The supports are finite. Applying \lsrc{UpNetVolume}{23}{284}
gives the integral row, local selections and a single $B$ for which
the total on \emph{every} finite superset is at least
\[
 V_*+\sum_j C_{F_j}-\sum_i C_{P_i}.
\]
Use these choices in the trial assertion. By
\lsrc{UpSeries}{30}{285}, \lsrc{UpLocalTests}{36}{286}
and \lsrc{UpRequests}{37}{287} this gives the eventual ordered
tests of \lsrc{UpGraphCase}{58}{288} for the prescribed layout.
In particular one can take a limit along the original sequence
of row determinants (\lsrc{UpRoute}{53}{289}).

\subsection{Two cancellations in the finite comparison}

Fix an ordered test, and write $W=V_*+\sum_j C_{F_j}$.
For each integral graph presentation and each $\gamma>0$, the
test supplies a finite average of losses bounded above pointwise by
a shift plus a fee. In the notation of \lsrc{GeomGraph}{41}{290},
write $w'$ for its width, $p'$ for the average log scale and $c'$
for the common old cost. Then
\begin{align*}
 \overline{\mathrm{shift}}&\le-(w'-p')R_*+\mathrm{blocks}+\gamma,\\
 \overline{\mathrm{fee}}&\le w'R_*+\sum_i\lambda_i+c'+\gamma,\\
 \overline{\mathrm{loss}}&\ge c'+p'R_*+W-\mathrm{flags}
                   -\mathrm{det}-\sum_i C_{P_i}-\gamma .
\end{align*}
Adding the first two bounds and comparing with the third cancels
$w',p',c'$. Letting $\gamma$ go to zero gives
\[
 W\le\mathrm{blocks}+\mathrm{flags}+\mathrm{det}
         +\sum_i(\lambda_i+C_{P_i})
 \qquad\text{\lsrc{GeomGraph}{49}{291}} .
\]

The second cancellation removes dependence on a common rescaling of
the graph. For a Gram term $G$, scalar terms $G_j$, row coefficients
$a_i$ and determinant datum $D_\ell$, the two varying terms are
\begin{align*}
 \mathrm{blocks}
  &=mR_X\{e(m+1)mB_X-eG\}
       +\sum_j R_{F_j}(B_{F_j}/e-G_j),\\
 \mathrm{det}&=D_\ell-\sum_i R_{P_i}a_i .
\end{align*}
Replacing $G,G_j,a_i$ by $G+(m+1)y,G_j+y,a_i-y$ leaves
the sum unchanged by \eqref{ht:rank}.

To explain why integral tests suffice, let $\mathcal R$ be the
row matrix at the current $\ell$ and let $Q$ denote the desired
positive definite form at an embedding. The frame bound gives
$Q-(\mathcal R/L)^*(\mathcal R/L)\succeq0$
(\lsrc{ScalarFrameInstall}{94}{292}). For a large integer $h'$
choose positive denominator multipliers $n_i$ with
$n_i/h'\to\exp(B_{P_i}/e)/L$, along multiples clearing
$\mathcal R_i$. Put $R_i'=\exp(-B_{P_i}/e)n_i\mathcal R_i$.
Approximate a square root of the positive semidefinite difference
at all infinite places by $A'/h'$ with $A'$ integral. This is
possible by rounding in a fixed lattice, since $E$ is totally
complex and we take one representative of each conjugate pair.
Thus $((2\,\mathrm{Id}+(A')^*A'+(R')^*R')/(h')^2)$ tends to
$Q$. After the common rescaling the Gram term tends to $G_m$,
the scalar terms to zero, the coefficients to $B_{P_i}/e-\log L$
and the flag term to $e I_m S$
(\lsrc{GeomRealize}{56}{293}, \lsrc{GeomScale}{19}{294},
\lsrc{GeomComparison}{47}{295}).
All these limits are taken for fixed $\ell$.

Finally $D_\ell$ tends to a leading sum $D_*$ as $\ell\to\infty$.
The internal row corrections form a finite sum tending to zero
(\lsrc{ScalarFrameMain}{527}{296}, \lsrc{ScalarFrameMain}{543}{297}).
For a cell of trace $\tau$ and order $a'$ the summand before
multiplication by its width is
\[
 \sum_{i=0}^m \bigl(m\tau+a'(i-m/2)\bigr)
 \left[(2i-m)(H+U)-\tfrac12\log\binom mi\right].
\]
The binomial term is symmetric, and
$\sum_i(i-m/2)(2i-m)=I_m$. Hence the sum over the two copies of
the cells and all $d$ labels gives
\[
 D_* = e\,mR_X G_m + I_m d R_0(H+U)
 \qquad\text{\lsrc{GeomMoments}{67}{298}}.
\]
The preceding two limits yield the estimate
\begin{align*}
 W &\le mR_X(e(m+1)mB_X-eG_m)
       +\sum_j B_{F_j}R_{F_j}/e + e I_m S\\
   &\quad +\sum_i(C_{P_i}-B_{P_i}R_{P_i}/e+\lambda_i)
        +D_*+(\log L)R_* .
\end{align*}
This is the comparison used by \lsrc{UpGraphCase}{23}{299}.
Substituting $D_*$ removes $G_m$.
Bring the exit contacts to the right and use the definition of
$\mathcal N$. The remaining profile terms, including $(\log L)R_*$,
become
\[
 \mathcal N+\sum_i A_{P_i}-\sum_j A_{F_j}+(\log L)R_*
       +\frac{D}{2}\left(\sum_i Q_{P_i}-\sum_j Q_{F_j}\right).
\]
Apply \eqref{ht:squares} and \eqref{ht:errors}. On inserting
\eqref{ht:target}, the terms with $U$ and $D Q_X$ cancel.
The term $DdI_m Q_0/4$ combines with $\delta$ to leave only $D_0$.
Specifically, for $W_X=A_X+B_XR_X-C_X$ we obtain
\begin{align*}
 dI_m(V-C/2-D_0 Q_0/4-2S)
 &\le dI_m R_0H+\tfrac12 d I_m\mathcal A\\
 &\quad+e(m+1)m^2 W_X+\epsilon e I_m .
\end{align*}
See \lsrc{UpFrameData}{17}{300}, \lsrc{ScalarPacket}{44}{301},
\lsrc{GeomPacket}{45}{302} and \lsrc{UpGraphCase}{96}{303}.
The formal descent keeps the factor $[E:K]$ in the degree, the
marked sum and the archimedean terms, while $V,S,C$ have already
been averaged (\lsrc{UpTower}{50}{304},
\lsrc{GeomEnlarge}{21}{305},
\lsrc{GeomFiltered}{38}{306}).
Since $(m+1)m^2<6I_m$ and $e=2d$, division gives an error at most
$14\epsilon$ independently of $d,m$. This proves
\eqref{ht:master} by \eqref{ht:trace} and arbitrariness of
$\epsilon$, without requiring the field or the symmetric degree
to remain fixed
(\lsrc{ScalarTransfer}{91}{307},
\lsrc{LocalGlobal}{62}{308}, \lsrc{TraceProfile}{29}{309}).

\subsection{Evaluation and the nine bounds}
For completeness write $f_0(x)=x\log x$, $f_0(0)=0$ and let
$\mathcal B=\{(\alpha,\beta,1),(\beta,1,2)\}$. With
$\gamma_{\rm E}$ the Euler constant, put
\begin{align*}
 L(a,b,j)&=\frac{j^2}2\bigl(f_0(b)-f_0(a)-f_0(b-a)
                -(b-a)(\gamma_{\rm E}+\log(2\pi))\bigr),\\
 M(a,b,j;c,d,l)&=\frac{jl}4\bigl(f_0(b+d)-f_0(b+c)
                              -f_0(a+d)+f_0(a+c)\bigr).
\end{align*}
The archimedean evaluation is
\[
 \mathcal A=\sum_{B'\in\mathcal B}L(B')+
       \sum_{B',B''\in\mathcal B}M(B';B'')
       -f_0(1-\alpha)+f_0(\beta-\alpha)+f_0(1-\beta).
\]
The double sum is ordered. To obtain its summand integrate
$1/(t+u)$ over the two intervals. For the adjacent terms integrate
$1/(u-t)$ on $(\alpha,\beta)\times(\beta,1)$.
The shared endpoint contributes $f_0(0)$, since the primitive of
$\log x$ is $f_0(x)-x$. The same diagonal computation with
the interval below each band gives its entropy term in $L$.
This is \lsrc{ContactArch}{77}{310}.
In the notation of \lsrc{Erdos137/MixedCosts}{66}{311},
\[
 \mathcal K_0=\mathcal A+C+(\log12)Q_0/4.
\]
Thus \eqref{ht:master} reads $V-2S\le R_0 H+\mathcal K_0/2$.

For $m_p\ge2$ write $x_p=w c_p$. Use
$(w,s)=(1/4,2/3)$ when $p\ge5$ and $m_p\ge3$,
and $(11/50,1/2)$ otherwise. In either case $d_p\ge s c_p$,
$\alpha\le w\le\beta$, $\beta\le w/s\le1$ and
$w\le(2-s)\beta$. Split the first integral defining $P$ at $w$.
For the second integral, $2c_p-x_p/t\ge s c_p$ throughout.
Integrate the lower bound $s c_p$ up to $w/s$ and $x_p/t$
thereafter. It follows that
\[
 \frac{100}{79}(P(c_p,d_p,x_p)-x_p\log2)\ge c_p\,D(w,s),
\]
where
\[
 D(w,s)=\frac{100}{79}\left\{
 s(w/s-\beta)-w\log(w/s)+w-\alpha+
 \frac w2\log\frac{\alpha\beta}{w^2}-w\log2\right\}.
\]
For inactive primes $P(0,d,0)=(7/10)d$.
These are \lsrc{Erdos137/MixedIntegral}{106}{312} and
\lsrc{Erdos137/MixedIntegral}{113}{313}.
Set $Y=D(11/50,1/2)$, $Z'=D(1/4,2/3)$ and
\[
 l_y(j)=
 \begin{cases}70/79&j=0,\\ y+35/79&j=1,\\y&j\ge2.\end{cases}
\]
For $2,3$ this subtracts respectively the inactive loss, the
loss plus a missing centre unit, or one unit of proximity.
Summing with weights $\log p$ and applying \eqref{ht:master}
and the bound on $2H$ gives
\begin{align*}
 (Y-1/6)\log N+(Z'-Y)J_N
 &\le K_0+l_Y(m_2)\log2+l_Y(m_3)\log3,\\
 K_0&=\mathcal K_0/R_0+(\log2)/6+0.00009 .
\end{align*}
See \lsrc{Erdos137/MixedRestricted}{16}{314},
\lsrc{Erdos137/MixedRestricted}{61}{315} and
\lsrc{Erdos137/MixedRestricted}{99}{316}.

The rational enclosures used here are
\[
 0.209576\le Y\le0.209577,\qquad
 Z'\ge0.231600,\qquad K_0\le0.40664 .
\]
For the logarithms reduce each positive rational by powers of two
to $1\le x\le2$. With $y=(x-1)/(x+1)$ use
$2\sum_{j=0}^6 y^{2j+1}/(2j+1)$ and add at most
$2y^{15}/(15(1-y^2))$. For the upper bound on $K_0$ use
$\gamma_{\rm E}+\log(2\pi)\ge2.415$
(\lsrc{Erdos137/LogCert}{67}{124}, \lsrc{Erdos137/SmallCost}{72}{125},
\lsrc{Erdos137/HeightCoeffs}{192}{317},
\lsrc{Erdos137/HeightCoeffs}{197}{318},
\lsrc{Erdos137/HeightCoeffs}{202}{319}).
One has $Y-1/6\ge0.042909$ and $Z'-Y\ge0.042909/2$.
For $0\le i,j\le2$, substitution of the three values of $l$ gives
\[
 0.40664+l_{0.209577}(i)\log2+l_{0.209577}(j)\log3
 \le (0.042909/10)B_{ij}\log2 .
\]
These nine comparisons imply \eqref{ht:budget} and complete the
proof of Proposition~\ref{ht:prop}
(\lsrc{Erdos137/HeightCoeffs}{227}{320},
\lsrc{Erdos137/HeightCoeffs}{236}{321},
\lsrc{GeomPoint}{106}{322}).

\section{Construction of the simultaneous trials}\label{sec:trial}
We now discharge the hypothesis of Proposition~\ref{ht:prop}. This is
where the order of choices in the proof matters most. One must exhibit
a single family of tests with three different estimates. Choosing the
tests separately after inspecting each estimate would not give the
comparison in Section~\ref{ht:requests}.

\subsection{What a trial has to achieve}
Fix the data in Section~\ref{ht:requests}. We use $m$ for the even
symmetric degree, $e=[E:\mathbb Q]$, $J$ for the finite index set of
the layout and $o$ for its ordering. Write $P_i,F_j$ for the entry and
exit profiles, respectively, $D$ for the common trace profile, and
$\mathcal R=\sum_i R(P_i)$. For this section the labels $B,C,R$ of a
profile denote three of the five components in \lsrc{ScalarPacket}{11}{323}. The rank balance is
\[
 \mathcal R=e(m+1)mR(D)+\sum_j R(F_j).
\]
Use the graph scale $s$ of the scheduled metric. On
$\{*\}\sqcup J$ put
\begin{align*}
 \beta_*(x)&=(m+1)ex+e s.G-e(m+1)m B(D),& d_*&=m R(D),\\
 \beta_j(x)&=ex+e s.G_j-B(F_j),&d_j&=R(F_j)/e .
\end{align*}
Here $s.G_j$ is the scalar contribution at $j$. Put
$\Pi(x,h)=\sum_i h_i \beta_i(x)$. In particular
\[
 \Pi(x,h-d)-\Pi(x,h)=-x\mathcal R-\sum_i d_i \beta_i(0).
\]
This follows by expansion, with the rank balance used just for the
coefficient of $x$. See \lsrc{UpPredict}{12}{324},
\lsrc{UpPredict}{16}{325} and \lsrc{UpPredict}{25}{326}.

Fix the common test system and an arrangement for the given leaves.
For an accuracy $\eta>0$ we need $k'+1$ readings, indexed by
$j=0,\ldots,k'$, with common width $W$, individual lengths $L_j$,
past lengths $O$ and a common vector $h$. Write $\langle\ \rangle$
for the uniform mean over $j$. Each reading must supply the tests for
the fixed system. Write $c_j,f_j,\lambda_j$ for its change, fee and
loss. If $\mathcal A(O)$ denotes the past contribution,
$\mathcal M(W,O)$ the cost of all markers, $\Gamma$ the local total,
$\Phi=s.\mathrm{flags}$ and $\mathcal D$ the graph determinant term,
the three requirements in \lsrc{UpMeasured}{37}{327} are precisely
\begin{align}
 \langle c_j\rangle &\le
 \langle\Pi(W-L_j,h-d)-\Pi(W-L_j,h)\rangle+\eta,\label{tr:c}\\
 \langle f_j\rangle &\le \mathcal M(W,O)+\eta,\label{tr:f}\\
 \langle\lambda_j\rangle &\ge
 \langle\mathcal A(O)+L_j\mathcal R\rangle+
 \Gamma-\Phi-\mathcal D-\eta.\label{tr:l}
\end{align}
The point of retaining $L_j$ in both estimates is that its contributions
cancel in the graph comparison.

\begin{proposition}\label{tr:route}
For every display and layout in \lsrc{UpRoute}{16}{164}, and all
local choices in \lsrc{UpRequests}{23}{261}, the experiment specified
in Section~\ref{ht:requests} exists. In particular one may obtain
\eqref{tr:c}--\eqref{tr:l} for the same readings, for every positive
$\eta$, after any admissible choice of integral graph presentation.
\end{proposition}

\paragraph{The local data and their supports.}
The eventual row threshold in \lsrc{UpChebPriceStages}{31}{328}
is taken for the leaves before choosing the presentation, system,
arrangement, accuracy and enlarged support.
Use the layout ordering to schedule the split block form. The resulting
metric has the required flag and degree bounds by
\lsrc{UpSequence}{35}{329}. For each row $i$ clear denominators
by a positive integer $d_i'$ and allow an arbitrary integral matrix
on the coordinate set, as in \lsrc{UpChebExperiment}{42}{330}.
The scale $s$ is computed on the raw graph using $B(P_i)/e$ and those
denominators. The proof must work for every such matrix and set of
denominators.

Apply \lsrc{PriceExtension}{73}{331} to the chosen line and local
pairs. This gives a finite extension $\mathcal V$ of the required set
and the local data for the comparison. For the row in question adjoin
the supports of the multipliers and the places where any $d_i'$ is
a nonunit. These are finite since each $d_i'$ is nonzero. Enlarge this
last union to a finite set $\mathcal T$ closed under passage to the
places over its rational primes. It is important that $\mathcal T$ can
depend on the presentation, even though $\mathcal V$ in the request
must already work for every presentation. The extension estimate,
determinant identity and local flag sum give
\begin{equation}\label{tr:v}
 \Gamma\le\sum_{\mathcal T}\mu_v V_v,\qquad
 \mathcal D=\sum_{\mathcal T}\mu_v D_v,\qquad
 \Phi=\sum_{\mathcal T}\mu_v B_v.
\end{equation}
Here $V_v$ is the extended local value, $D_v$ the determinant term,
$B_v$ the local flag contribution of the scheduled graph and $\mu_v$
the place weight. The last identity is
\lsrc{UpChebMetricFlags}{104}{332}. For every $\epsilon>0$ the local
comparison on $\mathcal T$ can be made at $V_v-D_v-\epsilon$.
Indeed the selected lifted prism and the fitted row give
\lsrc{PriceActualBatch}{30}{333}. The leaf evaluation at
$0<u<1$ vanishes and the cut values agree with the observations on
the positive range as required in
\lsrc{UpChebPriceStages}{61}{334}. This also specifies the
support enlargement in \eqref{tr:v}.

\subsection{A sufficient family of finite tests}
Write $s_{\mathcal T}=\sum_{v\in\mathcal T}\mu_v$.
The local estimate used above has a second approximation error.
Choose both local errors equal to
\[
 \epsilon=\frac{\xi}{s_{\mathcal T}+1},\qquad \xi=\eta/6 .
\]
Thus $s_{\mathcal T}\epsilon\le\xi$ and
$2s_{\mathcal T}\epsilon+3\xi\le\eta$. This is the error allocation of
\lsrc{UpChebPriceGraph}{62}{335}.

Here is the precise order of the remaining construction
(\lsrc{UpChebPriceGraph}{52}{336},
\lsrc{UpChebPriceMaster}{54}{337}). Fix a radius and a budget constant.
For arbitrary $\xi,\epsilon'>0$ and a required separation $w\ge1$
choose an upper bound $R$. For every integer step $l\ge0$ there must
be a width parameter $y$ and arbitrarily large integers $G$ for which
the following data exist.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item A finite list of old bands $I_i$ with part labels, such that
$\sum_i |I_i|+\#\{i\}(\log T+3)\le G^{80}$, in logarithmic length.
For this same list one must be able to take arbitrarily large
real times $\theta$.
\item At those times, one common set of signals with multiplier
$\kappa>0$, scale $s_*>0$ and the width bounds for $y$.
There must be stages indexed by $0\le j\le \tau$, each with a
nonzero integer prefix $b_j$, $L_j=\log b_j$ and a common ordered
height vector $h$. Each stage must realize the prescribed local data
and old bands and satisfy the size budget.
\item The prefixes must be units off $\mathcal T$ and satisfy
$b_j P^l\mid b_{j+a'}$, with $P$ the rational prime support product
of $\mathcal T$ and $a'$ a common positive shift. Prefixes are
defined beyond the last stage. The reserve tests must have the same
local gaps as the stages and their weighted mean gap must be at most
$\xi$.
\item The local quantity called the cold term in the formalization,
averaged over $j$ at each $v\in\mathcal T$, must be at most
$B_v+\epsilon'$. The mean change must satisfy \eqref{tr:c}.
Every auxiliary fee, multiplied by $\kappa$, must be at most
$\eta s_*/4$.
\end{enumerate}
In this construction both constants in the first sentence are $1$,
$y=100$, $\tau=G^2$, $a'=1$, and $b_j=P^{jl}$
(\lsrc{UpChebPriceCommon}{284}{338}).
We give the construction first and then the deduction of
\eqref{tr:l} and \eqref{tr:f}.

\paragraph{Choice of heights and errors.}
Injectivity of the ordering, independence of the live rows at every
level, the exact identity for the pure determinant term and positivity
of the weak bounds are collected in
\lsrc{UpFinalCloseQuant}{53}{339}. Their simultaneous use is
justified in \lsrc{UpFinalCloseQuant}{337}{340}.
With $w_v$ the flag weight take
\[
 c=w+\sum_{v\in\mathcal T}(m/2)w_v+\sum_i |d_i|.
\]
This dominates the requested separation, all local shifts and all
discounts. The ordered heights and $R$ furnished by
\lsrc{UpFinalCloseLinear}{170}{341} meet the spacing
conditions at $c,w,1$. Indeed, with $C_o=\sum_i o(i)$ take
$h_i=3c(C_o+1-o(i))$ and $R=3c(C_o+2)$ by
\lsrc{UpChebPriceCommon}{38}{342}. This leaves a margin of $3c$
at each end and a decrease of at least $3c$ whenever the order
strictly increases. In particular $R$ is fixed before $l$.

Let $n$ be the size of the disjoint union of the graph indices and
the coordinate indices, as in \lsrc{UpFinalPlanGrid}{163}{343}. This is
a fixed rank at this point in the proof. Set
\[
 u=\tfrac14\min(\epsilon'/4,\eta/2),\quad
 E_G=\exp(-(\log G)^2),\quad
 A_G=2\{2u+2N_{\rm edge}(4E_G G^{300})\}.
\]
Here $N_{\rm edge}$ is the edge count for the fixed arrangement.
For $D_0$ above a fixed threshold and $G$ sufficiently large we have
\begin{align}
 A_G+\tfrac12 n R e\log(1+\exp(-2D_0))&\le\epsilon',
 &A_G&\le\eta,\label{tr:error}\\
 2nRe/G&\le u,
 &2s_{\mathcal T}G/(G^2+1)+\xi/2&\le\xi .\notag
\end{align}
Here $e$ is the degree of $E$.
Indeed the logarithmic correction is the mass error in
\lsrc{UpChebMetricExtend}{184}{344}, which tends to zero uniformly
above the threshold. The edge error tends to zero since
$300\log G-(\log G)^2\to-\infty$. Also
$\log b_j\le G^2l\log P\le G^{40}$ for all required $j$ once $G$ is
large. These estimates and the eventual cardinality bound for the
mesh times the parts are exactly the simultaneous conditions of
\lsrc{UpFinalBridgeRates}{49}{345} and
\lsrc{UpFinalBridgeRates}{63}{346}. We shall take $G=g^8$.
Any finite intersection of these eventual requirements still holds
for all sufficiently large $g$.

\subsection{Simultaneous placement of the bands}
The grid does two jobs. Its ordinary periods approximate a list of
specified logarithmic phases. A separate period keeps the realized
intervals disjoint. For $k_1=|J|+1$ the target logarithms for the
ordinary primes and for the separate prime are respectively
\[
 u_i=(i+1)(\log G)^8\quad(0\le i<k_1),\qquad u_*=G^6 .
\]
An eligible prime $p$ admits a place of $E$ above $p$, unramified of
residue degree one, prime to the discriminant and generated by an
algebraic integer $\alpha$ satisfying
$|\sigma\alpha|\le \exp(C_0)p^{1/e}$ at every embedding.
The prime supply estimate \lsrc{UpChebRealMass}{57}{347} gives
at least $c_0\exp(u)/(u+1)$ choices in
$(\exp u,2\exp u]$ for large $u$ with fixed positive $C_0,c_0$.

We use the simultaneous placement theorem
\lsrc{UpChebRealSync}{78}{348} with exponent two. Its uniformity in
the excluded prime is essential. The stock bound and the assignment
lemma \lsrc{UpChebRealSync}{27}{349},
\lsrc{UpChebRealSync}{45}{350} give a constant $b_0$ such that,
for all sufficiently large $G$, after excluding any one prescribed
prime we can take eligible $p_i$ with $u_i<\log p_i<u_i+1$
(including $*$), so that for every vector $(x_i)$ there is a $t'$ with
\[
 0\le t'\le \exp(b_0(\log G)^2),\qquad
 \operatorname{dist}(t'-x_i,(\log p_i)\mathbb Z)\le E_G^2
 \quad\text{for every }i .
\]
Indeed the target range follows from
\lsrc{UpChebRealPeriod}{13}{351}, giving
\lsrc{UpChebRealPeriod}{47}{352}. The lower ends tend to infinity,
so we can also require $p_i>P$. This is the application of
\lsrc{UpFinalCloseLinear}{211}{353}. Translation of the targets
allows the search interval for $t'$ to start anywhere
(\lsrc{UpChebRealPhase}{16}{354}).

There are $G$ groups, each with $M'$ candidate and $F'$ additional
positions. A candidate has logarithmic width $\log T$ and the other
widths are positive and at most $G/2$. We use $G(M'+F')\le G^4$
and $\log T\le G/2$. The circle of length $\log p_*$ has enough
room since, for $G\ge4$,
\[
 G(M'+F')\,2(G/2+2)\le G^6\le\log p_* .
\]
In particular the assigned centres, allowing unit phase error, separate
the bands of these widths modulo the extra period. The precise
separation argument is \lsrc{UpChebRealCircles}{12}{355},
\lsrc{UpJetGridHeight}{19}{356}. Reducing into one fundamental
interval, the bands have lower endpoints $p_*^{-s_i}\exp x_i$ for
integer shifts $s_i\ge0$, with the prescribed ratios of endpoints.
The same choice of $x_i$ realizes the ordinary phases for both kinds
of positions.

\paragraph{Keeping the past fixed.}
The required inequalities on $x_i$ also include conditions which hold
for all sufficiently large $-x_i$ once the coordinates $x_j$, $j>i$,
are fixed. One can impose all of them by choosing the coordinates
backwards. In particular one can require any fixed minimum separation.
Now suppose every such grid has a good position, with one of finitely
many auxiliary labels, and that goodness at position $i$ depends only
on the later coordinates, the label and $\theta=-x_i$. For some fixed
position, fixed later coordinates and fixed label, goodness must occur
for arbitrarily large $\theta$. Otherwise, once the later coordinates
are fixed, failure for all the labels is another eventual condition
at that position. Adding it to the backwards construction contradicts
the existence of a good position. This proves the selection step of
\lsrc{UpJetGridLate}{66}{357} and
\lsrc{UpJetGridChoice}{20}{358}. It is stronger than taking a
subsequence with the position constant, since the later coordinates
are real and need not belong to a finite set.

\subsection{A single choice for all matrix tests}
We describe the finite selection used at each grid. This is the main
quantifier issue in the construction. We must select a position before
testing against any of the matrices that give the local flag bounds.
The construction uses the packet selection and polar comparison lemmas
of the formal development. We state the estimates we use explicitly.

\paragraph{Parameters.}
Enlarge $\mathcal T$ to a closed set $\mathcal T'$ with support
divisible by $P$ and at least two
(\lsrc{UpFinalPlanSetup}{87}{359}).
Keep the prefixes on $\mathcal T$. In particular this enlargement
does not alter the unit conditions for $b_j$.
The index alphabet has size $4n$. Its first half is split into a main
and a reserve copy of size $n$ each. The other half consists of $2n$
blank positions. The map to the ordinary phase indices is
\lsrc{UpFinalPlanGrid}{173}{360}. For each part and Galois element
use \lsrc{UpFinalPlanGrid}{442}{361} on its vector of required
volumes. The same allocation constants work for all the vectors
because the mesh and these index sets are finite and each volume is
between zero and their common maximum. This fixes the auxiliary
positions as well as the data for every candidate.

More precisely, apply \lsrc{UpFinalJointSetup}{31}{362}
with initial exponent zero, step $l$, reserve shift one and
$\tau(G)=G^2\le G^{38}$. The hypotheses are $X\ge2$, $T>1$,
$Z+1=2^z$, the positive prime constant $C_0$, nonnegative $R$,
and requested error $u>0$. Use any numbering of the $n$ indices.
The conclusion holds for all sufficiently large $g$ with $G=g^8$,
with one excluded prime allowed to depend on $g$. Choosing the
periods as above therefore supplies the setup
\lsrc{UpFinalJointParams}{41}{363}. In particular the exclusion
is made before the prime tuple is supplied. The construction fixes
a rounded discount $D_0$ above the threshold of \eqref{tr:error}.
The scale choices in \lsrc{UpFinalDirectScale}{47}{364} and
\lsrc{UpFinalDirectScale}{60}{365} control the end errors and
secants at these same eighth powers.

\paragraph{Selection of the coordinate and the position.}
Use the parameter $G$ for the number of coordinates of a word and
$G^2$ alternatives at one coordinate. The tests at the prefixes share
the same packet construction. A packet records the test on a
word, the normalization, and the cost of its shifted versions.
The lower selection estimate is
\lsrc{UpFinalPlanBounds}{4417}{366}.
In its notation take the initial and endpoint allowances $G^{-5}$
and the step allowance $G^{-10}$. At the empty history the centred
error at half the top height is at least $-G^{-5}$. At both ends
of the height range it is at most $G^{-5}$ for every filled initial
segment. The corresponding coordinate estimates are
\lsrc{UpFinalJointMid}{48}{367},
\lsrc{UpFinalJointMid}{115}{368},
\lsrc{UpFinalJointMid}{143}{369} and
\lsrc{UpFinalJointMid}{275}{370}. In the application of the
selection estimate the sum over words is normalized by the interval
mass times $(4n)^G\lceil\exp((\log G)^2)\rceil$.
The grid parameters ensure that the cumulative remainder for the two
ends is strictly less than $G$ times the selection allowance
$\eta_s$. The conclusion is a coordinate $p$ and a valid state at
$p$ such that every allowed continuation with initial slack $\nu$ and
increment vector $\Delta$ satisfies
\[
 \langle\Delta_j\rangle\le 4n(\eta_s+G^{-10})+\nu .
\]
Only after choosing this state do we split its tests.

Fixing all coordinates except $p$ identifies the words with the
product of the set of remaining words and the disjoint union of two
sets of size $2n$ (\lsrc{UpTensorSplitLane}{13}{371}).
In the left half separate the main and reserve coordinates. Identify
the reserve and blank data across the alternatives, and transport
the main data by the isomorphism of their underlying spaces.
The left test then pairs the main test with the sum of a fixed
reserve test and its prefix modification. The right test is blank
and independent of the alternative. The equalities, including the
coordinate outputs after transport, are recorded in
\lsrc{UpFinalJointData}{84}{372}. They allow all comparisons
below to use a single reference for the right test.

For clarity, the uniform gain estimate in this step has the following
form. Let $L$ be an invertible integral $2n$ by $2n$ matrix with
integral inverse and $|\sigma L_{ij}|\le\exp((2G)^2)$ for every
embedding. For the selection height $H_s=\max(1,R)$ take
$H_s\ge h'_1\ge\cdots\ge h'_{2n}\ge0$.
Use the joint archimedean sizes with factor $\exp(-D_0)$.
Write $g_{ij}(L)$ for the offset at $b_j$ plus the sum over embeddings
of the logarithmic row lengths in the corresponding standard frame.
Write $J_i(L)$ for the sum of the pivot sums of the transported orders
over Galois elements and mesh cells, each weighted by its band length
(\lsrc{UpPolarDualBill}{15}{373},
\lsrc{UpChebMetricSelected}{25}{374}). With $\mathcal G_{ij}$ denoting
the gain at alternative $i$ and prefix $j$ in the split test, one index
$i_*$ works for every $L,h'$ in these ranges. In fact
\begin{equation}\label{tr:gain}
 \left|\left\langle\sum_{i=1}^{2n}h'_i
  \bigl(g_{ij}(L)-J_i(L)\bigr)\right\rangle
  -\langle\mathcal G_{i_*j}(L,h')\rangle\right|\le u .
\end{equation}
Here the linear expression uses \lsrc{UpPolarTotals}{9}{375}.

To see the precision needed, put
$\xi_s=u/(12(2n+2))$ and $\eta_s=\xi_s/(16n)$.
For large $G$ the preceding continuation estimate with $\nu=0$
is at most $\xi_s/2$. The comparison for a subslice uses the
following elementary fact. If $A>0$ and $\phi$ is convex on $[-A,A]$,
$\phi(0)=0$ and $|\phi(\pm A)|\le K$, then
$|\phi(z)|\le zK/A$ for $0\le z\le A$.
The upper bound uses the chord from $0$ to $A$. For the lower bound
write $0$ as a convex combination of $-A$ and $z$.
This two-sided estimate \lsrc{UpFinalJointCore}{660}{376}
is used in \lsrc{UpFinalJointVary}{451}{377}.
The relevant right comparisons are at $H_s$ and
$(H_s/2)(1+G^{-2})$, the left comparison at $H_s/2$.
With the uniform coordinate bounds
\lsrc{UpFinalJointVary}{70}{378} and the subslice
variation \lsrc{UpFinalJointVary}{164}{379}, the left and
shorter right errors are at most $\xi_s/2$ and the full right error
at most $\xi_s$. The polar selection lemma
\lsrc{UpFinalFillMenu}{2216}{380} now bounds the error
on the entire ordered box by $2(2n+2)\cdot6\xi_s=u$.
The simultaneous specialization, including the common data,
the field and size constraints, and the prefix outputs, is
\lsrc{UpFinalJointPick}{25}{381}.
A different $i_*$ for each matrix would give no common family
for the finite places.

\subsection{Fees, shifts and the two estimates on the chosen tests}
At each position choose a budget depending on the later coordinates
only. Write $\mathcal F_i$ for the bound for live tests, $\mathcal F_i^0$ for the
bound for a blank test, $r_0$ for the upper bound $(4n)^G$ on the number of remaining words
obtained by allowing all words (\lsrc{UpFinalSheetPartLiveFee}{73}{382}),
and $r_1$ for the number of side indices in
\lsrc{UpFinalSheetPartLate}{90}{383}. Take
\[
 A_i=\max\{\mathcal F_i+r_0 r_1 \mathcal F_i^0,\ r_0 n \mathcal F_i^0\},\qquad
 b_*=\min\{\xi/2,\eta/4\}\lceil\exp((\log G)^2)\rceil\,\omega ,
\]
where $\omega>0$ is the mass of the common interval.
Fix the later coordinates. For sufficiently negative $x_i$ we have
$\exp(x_i)\max(A_i,0)\le b_*$. Impose this condition
simultaneously at every position. The two alternatives in the maximum
pay for the auxiliary tests and the reserve respectively. At the
chosen position $\kappa=\exp(x_i)$ and
$s_*\ge\lceil\exp((\log G)^2)\rceil\omega$. The estimates are
\[
 \kappa\,\mathrm{fee}_{\rm res}\le \xi s_*/2,\qquad
 \kappa\,\mathrm{fee}_{{\rm aux},j}\le\eta s_*/4 .
\]
These are the two conclusions of \lsrc{UpFinalSheetPartLate}{121}{384}.
Neither the budget nor its threshold uses the subsequent choice of $i_*$.

The pure side test at index zero and its typed values specify the
common signals. The reserve uses the fixed pure reserve test and
its typed values with the prescribed pace and the first fee inequality
(\lsrc{UpFinalBridgeReserve}{73}{385},
\lsrc{UpFinalBridgeStages}{88}{386}). In the reserve estimate the
normalized cost of an initial test plus its allotment less the cost of
its advance is bounded above by $\delta_j-\delta_{j+1}$, with
$|\delta_j|\le G$. Summing cancels all the interior terms. The
weighted mean gap is at most
\[
 \frac{2G s_{\mathcal T}}{G^2+1}+\xi/2\le\xi .
\]
This is the shift-one instance of \lsrc{UpReserveMean}{34}{387}
and \lsrc{UpChebPriceChain}{50}{388}. The gap at $v$ agrees
with the gap in the actual stage at $b_{j+1}$, including at the last
index $j=G^2$. The equality uses the same prefix modification in
the reserve and in the split test.

For each $v\in\mathcal T$ use the flag row matrix. Use also the pure
matrix of the graph rows. Both have determinant one
(\lsrc{UpChebMetricRows}{21}{389}, \lsrc{ScalarFrameOrder}{13}{390}).
Their sizes are controlled simultaneously for large $G$ since
$\mathcal T$ is finite. The placement and order transport of
\lsrc{UpFinalBridgePhi}{104}{391} and
\lsrc{UpFinalBridgePhi}{109}{392} allow the two applications
of \eqref{tr:gain}. The actual width has an extra summand $1/G$, so the row offset
rises by $e/G$ at every prefix (\lsrc{UpFinalBridgeMean}{91}{393}).
On the box of height $R$ this changes the linear expression by at
most $2nRe/G\le u$ by \lsrc{UpFinalBridgeFit}{60}{394}. Together
with \eqref{tr:gain} this gives the $2u$ allowance before transfer
through the edges. For the pure matrix the resulting error is $A_G$.
For a flag matrix add the mass error in \eqref{tr:error}.
Thus we get \eqref{tr:c} and the required cold estimates at the
same position. The precise passage from split gains to readings is
\lsrc{UpFinalSheetPartRead}{206}{395}
as applied in \lsrc{UpFinalBridgeAtTime}{76}{396}.

The width, budget, local input and old bands of these stages are given
by \lsrc{UpFinalBridgeBoard}{108}{397},
\lsrc{UpFinalBridgeBudget}{126}{398},
\lsrc{UpFinalBridgeInput}{112}{399} and
\lsrc{UpFinalBridgeStages}{84}{400}. Here the numerical,
cardinality and matrix bounds are taken on one common tail in $g$,
before a pass through the grid. The construction with these bounds is
\lsrc{UpFinalSheetPartMake}{30}{401}. Choosing the position by
\lsrc{UpFinalBridgeSelected}{60}{402} and using the
fixed-past argument above gives a fixed old list and unbounded
$\theta$. More explicitly, the band bound $G^{80}$ and the repeated
choice of time enter \lsrc{UpJetGridStage}{88}{403}. The order
of the setup, selection and construction is expressed by
\lsrc{UpFinalBridgePolar}{114}{404},
\lsrc{UpFinalBridgeOuter}{66}{405} and
\lsrc{UpFinalPlanSheet}{21}{406}. The passage from the
eighth powers to arbitrarily large $G$ uses only $g^8\to\infty$.

\subsection{From the finite tests to the experiment}
\begin{proof}[Conclusion of the proof of Proposition~\ref{tr:route}]
The grid argument gives the family of stages in the asserted order
by \lsrc{UpFinalCloseQuant}{319}{407} and
\lsrc{UpFinalCloseQuant}{463}{408}. We now use it with
$\epsilon'=\epsilon$. First obtain the separation $w$ required by the
uniform local comparison \lsrc{UpChebPriceDebit}{182}{409}. After
choosing $R$ obtain $l$ from that comparison. Choose $y$ as above.
The unbounded set of admissible $G$ meets the two eventual conditions
of the local comparison and \lsrc{UpChebPriceSettle}{56}{410}.
Having fixed the old bands, choose $\theta$ in the corresponding
eventual range. This is why the second unbounded choice was needed.

Sum the local comparisons with weights $\mu_v$. For $p_v$ the rational
prime below $v$, the prefix term before summation is
$\mathcal R\operatorname{ord}_{p_v}(b_j)\log p_v$. Since $b_j$
is a unit off $\mathcal T$, the weighted sum is $\mathcal R\log b_j$
by \lsrc{PriceWarmPF}{31}{411}. The weighted prior terms give
$\mathcal A(O)-\mathrm{oldRate}(O)$ by \lsrc{PriceWarmSum}{21}{412}.
The supplementary places disjoint from $\mathcal T$ supply at least
$\mathrm{oldRate}(O)-\xi$ on average (\lsrc{UpChebPriceMean}{20}{413}).

By \eqref{tr:v}
the value less determinant contributes at least $\Gamma-\mathcal D$.
The average cold term contributes a subtraction of at most
$\Phi+s_{\mathcal T}\epsilon'$. In addition to the $\xi$ just allowed on the supplementary places,
the reserve bound costs at most $\xi$. Including the two local errors gives a total allowance at most
$2s_{\mathcal T}\epsilon+3\xi\le\eta$. This is the sum in
\lsrc{UpChebPriceSettle}{92}{414} and \lsrc{UpChebPriceMaster}{82}{415}.
Taking $W$ and $O$ to be the common width and past means, and
$L_j=\log b_j$, gives \eqref{tr:l} by
\lsrc{UpChebPriceCharges}{59}{416}. The finite-set lower
bound of \lsrc{UpChebPriceBills}{47}{417} passes to full loss by
\lsrc{UpChebEnlarge}{48}{418}, preserving change and auxiliary fee.
The passage to the
realization of the common system is
\lsrc{UpChebPriceVarying}{43}{419}.

The remaining estimate \eqref{tr:f} holds on a further tail by
\lsrc{UpAverageFee}{30}{420} and the auxiliary fee bound.
The discount and routing identities of \lsrc{UpChebExecution}{25}{421}
give the balance hypotheses for \lsrc{UpChebRunSupply}{42}{422}.
Consequently each reading supplies the required tests and the three
inequalities hold simultaneously, precisely the construction of
\lsrc{UpChebTrial}{59}{423}. We have obtained the experiment
for arbitrary admissible graph data and tolerance on the same
$\mathcal V$. The formal implications are
\lsrc{UpChebPriceRoute}{13}{424},
\lsrc{UpChebPriceEnd}{51}{425},
\lsrc{UpChebExperiment}{63}{426} and
\lsrc{UpChebEnd}{50}{427}. This proves the proposition.
\end{proof}

\section{Proof of Theorem~\ref{main} and comparison of statements}\label{sec:end}
\begin{proof}[Proof of Theorem~\ref{main}]
The construction of Section~\ref{sec:trial} supplies the trials required
in Section~\ref{sec:height}. The resulting estimate \eqref{sh:height}
is the height input to the classification in Section~\ref{sec:short}.
Thus every product with $3\le k\le12$ has a simple prime. For $k\ge13$
use Section~\ref{sec:long}. These intervals are disjoint and exhaustive.
Formally the application of the height bound to the finite certificates
is \lsrc{Erdos137/FiniteDone}{37}{60}. The reduction to
$k\le12$ and the final implication are
\lsrc{Application}{522}{428}, \lsrc{Application}{533}{61}
and \lsrc{Application}{602}{62}. The final composition is
\lsrc{UpConclusion}{8}{429},
\lsrc{UpFinalCloseQuant}{470}{430} and
\lsrc{UpFinalSolution}{14}{431}.
\end{proof}
To match the original question set $n=a-1$. The map $i\mapsto a+i$
is a bijection from $0\le i<k$ to $n<x\le n+k$. The case $a=1$
corresponds to $n=0$. Every factor is positive, so membership in the
finite set of prime factors is equivalent to primality and divisibility.
Negating powerfulness therefore gives the asserted witness without a
hypothesis about factorization at zero. See
\lsrc{Erdos137/Basic}{15}{432}, \lsrc{Erdos137/Basic}{29}{433},
\lsrc{UpFinalCloseStatement}{88}{434} and
\lsrc{UpFinalSolution}{19}{435}. The local transcription of
\cite{FC} is compared in \lsrc{UpFinalCloseStatement}{56}{436}
and answered by \lsrc{UpFinalSolution}{24}{437}.

\paragraph{Verification and scope.}
The accompanying \href{\repo/blob/\pin/Lean/Audit.lean}{statement audit}
also proves the negative answer with divisibility written out. All four
final axiom reports list only propositional extensionality, classical
choice and soundness of quotients. Reproduction instructions and the
incremental build record are in \href{\repo/blob/\pin/Lean/README.md}{the
proof repository}. The import closure has 3,564 bundled modules, including
the entry module. Some modules contain auxiliary results that the final
theorem does not use. We cite intermediate theorems at their points of
application and leave their full proof terms and the large data tables
in the linked development. Lean checks the formal statements and their
proofs. The prose and its correspondence with those statements are matters
for mathematical review.

\paragraph{Contributions.}
Xiru An initiated and directed this project and supplied preliminary work
on centres having all prime exponents at least three. OpenAI Codex,
including parallel agents, developed the arguments, computations and
formal proofs under that direction and drafted this companion. Agents
in Antigravity contributed to the final Lean construction and checks.
The formalization reuses the OpenAI sources \cite{OAI}, including work
on the Beal problem, and material from the author's earlier
\href{https://github.com/dawncx0825/JSP-000300-Lean/tree/d1344db5b7ea267daa381975388b9969ba17aa5e}{JSP-000300 project}.
See the \href{\repo/blob/\pin/Lean/README.md}{source and attribution notes}
for the division of work. All checks reported here are internal.

\clearpage
\appendix
\section{Index of formal results}\label{app:index}
Each number identifies a declaration in the fixed version of the proof.
Paths start at \texttt{Lean/src/}. Line numbers and links refer to
\href{\repo/commit/\pin}{\texttt{\pin}}.
The identifiers below are local to the indicated files. A citation
can refer to a definition or an intermediate result used in a proof.
\begingroup
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.05}
\fontsize{8}{9.9}\selectfont
\begin{longtable}{@{}r l l@{}}
\toprule
Ref. & Module and line & Declaration\\\midrule\endfirsthead
\toprule Ref. & Module and line & Declaration\\\midrule\endhead
\bottomrule\endfoot
\lsrc{Erdos137/Weak}{6}{1} & \texttt{Erdos137/Weak:6} & \texttt{Weak}\\
\lsrc{Erdos137/Short}{8}{2} & \texttt{Erdos137/Short:8} & \texttt{Restricted}\\
\lsrc{Erdos137/HeightTable}{19}{3} & \texttt{Erdos137/HeightTable:19} & \texttt{HeightInput}\\
\lsrc{Erdos137/HeightTable}{9}{4} & \texttt{Erdos137/HeightTable:9} & \texttt{cap}\\
\lsrc{Erdos137/ClassCore}{61}{5} & \texttt{Erdos137/ClassCore:61} & \texttt{capClip}\\
\lsrc{Erdos137/Cover}{54}{6} & \texttt{Erdos137/Cover:54} & \texttt{cleanTriple}\\
\lsrc{Erdos137/Short}{14}{7} & \texttt{Erdos137/Short:14} & \texttt{restrictedWindow}\\
\lsrc{Erdos137/Near}{12}{8} & \texttt{Erdos137/Near:12} & \texttt{near}\\
\lsrc{Erdos137/Short}{28}{9} & \texttt{Erdos137/Short:28} & \texttt{contains48}\\
\lsrc{Erdos137/Short}{42}{10} & \texttt{Erdos137/Short:42} & \texttt{short\_of\_classification}\\
\lsrc{Erdos137/WeakCore}{9}{11} & \texttt{Erdos137/WeakCore:9} & \texttt{weakSquarefree}\\
\lsrc{Erdos137/WeakCore}{73}{12} & \texttt{Erdos137/WeakCore:73} & \texttt{weakCore}\\
\lsrc{Erdos137/ClassCore}{50}{13} & \texttt{Erdos137/ClassCore:50} & \texttt{coreMask}\\
\lsrc{Erdos137/HeightTable}{62}{14} & \texttt{Erdos137/HeightTable:62} & \texttt{weightedCenter}\\
\lsrc{Erdos137/HeightTable}{79}{15} & \texttt{Erdos137/HeightTable:79} & \texttt{boundedCenter}\\
\lsrc{Erdos137/HeightCore}{7}{16} & \texttt{Erdos137/HeightCore:7} & \texttt{coreBound}\\
\lsrc{Erdos137/ClassCore}{66}{17} & \texttt{Erdos137/ClassCore:66} & \texttt{classifyCore}\\
\lsrc{Erdos137/WindowCheck}{9}{18} & \texttt{Erdos137/WindowCheck:9} & \texttt{windowPrime\_sound}\\
\lsrc{Erdos137/PrimeCover}{9}{19} & \texttt{Erdos137/PrimeCover:9} & \texttt{largePrime\_sound}\\
\lsrc{Erdos137/SquareGrid}{9}{20} & \texttt{Erdos137/SquareGrid:9} & \texttt{singleBad}\\
\lsrc{Erdos137/Rough}{8}{21} & \texttt{Erdos137/Rough:8} & \texttt{roughPower}\\
\lsrc{Erdos137/SquareGrid}{21}{22} & \texttt{Erdos137/SquareGrid:21} & \texttt{roughBad}\\
\lsrc{Erdos137/AnchorGrid}{19}{23} & \texttt{Erdos137/AnchorGrid:19} & \texttt{walkSound}\\
\lsrc{Erdos137/Weak}{55}{24} & \texttt{Erdos137/Weak:55} & \texttt{squareNeighbours}\\
\lsrc{Erdos137/Weak}{10}{25} & \texttt{Erdos137/Weak:10} & \texttt{weakParam}\\
\lsrc{Erdos137/SquareGrid}{74}{26} & \texttt{Erdos137/SquareGrid:74} & \texttt{sqSound}\\
\lsrc{Erdos137/SquareGrid}{84}{27} & \texttt{Erdos137/SquareGrid:84} & \texttt{sqAbove}\\
\lsrc{Erdos137/SquareGrid}{91}{28} & \texttt{Erdos137/SquareGrid:91} & \texttt{sqB}\\
\lsrc{Erdos137/SquareGrid}{98}{29} & \texttt{Erdos137/SquareGrid:98} & \texttt{sqC}\\
\lsrc{Erdos137/SquareGrid}{105}{30} & \texttt{Erdos137/SquareGrid:105} & \texttt{squareConclusion}\\
\lsrc{Erdos137/SquareTable}{8128}{31} & \texttt{Erdos137/SquareTable:8128} & \texttt{squareDone}\\
\lsrc{Erdos137/ClassPlan}{12}{32} & \texttt{Erdos137/ClassPlan:12} & \texttt{unit6All}\\
\lsrc{Erdos137/ClassPlans}{6127}{33} & \texttt{Erdos137/ClassPlans:6127} & \texttt{corePlansMask}\\
\lsrc{Erdos137/ClassPlan}{57}{34} & \texttt{Erdos137/ClassPlan:57} & \texttt{tilesCover}\\
\lsrc{Erdos137/ClassPlan}{88}{35} & \texttt{Erdos137/ClassPlan:88} & \texttt{plansCover}\\
\lsrc{Erdos137/ClassPlans}{6123}{36} & \texttt{Erdos137/ClassPlans:6123} & \texttt{corePlansOK}\\
\lsrc{Erdos137/ClassWitness}{53}{37} & \texttt{Erdos137/ClassWitness:53} & \texttt{coreStepSound}\\
\lsrc{Erdos137/ClassDirect}{16}{38} & \texttt{Erdos137/ClassDirect:16} & \texttt{sound}\\
\lsrc{Erdos137/ClassSplit}{7}{39} & \texttt{Erdos137/ClassSplit:7} & \texttt{classSplit}\\
\lsrc{Erdos137/ClassSplitTile}{25}{40} & \texttt{Erdos137/ClassSplitTile:25} & \texttt{splitRow}\\
\lsrc{Erdos137/ClassPell}{134}{41} & \texttt{Erdos137/ClassPell:134} & \texttt{squareImpossible}\\
\lsrc{Erdos137/ClassPell}{44}{42} & \texttt{Erdos137/ClassPell:44} & \texttt{interpolation}\\
\lsrc{Erdos137/ClassPell}{121}{43} & \texttt{Erdos137/ClassPell:121} & \texttt{coneSound}\\
\lsrc{Erdos137/ClassPellRows}{668}{44} & \texttt{Erdos137/ClassPellRows:668} & \texttt{pellRowsChecked}\\
\lsrc{Erdos137/ClassPellRows}{698}{45} & \texttt{Erdos137/ClassPellRows:698} & \texttt{pellRowAllowed}\\
\lsrc{Erdos137/ClassPellEnd}{35}{46} & \texttt{Erdos137/ClassPellEnd:35} & \texttt{pellEndsChecked}\\
\lsrc{Erdos137/ClassSplitPlans}{18}{47} & \texttt{Erdos137/ClassSplitPlans:18} & \texttt{splitPlansChecked}\\
\lsrc{Erdos137/ClassRange}{85}{48} & \texttt{Erdos137/ClassRange:85} & \texttt{powModEq}\\
\lsrc{Erdos137/ClassSplit}{93}{49} & \texttt{Erdos137/ClassSplit:93} & \texttt{classEuler}\\
\lsrc{Erdos137/ClassSplit}{118}{50} & \texttt{Erdos137/ClassSplit:118} & \texttt{classResidues}\\
\lsrc{Erdos137/ClassCube}{38}{51} & \texttt{Erdos137/ClassCube:38} & \texttt{piece}\\
\lsrc{Erdos137/ClassCube}{75}{52} & \texttt{Erdos137/ClassCube:75} & \texttt{finish}\\
\lsrc{Erdos137/ClassCubeBatch}{25}{53} & \texttt{Erdos137/ClassCubeBatch:25} & \texttt{batchSound}\\
\lsrc{Erdos137/ClassCubeBatch}{47}{54} & \texttt{Erdos137/ClassCubeBatch:47} & \texttt{batchOne}\\
\lsrc{Erdos137/ClassCubeBatch}{54}{55} & \texttt{Erdos137/ClassCubeBatch:54} & \texttt{batchFinish}\\
\lsrc{Erdos137/Cube001Row001}{92}{56} & \texttt{Erdos137/Cube001Row001:92} & \texttt{cube001\_1}\\
\lsrc{Erdos137/PlanJoin}{8}{57} & \texttt{Erdos137/PlanJoin:8} & \texttt{planFromRows}\\
\lsrc{Erdos137/FiniteDone}{9}{58} & \texttt{Erdos137/FiniteDone:9} & \texttt{plansDone}\\
\lsrc{Erdos137/ClassPlans}{6133}{59} & \texttt{Erdos137/ClassPlans:6133} & \texttt{coreRowsOfPlans}\\
\lsrc{Erdos137/FiniteDone}{37}{60} & \texttt{Erdos137/FiniteDone:37} & \texttt{classificationOfHeight}\\
\lsrc{Application}{533}{61} & \texttt{Application:533} & \texttt{ofClassification}\\
\lsrc{Application}{602}{62} & \texttt{Application:602} & \texttt{ofHeight}\\
\lsrc{Erdos137/Near}{7}{63} & \texttt{Erdos137/Near:7} & \texttt{simpleAt}\\
\lsrc{Application}{513}{64} & \texttt{Application:513} & \texttt{from13}\\
\lsrc{Erdos137/Certificate}{44}{65} & \texttt{Erdos137/Certificate:44} & \texttt{ok\_sound}\\
\lsrc{Erdos137/WindowCheck}{31}{66} & \texttt{Erdos137/WindowCheck:31} & \texttt{windowCheck\_sound}\\
\lsrc{Erdos137/SmallBox}{7688}{67} & \texttt{Erdos137/SmallBox:7688} & \texttt{boundedStart}\\
\lsrc{Erdos137/Lower}{774}{68} & \texttt{Erdos137/Lower:774} & \texttt{lowerMiddle}\\
\lsrc{Erdos137/Middle}{774}{69} & \texttt{Erdos137/Middle:774} & \texttt{middle}\\
\lsrc{Erdos137/PrimeCover}{35}{70} & \texttt{Erdos137/PrimeCover:35} & \texttt{primeCheck\_sound}\\
\lsrc{Erdos137/AllLengths}{200}{71} & \texttt{Erdos137/AllLengths:200} & \texttt{allLengthsFrom17}\\
\lsrc{Erdos137/Binomial}{9}{72} & \texttt{Erdos137/Binomial:9} & \texttt{chooseUpper}\\
\lsrc{Erdos137/Ratio}{7}{73} & \texttt{Erdos137/Ratio:7} & \texttt{ratioBound}\\
\lsrc{Erdos137/LogBounds}{13}{74} & \texttt{Erdos137/LogBounds:13} & \texttt{smallPrimesCost}\\
\lsrc{Erdos137/Ratio}{42}{75} & \texttt{Erdos137/Ratio:42} & \texttt{ratioCost}\\
\lsrc{Erdos137/Square}{10}{76} & \texttt{Erdos137/Square:10} & \texttt{largePrimeChoose}\\
\lsrc{Erdos137/Square}{45}{77} & \texttt{Erdos137/Square:45} & \texttt{belowSquare}\\
\lsrc{Erdos137/Active}{10}{78} & \texttt{Erdos137/Active:10} & \texttt{existsPeaks}\\
\lsrc{Erdos137/Active}{27}{79} & \texttt{Erdos137/Active:27} & \texttt{localLoss}\\
\lsrc{Erdos137/LogMass}{25}{80} & \texttt{Erdos137/LogMass:25} & \texttt{logActive}\\
\lsrc{Erdos137/LogMass}{44}{81} & \texttt{Erdos137/LogMass:44} & \texttt{logFiber}\\
\lsrc{Erdos137/LogBlock}{8}{82} & \texttt{Erdos137/LogBlock:8} & \texttt{logBlockLoss}\\
\lsrc{OAI/NumberTheory/Beal/SpectralBound/Inequality}{21}{83} & \texttt{OAI/NumberTheory/Beal/SpectralBound/Inequality:21} & \texttt{inequality}\\
\lsrc{OAI/NumberTheory/Beal/Jets}{29}{84} & \texttt{OAI/NumberTheory/Beal/Jets:29} & \texttt{JBound}\\
\lsrc{Erdos137/Local}{16}{85} & \texttt{Erdos137/Local:16} & \texttt{integerJet}\\
\lsrc{Erdos137/Flags}{30}{86} & \texttt{Erdos137/Flags:30} & \texttt{blockFlagFits}\\
\lsrc{Erdos137/PrimeLift}{21}{87} & \texttt{Erdos137/PrimeLift:21} & \texttt{liftSum}\\
\lsrc{Erdos137/BlockStable}{20}{88} & \texttt{Erdos137/BlockStable:20} & \texttt{blockFlagStable}\\
\lsrc{Erdos137/Input}{52}{89} & \texttt{Erdos137/Input:52} & \texttt{blockInput}\\
\lsrc{Erdos137/Fee}{19}{90} & \texttt{Erdos137/Fee:19} & \texttt{thetaCost}\\
\lsrc{Erdos137/Reduction}{21}{91} & \texttt{Erdos137/Reduction:21} & \texttt{stripComparison}\\
\lsrc{Erdos137/Gram}{61}{92} & \texttt{Erdos137/Gram:61} & \texttt{paddedXi}\\
\lsrc{Erdos137/Geometry}{83}{93} & \texttt{Erdos137/Geometry:83} & \texttt{scalarOfBound}\\
\lsrc{Erdos137/Radius}{96}{94} & \texttt{Erdos137/Radius:96} & \texttt{radiusScalar}\\
\lsrc{Application}{55}{95} & \texttt{Application:55} & \texttt{scalarComparison}\\
\lsrc{Application}{448}{96} & \texttt{Application:448} & \texttt{radiusComparison}\\
\lsrc{Erdos137/Gain}{12}{97} & \texttt{Erdos137/Gain:12} & \texttt{clipInterior}\\
\lsrc{Erdos137/MidGain}{13}{98} & \texttt{Erdos137/MidGain:13} & \texttt{midIdentity}\\
\lsrc{Erdos137/BetterGain}{18}{99} & \texttt{Erdos137/BetterGain:18} & \texttt{betterGain}\\
\lsrc{Erdos137/BetterCost}{58}{100} & \texttt{Erdos137/BetterCost:58} & \texttt{betterCost36}\\
\lsrc{Erdos137/BetterMass}{31}{101} & \texttt{Erdos137/BetterMass:31} & \texttt{betterMass}\\
\lsrc{Erdos137/BetterReal}{29}{102} & \texttt{Erdos137/BetterReal:29} & \texttt{betterReal}\\
\lsrc{Application}{75}{103} & \texttt{Application:75} & \texttt{farLong}\\
\lsrc{Erdos137/MidTable}{927}{104} & \texttt{Erdos137/MidTable:927} & \texttt{midTable}\\
\lsrc{Erdos137/FiberSum}{9}{105} & \texttt{Erdos137/FiberSum:9} & \texttt{weightedMass}\\
\lsrc{Erdos137/MidGain}{35}{106} & \texttt{Erdos137/MidGain:35} & \texttt{midLower}\\
\lsrc{Erdos137/MidReal}{8}{107} & \texttt{Erdos137/MidReal:8} & \texttt{midLoss}\\
\lsrc{Erdos137/MidNat}{44}{108} & \texttt{Erdos137/MidNat:44} & \texttt{verified}\\
\lsrc{Erdos137/MidCost}{39}{109} & \texttt{Erdos137/MidCost:39} & \texttt{midCost}\\
\lsrc{Erdos137/MidReal}{24}{110} & \texttt{Erdos137/MidReal:24} & \texttt{midEstimates}\\
\lsrc{Application}{153}{111} & \texttt{Application:153} & \texttt{midFar}\\
\lsrc{Erdos137/SmallMargin}{8}{112} & \texttt{Erdos137/SmallMargin:8} & \texttt{smallMargin}\\
\lsrc{Erdos137/Teen}{74}{113} & \texttt{Erdos137/Teen:74} & \texttt{teenMargin}\\
\lsrc{Erdos137/LastTwo}{88}{114} & \texttt{Erdos137/LastTwo:88} & \texttt{twoMargin}\\
\lsrc{Erdos137/RadiusData}{20}{115} & \texttt{Erdos137/RadiusData:20} & \texttt{radiusMargin}\\
\lsrc{Erdos137/SmallNat}{6}{116} & \texttt{Erdos137/SmallNat:6} & \texttt{pointOK}\\
\lsrc{Erdos137/SmallPoint}{16}{117} & \texttt{Erdos137/SmallPoint:16} & \texttt{smallPoint}\\
\lsrc{Erdos137/RadiusPoint}{32}{118} & \texttt{Erdos137/RadiusPoint:32} & \texttt{radiusOK}\\
\lsrc{Erdos137/RadiusPoint}{48}{119} & \texttt{Erdos137/RadiusPoint:48} & \texttt{radiusPoint}\\
\lsrc{Erdos137/PeakLoss}{10}{120} & \texttt{Erdos137/PeakLoss:10} & \texttt{peakLoss}\\
\lsrc{Erdos137/SmallVal}{12}{121} & \texttt{Erdos137/SmallVal:12} & \texttt{activeCost}\\
\lsrc{Erdos137/GlobalLoss}{15}{122} & \texttt{Erdos137/GlobalLoss:15} & \texttt{globalLoss}\\
\lsrc{Erdos137/SmallLogs}{48}{123} & \texttt{Erdos137/SmallLogs:48} & \texttt{priceBound}\\
\lsrc{Erdos137/LogCert}{67}{124} & \texttt{Erdos137/LogCert:67} & \texttt{logCert}\\
\lsrc{Erdos137/SmallCost}{72}{125} & \texttt{Erdos137/SmallCost:72} & \texttt{smallGamma}\\
\lsrc{Erdos137/SmallRHS}{8}{126} & \texttt{Erdos137/SmallRHS:8} & \texttt{smallRHS}\\
\lsrc{Erdos137/RadiusRHS}{7}{127} & \texttt{Erdos137/RadiusRHS:7} & \texttt{radiusRHS}\\
\lsrc{Erdos137/SmallTable}{177}{128} & \texttt{Erdos137/SmallTable:177} & \texttt{smallTable}\\
\lsrc{Erdos137/SmallReal}{36}{129} & \texttt{Erdos137/SmallReal:36} & \texttt{smallStrict}\\
\lsrc{Erdos137/Teen}{36}{130} & \texttt{Erdos137/Teen:36} & \texttt{teenData}\\
\lsrc{Erdos137/LastTwo}{54}{131} & \texttt{Erdos137/LastTwo:54} & \texttt{twoData}\\
\lsrc{Erdos137/RadiusData}{54}{132} & \texttt{Erdos137/RadiusData:54} & \texttt{radiusData}\\
\lsrc{Application}{231}{133} & \texttt{Application:231} & \texttt{smallFar}\\
\lsrc{Application}{295}{134} & \texttt{Application:295} & \texttt{teenFar}\\
\lsrc{Application}{396}{135} & \texttt{Application:396} & \texttt{large14}\\
\lsrc{Application}{461}{136} & \texttt{Application:461} & \texttt{above47}\\
\lsrc{Application}{392}{137} & \texttt{Application:392} & \texttt{large13}\\
\lsrc{Erdos137/BitTile}{22}{138} & \texttt{Erdos137/BitTile:22} & \texttt{tile\_bit}\\
\lsrc{Erdos137/BitMask}{22}{139} & \texttt{Erdos137/BitMask:22} & \texttt{passBits}\\
\lsrc{Erdos137/BitProof}{34}{140} & \texttt{Erdos137/BitProof:34} & \texttt{bitSegment}\\
\lsrc{Erdos137/BitTable}{388}{141} & \texttt{Erdos137/BitTable:388} & \texttt{bitRows}\\
\lsrc{Erdos137/Pair14}{62}{142} & \texttt{Erdos137/Pair14:62} & \texttt{pair14}\\
\lsrc{Erdos137/StrideProof}{35}{143} & \texttt{Erdos137/StrideProof:35} & \texttt{viable}\\
\lsrc{Erdos137/Stride}{64}{144} & \texttt{Erdos137/Stride:64} & \texttt{mark\_spec}\\
\lsrc{Erdos137/StrideExtra}{7}{145} & \texttt{Erdos137/StrideExtra:7} & \texttt{prime1009433}\\
\lsrc{Erdos137/StrideProof}{56}{146} & \texttt{Erdos137/StrideProof:56} & \texttt{strideRow}\\
\lsrc{Erdos137/StrideTable}{6154}{147} & \texttt{Erdos137/StrideTable:6154} & \texttt{strideRows}\\
\lsrc{Erdos137/StrideProof}{76}{148} & \texttt{Erdos137/StrideProof:76} & \texttt{closeStride}\\
\lsrc{Erdos137/Clean13}{51}{149} & \texttt{Erdos137/Clean13:51} & \texttt{cleanPower}\\
\lsrc{Erdos137/Anchor}{38}{150} & \texttt{Erdos137/Anchor:38} & \texttt{anchor13}\\
\lsrc{Erdos137/PowerParam}{39}{151} & \texttt{Erdos137/PowerParam:39} & \texttt{powerParam}\\
\lsrc{Erdos137/Unit30}{7}{152} & \texttt{Erdos137/Unit30:7} & \texttt{unit30}\\
\lsrc{Erdos137/Anchor}{16}{153} & \texttt{Erdos137/Anchor:16} & \texttt{pairHit\_sound}\\
\lsrc{Erdos137/AnchorGrid}{47}{154} & \texttt{Erdos137/AnchorGrid:47} & \texttt{gridSound}\\
\lsrc{Erdos137/AnchorGrid}{76}{155} & \texttt{Erdos137/AnchorGrid:76} & \texttt{aboveGrid}\\
\lsrc{Erdos137/AnchorTable}{6245}{156} & \texttt{Erdos137/AnchorTable:6245} & \texttt{gridDone}\\
\lsrc{Erdos137/AnchorGrid}{82}{157} & \texttt{Erdos137/AnchorGrid:82} & \texttt{gridConclusion}\\
\lsrc{Application}{121}{158} & \texttt{Application:121} & \texttt{arbitraryStartLong}\\
\lsrc{Application}{197}{159} & \texttt{Application:197} & \texttt{from35}\\
\lsrc{Application}{261}{160} & \texttt{Application:261} & \texttt{from17}\\
\lsrc{Application}{325}{161} & \texttt{Application:325} & \texttt{from15}\\
\lsrc{Application}{408}{162} & \texttt{Application:408} & \texttt{from14}\\
\lsrc{Application}{493}{163} & \texttt{Application:493} & \texttt{from13OfGrid}\\
\lsrc{UpRoute}{16}{164} & \texttt{UpRoute:16} & \texttt{TrialRoute}\\
\lsrc{UpRoute}{65}{165} & \texttt{UpRoute:65} & \texttt{height\_of\_trials}\\
\lsrc{Erdos137/MixedRestricted}{10}{166} & \texttt{Erdos137/MixedRestricted:10} & \texttt{weakJet}\\
\lsrc{Erdos137/MixedLocal}{8}{167} & \texttt{Erdos137/MixedLocal:8} & \texttt{proximity}\\
\lsrc{Erdos137/MixedLocal}{17}{168} & \texttt{Erdos137/MixedLocal:17} & \texttt{multiplier}\\
\lsrc{GeomFrame}{35}{169} & \texttt{GeomFrame:35} & \texttt{normalized}\\
\lsrc{LocalVolume}{34}{170} & \texttt{LocalVolume:34} & \texttt{primeVolume}\\
\lsrc{LocalVolume}{59}{171} & \texttt{LocalVolume:59} & \texttt{contactSum\_eq}\\
\lsrc{JSP300/CoverFieldComplex}{18}{172} & \texttt{JSP300/CoverFieldComplex:18} & \texttt{exists\_complex}\\
\lsrc{JSP300/Orbit}{10}{173} & \texttt{JSP300/Orbit:10} & \texttt{coord}\\
\lsrc{JSP300/CoverFieldPoint}{55}{174} & \texttt{JSP300/CoverFieldPoint:55} & \texttt{point\_complex}\\
\lsrc{JSP300/CoverFieldPointLower}{29}{175} & \texttt{JSP300/CoverFieldPointLower:29} & \texttt{point\_lower}\\
\lsrc{JSP300/CoverFieldPointDegree}{45}{176} & \texttt{JSP300/CoverFieldPointDegree:45} & \texttt{point\_degree}\\
\lsrc{JSP300/Conjugates}{40}{177} & \texttt{JSP300/Conjugates:40} & \texttt{conjugate\_mem}\\
\lsrc{JSP300/CoverFieldPointGalois}{10}{178} & \texttt{JSP300/CoverFieldPointGalois:10} & \texttt{point\_galois}\\
\lsrc{JSP300/PointRows}{18}{179} & \texttt{JSP300/PointRows:18} & \texttt{generator\_form}\\
\lsrc{JSP300/PointHeight}{25}{180} & \texttt{JSP300/PointHeight:25} & \texttt{row\_identity}\\
\lsrc{GeomPoint}{49}{181} & \texttt{GeomPoint:49} & \texttt{pointFieldHeight}\\
\lsrc{UpMarkMean}{30}{182} & \texttt{UpMarkMean:30} & \texttt{mark\_mean}\\
\lsrc{JSP300/Directions}{24}{183} & \texttt{JSP300/Directions:24} & \texttt{turn}\\
\lsrc{JSP300/Directions}{42}{184} & \texttt{JSP300/Directions:42} & \texttt{fits}\\
\lsrc{JSP300/FlagLength}{9}{185} & \texttt{JSP300/FlagLength:9} & \texttt{flag\_form}\\
\lsrc{JSP300/FlagLength}{49}{186} & \texttt{JSP300/FlagLength:49} & \texttt{mean\_flagLog}\\
\lsrc{JSP300/Proximity}{17}{187} & \texttt{JSP300/Proximity:17} & \texttt{closest}\\
\lsrc{JSP300/CoverFieldDescent}{63}{188} & \texttt{JSP300/CoverFieldDescent:63} & \texttt{projected\_exists}\\
\lsrc{UpTower}{20}{189} & \texttt{UpTower:20} & \texttt{StableBase}\\
\lsrc{GeomFrame}{77}{190} & \texttt{GeomFrame:77} & \texttt{fittedFrame}\\
\lsrc{Erdos137/MixedHeight}{41}{191} & \texttt{Erdos137/MixedHeight:41} & \texttt{stability\_numeric}\\
\lsrc{GeomFrame}{72}{192} & \texttt{GeomFrame:72} & \texttt{realFrame\_stable}\\
\lsrc{JSP300/Jet}{14}{193} & \texttt{JSP300/Jet:14} & \texttt{Jet}\\
\lsrc{JSP300/JetActive}{26}{194} & \texttt{JSP300/JetActive:26} & \texttt{good\_target}\\
\lsrc{LocalFlag}{65}{195} & \texttt{LocalFlag:65} & \texttt{mixedFlag}\\
\lsrc{LocalGlobal}{32}{196} & \texttt{LocalGlobal:32} & \texttt{finiteFlags}\\
\lsrc{JSP300/JetScalar}{125}{197} & \texttt{JSP300/JetScalar:125} & \texttt{dyadic}\\
\lsrc{JSP300/ActiveEstimate}{14}{198} & \texttt{JSP300/ActiveEstimate:14} & \texttt{loss\_scalar}\\
\lsrc{JSP300/Rescale}{50}{199} & \texttt{JSP300/Rescale:50} & \texttt{scaled\_derivative}\\
\lsrc{LocalActive}{46}{200} & \texttt{LocalActive:46} & \texttt{goodDisplacement}\\
\lsrc{LocalActive}{86}{201} & \texttt{LocalActive:86} & \texttt{fitNear}\\
\lsrc{LocalPadic}{44}{202} & \texttt{LocalPadic:44} & \texttt{padicActive}\\
\lsrc{LocalOdd}{30}{203} & \texttt{LocalOdd:30} & \texttt{goodOdd}\\
\lsrc{LocalOdd}{54}{204} & \texttt{LocalOdd:54} & \texttt{goodLarge}\\
\lsrc{JSP300/JetWild}{112}{205} & \texttt{JSP300/JetWild:112} & \texttt{wild}\\
\lsrc{LocalOdd}{79}{206} & \texttt{LocalOdd:79} & \texttt{atThree}\\
\lsrc{LocalTwo}{77}{207} & \texttt{LocalTwo:77} & \texttt{evenSixth}\\
\lsrc{LocalTwo}{110}{208} & \texttt{LocalTwo:110} & \texttt{dyadicLift}\\
\lsrc{LocalTwo}{145}{209} & \texttt{LocalTwo:145} & \texttt{atTwo}\\
\lsrc{LocalInactive}{22}{210} & \texttt{LocalInactive:22} & \texttt{inactiveBound}\\
\lsrc{LocalFits}{119}{211} & \texttt{LocalFits:119} & \texttt{mixedFlag\_fits}\\
\lsrc{LocalGlobal}{39}{212} & \texttt{LocalGlobal:39} & \texttt{actualFits}\\
\lsrc{TraceArithmetic}{52}{213} & \texttt{TraceArithmetic:52} & \texttt{primeConvolution}\\
\lsrc{TraceRank}{59}{214} & \texttt{TraceRank:59} & \texttt{rank\_bound}\\
\lsrc{TraceCut}{39}{215} & \texttt{TraceCut:39} & \texttt{energy\_bound}\\
\lsrc{TraceBounds}{48}{216} & \texttt{TraceBounds:48} & \texttt{centeredBound}\\
\lsrc{TraceStrip}{53}{217} & \texttt{TraceStrip:53} & \texttt{loss\_strip}\\
\lsrc{TraceCritical}{66}{218} & \texttt{TraceCritical:66} & \texttt{criticalProduct}\\
\lsrc{TraceStrip}{65}{219} & \texttt{TraceStrip:65} & \texttt{full\_pair}\\
\lsrc{TraceFourier}{31}{220} & \texttt{TraceFourier:31} & \texttt{transform\_product}\\
\lsrc{TraceIdentity}{50}{221} & \texttt{TraceIdentity:50} & \texttt{arch\_identity}\\
\lsrc{TraceApprox}{68}{222} & \texttt{TraceApprox:68} & \texttt{approximation\_seq}\\
\lsrc{TraceLow}{52}{223} & \texttt{TraceLow:52} & \texttt{low\_bound}\\
\lsrc{TraceHigh}{46}{224} & \texttt{TraceHigh:46} & \texttt{high\_bound}\\
\lsrc{TraceLimit}{38}{225} & \texttt{TraceLimit:38} & \texttt{energy\_limit}\\
\lsrc{TraceProfile}{20}{226} & \texttt{TraceProfile:20} & \texttt{profile\_small}\\
\lsrc{GeomPacket}{19}{227} & \texttt{GeomPacket:19} & \texttt{FrameData}\\
\lsrc{UpFrameData}{9}{228} & \texttt{UpFrameData:9} & \texttt{volumeTarget}\\
\lsrc{PricePacket}{29}{229} & \texttt{PricePacket:29} & \texttt{packet}\\
\lsrc{UpSheet}{43}{230} & \texttt{UpSheet:43} & \texttt{sheet}\\
\lsrc{UpSelect}{23}{231} & \texttt{UpSelect:23} & \texttt{select\_sheet}\\
\lsrc{UpOrdered}{31}{232} & \texttt{UpOrdered:31} & \texttt{compare\_ordered}\\
\lsrc{GeomBands}{17}{233} & \texttt{GeomBands:17} & \texttt{cellOrder}\\
\lsrc{GeomMoments}{54}{234} & \texttt{GeomMoments:54} & \texttt{band\_square}\\
\lsrc{UpMoments}{50}{235} & \texttt{UpMoments:50} & \texttt{sheet\_moments}\\
\lsrc{GeomPairs}{80}{236} & \texttt{GeomPairs:80} & \texttt{charges\_eq}\\
\lsrc{GeomAverage}{38}{237} & \texttt{GeomAverage:38} & \texttt{edge\_volume}\\
\lsrc{ScalarCoreBudget}{33}{238} & \texttt{ScalarCoreBudget:33} & \texttt{mesh}\\
\lsrc{ScalarScale}{10}{239} & \texttt{ScalarScale:10} & \texttt{tailScale}\\
\lsrc{UpChoose}{21}{240} & \texttt{UpChoose:21} & \texttt{choose\_aux}\\
\lsrc{ShiftClusters}{24}{241} & \texttt{ShiftClusters:24} & \texttt{cluster\_budget}\\
\lsrc{ShiftTotal}{12}{242} & \texttt{ShiftTotal:12} & \texttt{baseMass}\\
\lsrc{ShiftTotal}{19}{243} & \texttt{ShiftTotal:19} & \texttt{total\_bound}\\
\lsrc{ShiftBudget}{7}{244} & \texttt{ShiftBudget:7} & \texttt{choose\_steps}\\
\lsrc{ShiftSchedule}{44}{245} & \texttt{ShiftSchedule:44} & \texttt{schedule}\\
\lsrc{ShiftBalanced}{8}{246} & \texttt{ShiftBalanced:8} & \texttt{Balanced}\\
\lsrc{ShiftBalanced}{47}{247} & \texttt{ShiftBalanced:47} & \texttt{small}\\
\lsrc{ShiftBudget}{27}{248} & \texttt{ShiftBudget:27} & \texttt{small\_schedule}\\
\lsrc{ScalarBuiltBoard}{158}{249} & \texttt{ScalarBuiltBoard:158} & \texttt{exchange\_built}\\
\lsrc{UpSchedule}{22}{250} & \texttt{UpSchedule:22} & \texttt{charge\_schedule}\\
\lsrc{UpSheetArch}{24}{251} & \texttt{UpSheetArch:24} & \texttt{sheet\_arch}\\
\lsrc{UpSheet}{54}{252} & \texttt{UpSheet:54} & \texttt{sheet\_net}\\
\lsrc{PriceDifferent}{94}{253} & \texttt{PriceDifferent:94} & \texttt{different\_total}\\
\lsrc{UpGrowing}{29}{254} & \texttt{UpGrowing:29} & \texttt{metric\_slow}\\
\lsrc{UpPhysical}{21}{255} & \texttt{UpPhysical:21} & \texttt{physical\_budget}\\
\lsrc{UpSheetBudget}{19}{256} & \texttt{UpSheetBudget:19} & \texttt{sheet\_budget}\\
\lsrc{UpSheetArch}{42}{257} & \texttt{UpSheetArch:42} & \texttt{sheet\_error}\\
\lsrc{ContactLocal}{30}{258} & \texttt{ContactLocal:30} & \texttt{Selected}\\
\lsrc{UpSeries}{20}{259} & \texttt{UpSeries:20} & \texttt{experiment}\\
\lsrc{UpLocalTests}{26}{260} & \texttt{UpLocalTests:26} & \texttt{localTotal}\\
\lsrc{UpRequests}{23}{261} & \texttt{UpRequests:23} & \texttt{requests}\\
\lsrc{ContactLocal}{63}{262} & \texttt{ContactLocal:63} & \texttt{selected\_family}\\
\lsrc{ContactReal}{14}{263} & \texttt{ContactReal:14} & \texttt{Selected.rate\_integral}\\
\lsrc{ContactPacket}{27}{264} & \texttt{ContactPacket:27} & \texttt{Selected.net\_eq}\\
\lsrc{ContactMixed}{68}{265} & \texttt{ContactMixed:68} & \texttt{mixedVolume}\\
\lsrc{ContactContinuous}{12}{266} & \texttt{ContactContinuous:12} & \texttt{secondValue}\\
\lsrc{ContactMixed}{31}{267} & \texttt{ContactMixed:31} & \texttt{foldedVolume\_ge}\\
\lsrc{ContactGain}{39}{268} & \texttt{ContactGain:39} & \texttt{first\_pivot}\\
\lsrc{ContactGain}{64}{269} & \texttt{ContactGain:64} & \texttt{second\_pivot}\\
\lsrc{ContactDisc}{20}{270} & \texttt{ContactDisc:20} & \texttt{forwardCut}\\
\lsrc{ContactPacket}{33}{271} & \texttt{ContactPacket:33} & \texttt{Selected.pivot\_lower}\\
\lsrc{ContactCross}{51}{272} & \texttt{ContactCross:51} & \texttt{cross\_integral}\\
\lsrc{ContactCombined}{66}{273} & \texttt{ContactCombined:66} & \texttt{prismContact\_le}\\
\lsrc{ContactFinite}{69}{274} & \texttt{ContactFinite:69} & \texttt{contact\_two}\\
\lsrc{ContactFinite}{75}{275} & \texttt{ContactFinite:75} & \texttt{contact\_three}\\
\lsrc{ContactReady}{16}{276} & \texttt{ContactReady:16} & \texttt{mixed\_finite}\\
\lsrc{UpFinite}{22}{277} & \texttt{UpFinite:22} & \texttt{local\_inequality}\\
\lsrc{PriceMean}{61}{278} & \texttt{PriceMean:61} & \texttt{mean\_sum}\\
\lsrc{PriceRate}{35}{279} & \texttt{PriceRate:35} & \texttt{Selected.realRate\_eval}\\
\lsrc{PriceIntegral}{33}{280} & \texttt{PriceIntegral:33} & \texttt{real\_integral}\\
\lsrc{UpReady}{24}{281} & \texttt{UpReady:24} & \texttt{roster\_ready}\\
\lsrc{PriceDelta}{26}{282} & \texttt{PriceDelta:26} & \texttt{row\_eval}\\
\lsrc{PriceDelta}{60}{283} & \texttt{PriceDelta:60} & \texttt{row\_sum}\\
\lsrc{UpNetVolume}{23}{284} & \texttt{UpNetVolume:23} & \texttt{net\_volume}\\
\lsrc{UpSeries}{30}{285} & \texttt{UpSeries:30} & \texttt{run\_experiment}\\
\lsrc{UpLocalTests}{36}{286} & \texttt{UpLocalTests:36} & \texttt{ordered\_of\_local}\\
\lsrc{UpRequests}{37}{287} & \texttt{UpRequests:37} & \texttt{by\_request}\\
\lsrc{UpGraphCase}{58}{288} & \texttt{UpGraphCase:58} & \texttt{GraphCase}\\
\lsrc{UpRoute}{53}{289} & \texttt{UpRoute:53} & \texttt{graph\_of\_trials}\\
\lsrc{GeomGraph}{41}{290} & \texttt{GeomGraph:41} & \texttt{GraphTests}\\
\lsrc{GeomGraph}{49}{291} & \texttt{GeomGraph:49} & \texttt{graph\_rr}\\
\lsrc{ScalarFrameInstall}{94}{292} & \texttt{ScalarFrameInstall:94} & \texttt{rows\_frame}\\
\lsrc{GeomRealize}{56}{293} & \texttt{GeomRealize:56} & \texttt{realize\_graph}\\
\lsrc{GeomScale}{19}{294} & \texttt{GeomScale:19} & \texttt{common\_frame}\\
\lsrc{GeomComparison}{47}{295} & \texttt{GeomComparison:47} & \texttt{comparisonOfTests}\\
\lsrc{ScalarFrameMain}{527}{296} & \texttt{ScalarFrameMain:527} & \texttt{total\_eq}\\
\lsrc{ScalarFrameMain}{543}{297} & \texttt{ScalarFrameMain:543} & \texttt{total\_limit}\\
\lsrc{GeomMoments}{67}{298} & \texttt{GeomMoments:67} & \texttt{band\_leading}\\
\lsrc{UpGraphCase}{23}{299} & \texttt{UpGraphCase:23} & \texttt{ready\_layout}\\
\lsrc{UpFrameData}{17}{300} & \texttt{UpFrameData:17} & \texttt{frame\_data}\\
\lsrc{ScalarPacket}{44}{301} & \texttt{ScalarPacket:44} & \texttt{ledger}\\
\lsrc{GeomPacket}{45}{302} & \texttt{GeomPacket:45} & \texttt{FrameData.step}\\
\lsrc{UpGraphCase}{96}{303} & \texttt{UpGraphCase:96} & \texttt{tower\_of\_graph}\\
\lsrc{UpTower}{50}{304} & \texttt{UpTower:50} & \texttt{tower\_packets}\\
\lsrc{GeomEnlarge}{21}{305} & \texttt{GeomEnlarge:21} & \texttt{packetOfEnlargement}\\
\lsrc{GeomFiltered}{38}{306} & \texttt{GeomFiltered:38} & \texttt{filteredOfUniformBound}\\
\lsrc{ScalarTransfer}{91}{307} & \texttt{ScalarTransfer:91} & \texttt{quadratic\_master}\\
\lsrc{LocalGlobal}{62}{308} & \texttt{LocalGlobal:62} & \texttt{frameOfFiltered}\\
\lsrc{TraceProfile}{29}{309} & \texttt{TraceProfile:29} & \texttt{height\_of\_packets}\\
\lsrc{ContactArch}{77}{310} & \texttt{ContactArch:77} & \texttt{archIntegral\_eq}\\
\lsrc{Erdos137/MixedCosts}{66}{311} & \texttt{Erdos137/MixedCosts:66} & \texttt{cost\_split}\\
\lsrc{Erdos137/MixedIntegral}{106}{312} & \texttt{Erdos137/MixedIntegral:106} & \texttt{activeNet}\\
\lsrc{Erdos137/MixedIntegral}{113}{313} & \texttt{Erdos137/MixedIntegral:113} & \texttt{inactiveNet}\\
\lsrc{Erdos137/MixedRestricted}{16}{314} & \texttt{Erdos137/MixedRestricted:16} & \texttt{weakPivot\_lower}\\
\lsrc{Erdos137/MixedRestricted}{61}{315} & \texttt{Erdos137/MixedRestricted:61} & \texttt{aggregate\_weak}\\
\lsrc{Erdos137/MixedRestricted}{99}{316} & \texttt{Erdos137/MixedRestricted:99} & \texttt{mixedInput\_of\_restricted}\\
\lsrc{Erdos137/HeightCoeffs}{192}{317} & \texttt{Erdos137/HeightCoeffs:192} & \texttt{Y\_bounds}\\
\lsrc{Erdos137/HeightCoeffs}{197}{318} & \texttt{Erdos137/HeightCoeffs:197} & \texttt{Z\_lower}\\
\lsrc{Erdos137/HeightCoeffs}{202}{319} & \texttt{Erdos137/HeightCoeffs:202} & \texttt{K\_upper}\\
\lsrc{Erdos137/HeightCoeffs}{227}{320} & \texttt{Erdos137/HeightCoeffs:227} & \texttt{budget}\\
\lsrc{Erdos137/HeightCoeffs}{236}{321} & \texttt{Erdos137/HeightCoeffs:236} & \texttt{toCap}\\
\lsrc{GeomPoint}{106}{322} & \texttt{GeomPoint:106} & \texttt{heightInput\_of\_geometry}\\
\lsrc{ScalarPacket}{11}{323} & \texttt{ScalarPacket:11} & \texttt{Profile}\\
\lsrc{UpPredict}{12}{324} & \texttt{UpPredict:12} & \texttt{blockSlope}\\
\lsrc{UpPredict}{16}{325} & \texttt{UpPredict:16} & \texttt{discountDepth}\\
\lsrc{UpPredict}{25}{326} & \texttt{UpPredict:25} & \texttt{cold\_difference}\\
\lsrc{UpMeasured}{37}{327} & \texttt{UpMeasured:37} & \texttt{Trial}\\
\lsrc{UpChebPriceStages}{31}{328} & \texttt{UpChebPriceStages:31} & \texttt{prepareStages}\\
\lsrc{UpSequence}{35}{329} & \texttt{UpSequence:35} & \texttt{scheduled\_fits}\\
\lsrc{UpChebExperiment}{42}{330} & \texttt{UpChebExperiment:42} & \texttt{configured}\\
\lsrc{PriceExtension}{73}{331} & \texttt{PriceExtension:73} & \texttt{extend\_lines}\\
\lsrc{UpChebMetricFlags}{104}{332} & \texttt{UpChebMetricFlags:104} & \texttt{total}\\
\lsrc{PriceActualBatch}{30}{333} & \texttt{PriceActualBatch:30} & \texttt{actual\_batch}\\
\lsrc{UpChebPriceStages}{61}{334} & \texttt{UpChebPriceStages:61} & \texttt{charges\_of\_stages}\\
\lsrc{UpChebPriceGraph}{62}{335} & \texttt{UpChebPriceGraph:62} & \texttt{scheduled\_trials}\\
\lsrc{UpChebPriceGraph}{52}{336} & \texttt{UpChebPriceGraph:52} & \texttt{GraphTrials}\\
\lsrc{UpChebPriceMaster}{54}{337} & \texttt{UpChebPriceMaster:54} & \texttt{Staged}\\
\lsrc{UpChebPriceCommon}{284}{338} & \texttt{UpChebPriceCommon:284} & \texttt{prefixPower}\\
\lsrc{UpFinalCloseQuant}{53}{339} & \texttt{UpFinalCloseQuant:53} & \texttt{StageOuterFacts}\\
\lsrc{UpFinalCloseQuant}{337}{340} & \texttt{UpFinalCloseQuant:337} & \texttt{prepareStages\_of\_gridBridge}\\
\lsrc{UpFinalCloseLinear}{170}{341} & \texttt{UpFinalCloseLinear:170} & \texttt{choose\_pace\_discount}\\
\lsrc{UpChebPriceCommon}{38}{342} & \texttt{UpChebPriceCommon:38} & \texttt{choose\_pace}\\
\lsrc{UpFinalPlanGrid}{163}{343} & \texttt{UpFinalPlanGrid:163} & \texttt{rkCard}\\
\lsrc{UpChebMetricExtend}{184}{344} & \texttt{UpChebMetricExtend:184} & \texttt{massError}\\
\lsrc{UpFinalBridgeRates}{49}{345} & \texttt{UpFinalBridgeRates:49} & \texttt{Control}\\
\lsrc{UpFinalBridgeRates}{63}{346} & \texttt{UpFinalBridgeRates:63} & \texttt{control\_limit}\\
\lsrc{UpChebRealMass}{57}{347} & \texttt{UpChebRealMass:57} & \texttt{many\_eligible}\\
\lsrc{UpChebRealSync}{78}{348} & \texttt{UpChebRealSync:78} & \texttt{simultaneous}\\
\lsrc{UpChebRealSync}{27}{349} & \texttt{UpChebRealSync:27} & \texttt{stock\_limit}\\
\lsrc{UpChebRealSync}{45}{350} & \texttt{UpChebRealSync:45} & \texttt{assign\_limit}\\
\lsrc{UpChebRealPeriod}{13}{351} & \texttt{UpChebRealPeriod:13} & \texttt{periodTarget\_bounds}\\
\lsrc{UpChebRealPeriod}{47}{352} & \texttt{UpChebRealPeriod:47} & \texttt{periods}\\
\lsrc{UpFinalCloseLinear}{211}{353} & \texttt{UpFinalCloseLinear:211} & \texttt{height\_grid\_ready}\\
\lsrc{UpChebRealPhase}{16}{354} & \texttt{UpChebRealPhase:16} & \texttt{CanPlace.next}\\
\lsrc{UpChebRealCircles}{12}{355} & \texttt{UpChebRealCircles:12} & \texttt{slot\_unique}\\
\lsrc{UpJetGridHeight}{19}{356} & \texttt{UpJetGridHeight:19} & \texttt{grid\_room}\\
\lsrc{UpJetGridLate}{66}{357} & \texttt{UpJetGridLate:66} & \texttt{CanPlace.fixed\_past}\\
\lsrc{UpJetGridChoice}{20}{358} & \texttt{UpJetGridChoice:20} & \texttt{fixed\_grid}\\
\lsrc{UpFinalPlanSetup}{87}{359} & \texttt{UpFinalPlanSetup:87} & \texttt{closed\_superset\_nonempty}\\
\lsrc{UpFinalPlanGrid}{173}{360} & \texttt{UpFinalPlanGrid:173} & \texttt{symOf}\\
\lsrc{UpFinalPlanGrid}{442}{361} & \texttt{UpFinalPlanGrid:442} & \texttt{allocate\_yg}\\
\lsrc{UpFinalJointSetup}{31}{362} & \texttt{UpFinalJointSetup:31} & \texttt{joint\_polar\_setup}\\
\lsrc{UpFinalJointParams}{41}{363} & \texttt{UpFinalJointParams:41} & \texttt{JointSetup}\\
\lsrc{UpFinalDirectScale}{47}{364} & \texttt{UpFinalDirectScale:47} & \texttt{scale\_error}\\
\lsrc{UpFinalDirectScale}{60}{365} & \texttt{UpFinalDirectScale:60} & \texttt{scale\_secant}\\
\lsrc{UpFinalPlanBounds}{4417}{366} & \texttt{UpFinalPlanBounds:4417} & \texttt{globalPackets\_select\_shift\_lower}\\
\lsrc{UpFinalJointMid}{48}{367} & \texttt{UpFinalJointMid:48} & \texttt{single\_at\_zero}\\
\lsrc{UpFinalJointMid}{115}{368} & \texttt{UpFinalJointMid:115} & \texttt{single\_at\_top}\\
\lsrc{UpFinalJointMid}{143}{369} & \texttt{UpFinalJointMid:143} & \texttt{single\_empty\_at\_mid}\\
\lsrc{UpFinalJointMid}{275}{370} & \texttt{UpFinalJointMid:275} & \texttt{single\_step\_mid\_le}\\
\lsrc{UpTensorSplitLane}{13}{371} & \texttt{UpTensorSplitLane:13} & \texttt{twinIndex}\\
\lsrc{UpFinalJointData}{84}{372} & \texttt{UpFinalJointData:84} & \texttt{JointSelection}\\
\lsrc{UpPolarDualBill}{15}{373} & \texttt{UpPolarDualBill:15} & \texttt{rowRate\_eq}\\
\lsrc{UpChebMetricSelected}{25}{374} & \texttt{UpChebMetricSelected:25} & \texttt{physicalJet}\\
\lsrc{UpPolarTotals}{9}{375} & \texttt{UpPolarTotals:9} & \texttt{mainBill}\\
\lsrc{UpFinalJointCore}{660}{376} & \texttt{UpFinalJointCore:660} & \texttt{convex\_secant\_bound}\\
\lsrc{UpFinalJointVary}{451}{377} & \texttt{UpFinalJointVary:451} & \texttt{subslice\_secant\_bound}\\
\lsrc{UpFinalJointVary}{70}{378} & \texttt{UpFinalJointVary:70} & \texttt{single\_coord\_uniform}\\
\lsrc{UpFinalJointVary}{164}{379} & \texttt{UpFinalJointVary:164} & \texttt{subslice\_variation}\\
\lsrc{UpFinalFillMenu}{2216}{380} & \texttt{UpFinalFillMenu:2216} & \texttt{polar\_select\_fill\_shift}\\
\lsrc{UpFinalJointPick}{25}{381} & \texttt{UpFinalJointPick:25} & \texttt{joint\_polar\_selection}\\
\lsrc{UpFinalSheetPartLiveFee}{73}{382} & \texttt{UpFinalSheetPartLiveFee:73} & \texttt{maxRows\_le}\\
\lsrc{UpFinalSheetPartLate}{90}{383} & \texttt{UpFinalSheetPartLate:90} & \texttt{feeBudget}\\
\lsrc{UpFinalSheetPartLate}{121}{384} & \texttt{UpFinalSheetPartLate:121} & \texttt{concrete\_fees}\\
\lsrc{UpFinalBridgeReserve}{73}{385} & \texttt{UpFinalBridgeReserve:73} & \texttt{actualReserve}\\
\lsrc{UpFinalBridgeStages}{88}{386} & \texttt{UpFinalBridgeStages:88} & \texttt{concrete\_stage}\\
\lsrc{UpReserveMean}{34}{387} & \texttt{UpReserveMean:34} & \texttt{prefix\_chain}\\
\lsrc{UpChebPriceChain}{50}{388} & \texttt{UpChebPriceChain:50} & \texttt{ReserveSteps.bound}\\
\lsrc{UpChebMetricRows}{21}{389} & \texttt{UpChebMetricRows:21} & \texttt{hot\_det}\\
\lsrc{ScalarFrameOrder}{13}{390} & \texttt{ScalarFrameOrder:13} & \texttt{pure\_det}\\
\lsrc{UpFinalBridgePhi}{104}{391} & \texttt{UpFinalBridgePhi:104} & \texttt{actualProgram}\\
\lsrc{UpFinalBridgePhi}{109}{392} & \texttt{UpFinalBridgePhi:109} & \texttt{program\_aligned}\\
\lsrc{UpFinalBridgeMean}{91}{393} & \texttt{UpFinalBridgeMean:91} & \texttt{mean\_rate}\\
\lsrc{UpFinalBridgeFit}{60}{394} & \texttt{UpFinalBridgeFit:60} & \texttt{split\_fit}\\
\lsrc{UpFinalSheetPartRead}{206}{395} & \texttt{UpFinalSheetPartRead:206} & \texttt{stageRun\_atTime\_of\_split\_fit\_noBasal\_of\_read}\\
\lsrc{UpFinalBridgeAtTime}{76}{396} & \texttt{UpFinalBridgeAtTime:76} & \texttt{at\_time\_closed}\\
\lsrc{UpFinalBridgeBoard}{108}{397} & \texttt{UpFinalBridgeBoard:108} & \texttt{concrete\_widths}\\
\lsrc{UpFinalBridgeBudget}{126}{398} & \texttt{UpFinalBridgeBudget:126} & \texttt{budget\_one}\\
\lsrc{UpFinalBridgeInput}{112}{399} & \texttt{UpFinalBridgeInput:112} & \texttt{concrete\_input}\\
\lsrc{UpFinalBridgeStages}{84}{400} & \texttt{UpFinalBridgeStages:84} & \texttt{concrete\_layout}\\
\lsrc{UpFinalSheetPartMake}{30}{401} & \texttt{UpFinalSheetPartMake:30} & \texttt{make\_sheets}\\
\lsrc{UpFinalBridgeSelected}{60}{402} & \texttt{UpFinalBridgeSelected:60} & \texttt{witness\_of\_selection}\\
\lsrc{UpJetGridStage}{88}{403} & \texttt{UpJetGridStage:88} & \texttt{staged\_of\_grid}\\
\lsrc{UpFinalBridgePolar}{114}{404} & \texttt{UpFinalBridgePolar:114} & \texttt{fixed\_of\_sheets}\\
\lsrc{UpFinalBridgeOuter}{66}{405} & \texttt{UpFinalBridgeOuter:66} & \texttt{grid\_of\_fixed}\\
\lsrc{UpFinalPlanSheet}{21}{406} & \texttt{UpFinalPlanSheet:21} & \texttt{grid\_of\_assembly}\\
\lsrc{UpFinalCloseQuant}{319}{407} & \texttt{UpFinalCloseQuant:319} & \texttt{graphTrials\_of\_gridBridge}\\
\lsrc{UpFinalCloseQuant}{463}{408} & \texttt{UpFinalCloseQuant:463} & \texttt{stageRoute\_of\_gridBridge}\\
\lsrc{UpChebPriceDebit}{182}{409} & \texttt{UpChebPriceDebit:182} & \texttt{uniform}\\
\lsrc{UpChebPriceSettle}{56}{410} & \texttt{UpChebPriceSettle:56} & \texttt{settled}\\
\lsrc{PriceWarmPF}{31}{411} & \texttt{PriceWarmPF:31} & \texttt{mult\_sum}\\
\lsrc{PriceWarmSum}{21}{412} & \texttt{PriceWarmSum:21} & \texttt{past\_split}\\
\lsrc{UpChebPriceMean}{20}{413} & \texttt{UpChebPriceMean:20} & \texttt{paid\_mean}\\
\lsrc{UpChebPriceSettle}{92}{414} & \texttt{UpChebPriceSettle:92} & \texttt{bills}\\
\lsrc{UpChebPriceMaster}{82}{415} & \texttt{UpChebPriceMaster:82} & \texttt{master}\\
\lsrc{UpChebPriceCharges}{59}{416} & \texttt{UpChebPriceCharges:59} & \texttt{calibrated\_charges}\\
\lsrc{UpChebPriceBills}{47}{417} & \texttt{UpChebPriceBills:47} & \texttt{Bills.total}\\
\lsrc{UpChebEnlarge}{48}{418} & \texttt{UpChebEnlarge:48} & \texttt{enlarge}\\
\lsrc{UpChebPriceVarying}{43}{419} & \texttt{UpChebPriceVarying:43} & \texttt{calibrated\_varying}\\
\lsrc{UpAverageFee}{30}{420} & \texttt{UpAverageFee:30} & \texttt{average\_fee}\\
\lsrc{UpChebExecution}{25}{421} & \texttt{UpChebExecution:25} & \texttt{execution}\\
\lsrc{UpChebRunSupply}{42}{422} & \texttt{UpChebRunSupply:42} & \texttt{supply}\\
\lsrc{UpChebTrial}{59}{423} & \texttt{UpChebTrial:59} & \texttt{trial\_of\_calibrated}\\
\lsrc{UpChebPriceRoute}{13}{424} & \texttt{UpChebPriceRoute:13} & \texttt{charges\_of\_route}\\
\lsrc{UpChebPriceEnd}{51}{425} & \texttt{UpChebPriceEnd:51} & \texttt{calibration\_of\_charges}\\
\lsrc{UpChebExperiment}{63}{426} & \texttt{UpChebExperiment:63} & \texttt{experiment\_of\_configured}\\
\lsrc{UpChebEnd}{50}{427} & \texttt{UpChebEnd:50} & \texttt{trials\_of\_calibration}\\
\lsrc{Application}{522}{428} & \texttt{Application:522} & \texttt{remaining12}\\
\lsrc{UpConclusion}{8}{429} & \texttt{UpConclusion:8} & \texttt{negative\_of\_trials}\\
\lsrc{UpFinalCloseQuant}{470}{430} & \texttt{UpFinalCloseQuant:470} & \texttt{negative\_of\_gridBridge}\\
\lsrc{UpFinalSolution}{14}{431} & \texttt{UpFinalSolution:14} & \texttt{erdos\_137}\\
\lsrc{Erdos137/Basic}{15}{432} & \texttt{Erdos137/Basic:15} & \texttt{Powerful}\\
\lsrc{Erdos137/Basic}{29}{433} & \texttt{Erdos137/Basic:29} & \texttt{block\_Ioc}\\
\lsrc{UpFinalCloseStatement}{88}{434} & \texttt{UpFinalCloseStatement:88} & \texttt{StatementCheck\_consecutive\_positive}\\
\lsrc{UpFinalSolution}{19}{435} & \texttt{UpFinalSolution:19} & \texttt{erdos\_137\_prime}\\
\lsrc{UpFinalCloseStatement}{56}{436} & \texttt{UpFinalCloseStatement:56} & \texttt{StatementCheck}\\
\lsrc{UpFinalSolution}{24}{437} & \texttt{UpFinalSolution:24} & \texttt{erdos\_137\_formal\_conjectures}\\
\end{longtable}
\endgroup
\end{document}